\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{needspace}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage[expansion=false]{microtype}
\definecolor{links}{HTML}{0057B8}
\usepackage[colorlinks=true,linkcolor=links,citecolor=links,urlcolor=links,bookmarksnumbered=true]{hyperref}
\allowdisplaybreaks[1]
\newcommand{\stagehead}[1]{\par\smallskip\needspace{4\baselineskip}\noindent\textbf{#1}\enspace}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb C}

\newcommand{\Ker}{\operatorname{Ker}}
\newcommand{\Ran}{\operatorname{Ran}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\B}{B(H)}
\newcommand{\K}{K(H)}
\newcommand{\Calk}{\mathcal C(H)}
\newcommand{\Rinf}{R^{\infty}}
\newcommand{\Ninf}{N^{\infty}}
\newcommand{\Jor}{\mathsf N}
\newcommand{\LiftInv}{\mathcal G}
\title[Lifting the Kato property from the Calkin algebra]{Lifting the Kato property from the Calkin algebra:\\ on questions of Apostol and Mbekhta}
\author{Yaashaa Golovanov}
\makeatletter
\renewcommand{\@setauthors}{
  \begin{center}
  \normalsize\authors\par
  \vspace{5pt}
  \small
  AMMOC---An International Math Circle\par
  \vspace{4pt}
  \href{mailto:golovanov@ammoc.org}{golovanov@ammoc.org}\par
  \href{https://orcid.org/0009-0004-4883-4095}{ORCID 0009-0004-4883-4095}\par
  \end{center}
}
\makeatother
\date{28 August 2026, revised 1 January 2027}

\theoremstyle{plain}
\newtheorem*{maintheorem}{Main theorem}
\theoremstyle{remark}

\begin{document}
\hypersetup{pdftitle={Lifting the Kato Property from the Calkin Algebra: On Questions of Apostol and Mbekhta},pdfauthor={Yaashaa Golovanov},pdfkeywords={Kato operator, semi-regular operator, essential conorm, Calkin algebra, compact perturbation, Schatten ideal, Jordan blocks, reduced minimum modulus},pdfsubject={Compact and Schatten corrections of Jordan sums, revised 1 January 2027}}
\raggedbottom
\begin{abstract}
Within the class of countably infinite direct sums $\mathsf N_{\mathbf d}=\bigoplus_jJ_{d_j}$ of unweighted finite backward Jordan blocks, Mbekhta's Problem~1 has an affirmative answer. The Calkin image is Kato exactly when $d_j\to\infty$, and in that case a compact perturbation makes $\mathsf N_{\mathbf d}$ Kato. For $0<p<\infty$ a Kato correction in $\mathcal S_p$ exists exactly when $p>1$ and $\sum_jd_j^{1-p}<\infty$. We call these exponents admissible.

For any compact Kato correction, the diagonal entries of the projection onto the hyperrange of the corrected operator approach one at the block bottoms and zero at the tops. A commutator measures the cost of that change. Conversely, we distribute a quarter turn over successive pairs of coordinates. For $d_j\to\infty$ this gives a single compact correction $K$ belonging to every admissible Schatten class, with reduced minimum modulus $\gamma(\mathsf N_{\mathbf d}+K-\lambda I)=1-|\lambda|$ for all $|\lambda|<1$. For $d_j=j$ a specified construction gives $\|K\|=1$ and $s_m(K)\sim\pi\sqrt6\,m^{-1/2}$. Separate constructions give arbitrarily small corrections in operator norm when $d_j\to\infty$ and in each prescribed admissible Schatten norm.

The compact normal form is due to Herrero and also follows from Davidson's classification. Our construction uses Berg's exchange in Herrero's real-rotation form. Herrero's exchange and Voiculescu's absorption theorem also give sufficiency with one correction for all admissible exponents. The unrestricted lifting question, equivalent to Apostol's Question~4, has a negative answer in a subsequent paper.
\end{abstract}
\maketitle

\section{How far can a kernel vector be lifted?}\label{sec:intro}

In the backward Jordan block of length $d$, the first basis vector $e_0$ belongs to the kernel. It has a preimage $e_1$ if $d\ge2$, a second preimage $e_2$ if $d\ge3$, and so on. The process stops at $e_{d-1}$. Indeed,
\[
 J_d^{\,d-1}e_{d-1}=e_0,\qquad J_d^{\,d}=0.
\]
Suppose we take one such block of each positive length. Every nonzero kernel vector supported in a single block runs out of preimages. Can a compact change give \emph{every} kernel vector of the resulting operator preimages of every order, while keeping the range closed?

One could try joining the strings end to end. In the adjoint picture this sends the top of one block to the bottom of the next. Each top was previously sent to zero. The change therefore has norm one on each member of an orthonormal sequence, which rules out compactness. How little can we change at each step if we use the whole length of a block?

Throughout, $H$ is a complex separable infinite-dimensional Hilbert space. The inner product is linear in its first variable. Our notation for operators of rank at most one is $(u\otimes v)x=\langle x,v\rangle u$.

We write $\B$ and $\K$ for the bounded and compact operators on $H$. For $A\in\B$ its \emph{hyperrange} and its \emph{algebraic hyperkernel} are, respectively,
\[
\Rinf(A)=\bigcap_{n\ge1}\Ran A^n,\qquad
\Ninf(A)=\bigcup_{n\ge1}\Ker A^n.
\]
An operator $A\in\B$ is \emph{Kato} if $\Ran A$ is closed and $\Ker A\subseteq\Rinf(A)$ \cite[\S12]{Muller}. We call $K$ a \emph{Kato correction} of $A$ if $A+K$ is Kato. If $K$ is also compact, we call it a \emph{compact Kato correction}. To measure closedness of the range we use the \emph{conorm}, or reduced minimum modulus,
\[
\gamma(A)=\inf\{\|Ax\|:\dist(x,\Ker A)=1\},\qquad
\gamma(0)=\inf\varnothing=+\infty.
\]
On writing $x=x_0+x_1$ with $x_0\in\Ker A$ and $x_1\perp\Ker A$, we have $Ax=Ax_1$ and $\dist(x,\Ker A)=\|x_1\|$. Thus $\gamma(A)$ is the lower bound obtained by taking the infimum over unit vectors perpendicular to $\Ker A$. Such a positive bound ensures that a convergent sequence of images has Cauchy preimages in $(\Ker A)^\perp$. Conversely, when the range is closed, the bounded inverse theorem applies to $A:(\Ker A)^\perp\to\Ran A$. Hence $\gamma(A)>0$ exactly when the range is closed.

For a compact $K$ let $s_m(K)$ be the singular values in nonincreasing order, with multiplicity and with zeros appended in the finite-rank case. Write
\[
 \|K\|_p=\left(\sum_{m\ge1}s_m(K)^p\right)^{1/p},\qquad
 \mathcal S_p=\{K\in\K:\|K\|_p<\infty\}\quad(0<p<\infty).
\]
This is a norm for $p\ge1$ and a quasi-norm for $0<p<1$.

\Needspace{7\baselineskip}
Allow a countably infinite sequence $\mathbf d=(d_j)_{j\ge1}$ of positive integers, with repetitions and in any order. On $H=\bigoplus_{j\ge1}\C^{d_j}$ put
\[
 J_de_h=e_{h-1}\quad(1\le h<d),\qquad J_de_0=0,\qquad
 \mathsf N_{\mathbf d}=\bigoplus_{j\ge1}J_{d_j}.
\]
We call $e_0^{(j)}$ the bottom and $e_{d_j-1}^{(j)}$ the top of block $j$. They coincide for $d_j=1$. We reserve $\Jor$ without a subscript for the original sum with $d_j=j$.

\Needspace{16\baselineskip}
\begin{maintheorem}
Let $\mathsf N_{\mathbf d}$ be as above.
\begin{enumerate}
\item There exists $K\in\K$ such that $\mathsf N_{\mathbf d}+K$ is Kato if and only if $d_j\to\infty$.
\item For every $1<p<\infty$,
\[
\exists K\in\mathcal S_p:\ \mathsf N_{\mathbf d}+K\text{ is Kato}
\quad\Longleftrightarrow\quad
\sum_{j\ge1}d_j^{1-p}<\infty.
\]
For $0<p\le1$, no such correction exists in $\mathcal S_p$.
\item If $d_j\to\infty$, one compact correction $K$ can be chosen to belong to every $\mathcal S_p$, $1<p<\infty$, for which the length series converges, and to satisfy
\[
\gamma(\mathsf N_{\mathbf d}+K-\lambda I)=1-|\lambda|
\qquad(|\lambda|<1).
\]
\end{enumerate}
\end{maintheorem}

For a fixed sequence $\mathbf d$ we call a finite exponent $p$ and its Schatten class $\mathcal S_p$ \emph{admissible} if $p>1$ and $\sum_jd_j^{1-p}<\infty$.

For $d_j=j$ the series is $\sum_jj^{-(p-1)}$. It converges precisely for $p>2$. For $d_j=\lceil\log(j+1)\rceil$ the lengths still tend to infinity, but no finite Schatten exponent works (Corollary~\ref{cor:log}). The two sums therefore agree on the compact lifting question and differ on every exponent above two.

\stagehead{What does a long block cost?}
Suppose a compact $K$ makes $\widehat T=\Jor_{\mathbf d}+K$ Kato. Write $P$ for the orthogonal projection onto $\Rinf(\widehat T)$, which is closed by Lemma~\ref{lem:hyperrange}. A bottom $b_j$ satisfies $\widehat Tb_j=Kb_j\to0$. Since $\widehat T$ has closed range, $b_j$ approaches $\Ker \widehat T$, which lies in $\Rinf(\widehat T)$. A top $t_j$ satisfies $\widehat T^*t_j=K^*t_j\to0$. It therefore approaches $(\Ran \widehat T)^\perp$, orthogonal to $\Rinf(\widehat T)$. Here compactness is used on two orthonormal sequences.

Consequently $\langle Pe_h^{(j)},e_h^{(j)}\rangle$ changes from nearly one to nearly zero. Can the change take place in many small steps? If $m$ increments have total absolute value at least $a$, then for $p\ge1$ their $p$th powers in absolute value sum to at least $a^pm^{1-p}$ by H\"older's inequality for $p>1$ and by the hypothesis itself for $p=1$. Increments all equal to $a/m$ attain this bound. In Section~\ref{sec:rk2-necessity} the increments occur as entries of a commutator in the same Schatten class as $K$. This is what makes the estimate a restriction on \emph{every} such correction.

Conversely, a quarter turn in $q$ equal steps has angle $\pi/(2q)$ at each step. At each step the two singular values of the change are both $2\sin(\pi/(4q))\le\pi/(2q)$ by \eqref{eq:rk2-22}. Hence the local sum of $p$th powers is at most $2q(\pi/(2q))^p$. The exponent is the same. The difficulty is to find room for all the turns and to make the resulting strings continue indefinitely. The construction in Theorem~\ref{thm:rk2-common} does both with one choice of coordinates for all $p$. It yields the sufficiency in Theorem~\ref{thm:rk2-criterion} and compactness even when the series diverges for every $p>1$.

For the original lengths, Theorem~\ref{thm:rk2-original} gives a particular $K$ with $\|K\|=1$ and $s_m(K)\sim\pi\sqrt6\,m^{-1/2}$. What if we ask only that the corrected operator be Kato? Subsections~\ref{sec:rk2-small} and~\ref{sec:rk2-small-compact} give arbitrarily small corrections in operator norm when $d_j\to\infty$ and in each prescribed admissible Schatten norm. They need not retain the full-disk formula in the main theorem.

\subsection*{Origins of the investigation and related work}
The connection with the invariant subspace problem first drew me to the questions Mostafa Mbekhta posed in \cite{Mbekhta02}. I began working on those questions around 2018. For Problem~1 the sum $\Jor$ offered a particularly striking test. Every finite block fails the Kato condition, and so does their sum. Yet for any fixed number $k$ of steps with the adjoint, only the block of length $k+1$ carries a bottom to a top in exactly $k$ such steps. The resulting obstruction has rank one and disappears on passage to the Calkin algebra.

Could these separate failures together prevent a compact correction? Corollary~\ref{cor:rk1-length-classification} answers Problem~1 affirmatively for the entire block class. Whenever the Calkin image is Kato, a single compact correction makes the operator Kato. The condition on the lengths is precisely $d_j\to\infty$.

The qualitative compact normal form is due to Herrero \cite[Corollary~4.10(4), proof on p.~198]{Herrero81} and also follows from Davidson's classification \cite[Theorem~2(d), p.~81 for the definition]{Davidson84}. For the quantitative problem we use Berg's method of gradual exchange and assembly \cite[pp.~379--382]{Berg74}, \cite[pp.~1155--1160]{Berg78} in Herrero's real-rotation form \cite[Lemma~4.8 and Corollary~4.9]{Herrero81}. Herrero's exchange combined with Voiculescu's absorption theorem \cite[Theorem~2.4]{Voiculescu79} already gives Schatten sufficiency, including one correction common to all admissible classes. We prove necessity for arbitrary Kato corrections and construct the correcting operator directly on the prescribed blocks. This also lets us count its singular values.

For general operators the answer is negative \cite[Theorem~1.1]{Index}. What distinguishes these sums is that the same condition on the lengths governs both the hypothesis in the Calkin algebra and the existence of a compact correction. To see how the Kato property enters the question, we first relate it to Mbekhta's uniform lower bound.

\subsection{Essential conorm and regularity}
Two operators represent the same element of $\Calk=\B/\K$ precisely when they differ by a compact operator. Write $\pi:\B\to\Calk$ for the quotient map. Thus the lifts of $\pi(A)$ are exactly $A+K$ with $K\in\K$. For an element $a$ of a unital $C^*$-algebra its conorm is
\[
\gamma(a)=\inf\bigl(\sigma(|a|)\setminus\{0\}\bigr),\qquad |a|=(a^*a)^{1/2}.
\]
If $L_a$ denotes left multiplication on the algebra, then $\gamma(a)=\gamma(L_a)$ \cite[Th\'eor\`eme 1.5 and Corollaire 1.6]{Mbekhta92}. The essential conorm is therefore
\[
\gamma_e(A):=\gamma(\pi(A))=\inf\bigl(\sigma_e(|A|)\setminus\{0\}\bigr),
\qquad \sigma_e(B):=\sigma(\pi(B)).
\]
In particular, $\gamma_e(A-\lambda I)=\gamma(L_{\pi(A)}-\lambda I)$ for every $\lambda\in\C$; on the right, $I$ acts on the Banach space $\Calk$. Mbekhta and Paul prove the pointwise attainment formula
\[
\gamma_e(A)=\max_{K\in\K}\gamma(A+K)
\]
\cite[equations (0.9)--(0.10) and Theorems~1--2]{MbP}. For $A=T-\lambda I$ this gives
\[
 \text{for each }\lambda\in\C\ \text{there is a }K_\lambda\in\K
 \quad\text{with}\quad \gamma(T+K_\lambda-\lambda I)=\gamma_e(T-\lambda I).
\]
What if the essential conorm stays above a positive number on a whole disk? We can give up equality and even shrink the disk. Can we then keep $K_\lambda$ fixed?

We call an element $a$ of a Banach algebra \emph{Kato} when $L_a$ is Kato on the algebra. The definitions of the Kato property and conorm of an operator use only the norm, kernel and ranges of powers and so apply on Banach spaces as well.

On Hilbert space write $\operatorname{reg}(A)=\{\lambda:A-\lambda I\text{ is Kato}\}$. A point $\lambda_0$ belongs to this set precisely when, near $\lambda_0$, there is an analytic family $G(\lambda)$ of generalized inverses. With $A_\lambda=A-\lambda I$ the equations are
\[
 A_\lambda G(\lambda)A_\lambda=A_\lambda,\qquad G(\lambda)A_\lambda G(\lambda)=G(\lambda)
\]
\cite[Theorem~2.5 and Proposition~2.6]{Apostol85}, \cite[Th\'eor\`eme~2.6]{Mbekhta87}. These two equations alone do not impose a resolvent identity on the family. For the relation to Kato's semi-Fredholm decomposition and Labrousse's quasi-Fredholm class see \cite[Introduction]{Mbekhta87}.

\subsection{The uniform question and its reformulation}
Problem 1 of \cite[p.~245]{Mbekhta02} assumes that there exist $\varepsilon,c>0$ such that
\[
\gamma_e(T-\lambda I)\ge c\qquad (|\lambda|<\varepsilon).
\]
It asks whether there exist $\varepsilon',c'>0$ and one $K\in\K$ such that
\[
\gamma(T+K-\lambda I)\ge c'\qquad (|\lambda|<\varepsilon').
\]
Both disks include zero. The concluding radius and bound may differ from the initial ones, but $K$ is independent of $\lambda$.

\begin{proposition}[Reformulation of Problem 1]\label{prop:red}
Problem 1 of \cite{Mbekhta02} is equivalent to:
\begin{quote}
\emph{If $\pi(T)$ is a Kato element of $\Calk$, then $T+K$ is a Kato operator for some $K\in\K$.}
\end{quote}
\end{proposition}
\begin{proof}
For a bounded operator $B$ on a nonzero complex Banach space, \cite[Theorem 12.12]{Muller} states that the punctured limit
\[
\lim_{\substack{\lambda\to0\\\lambda\ne0}}\gamma(B-\lambda I)
\]
exists and is zero exactly when $B$ fails to be Kato. A positive lower bound on a disk precludes a zero punctured limit. Conversely, for Kato $B$ the conorm is positive and continuous along the scalar pencil at zero \cite[Theorem~12.2]{Muller}. On a smaller disk it is therefore bounded below by $\gamma(B)/2$, including at the center. Here $B\ne0$, since the zero operator on a nonzero space fails the kernel condition.

For $B=L_{\pi(T)}$ the space is the nonzero Banach algebra $\Calk$ and the pencil has conorm $\gamma_e(T-\lambda I)$. This identifies the hypothesis. For a fixed compact $K$ take $B=T+K$ on $H$. This identifies the conclusion for that $K$. The two applications are independent, which accounts for the two radii and the two bounds.
\end{proof}

We say $T$ is \emph{Calkin--Kato} if $\pi(T)$ is a Kato element. If $T$ is Kato, then a uniform positive ordinary-conorm bound near zero, together with $\gamma_e(T-\lambda I)\ge\gamma(T-\lambda I)$, shows that $T$ is Calkin--Kato. Its compact perturbations have the same Calkin image. Problem 1 asks whether every Calkin--Kato operator is a compact perturbation of a Kato operator.

\begin{remark}[Apostol's earlier compact-lifting questions]\label{rem:Apostol}
Put
\[
\operatorname{reg}_e(T)=\{\lambda\in\C:L_{\pi(T)-\lambda1}\text{ is Kato}\}.
\]
Apostol studies the regularity of the Calkin image in \cite[\S4, pp.~289--293]{Apostol85}. In the present notation his Question 4, on p.~293, asks whether
\begin{equation}\label{eq:Apostol4}
\bigcup_{K\in\K}\operatorname{reg}(T+K)=\operatorname{reg}_e(T).
\end{equation}
His Question 3 asks for one $K$ with $\operatorname{reg}(T+K)=\operatorname{reg}_e(T)$ on the entire set, a stronger requirement.

To identify the notation, take a faithful unital representation $\varphi$ of the $C^*$-algebra generated by $1$ and $\pi(T)$. If a faithful representation is degenerate, restrict it to the range of its unit. Spectral permanence and preservation of the modulus give
\[
\gamma\bigl(\varphi(\pi(T))-\lambda I\bigr)=\gamma_e(T-\lambda I)
\]
with our convention at zero. Apostol instead sets $\gamma(0)=0$. Along a fixed scalar pencil the two conventions differ for at most one scalar, so their punctured limits agree. By \cite[Propositions~2.1 and~2.4]{Apostol85} and Proposition~\ref{prop:red}, this identifies Apostol's regular set of the Calkin image with $\operatorname{reg}_e(T)$, and his ordinary regular set with $\operatorname{reg}(T)$.

For every compact $K$, the conorm inequality gives $\operatorname{reg}(T+K)\subseteq\operatorname{reg}_e(T)$. Suppose that Problem~1 has an affirmative answer for every operator. For $\lambda\in\operatorname{reg}_e(T)$ apply it to $T-\lambda I$. The compact operator obtained may depend on the center $\lambda$, but must work throughout a neighborhood of that center. This gives the reverse inclusion in \eqref{eq:Apostol4}. Conversely, if \eqref{eq:Apostol4} holds for every $T$, membership of zero on the right provides exactly the correction of Proposition~\ref{prop:red}. This establishes equivalence of the two \emph{universal} assertions. Question~3 would require the same correction at all centers.
\end{remark}

\subsection{The obstruction at a single length}
Let $b$ and $t$ be the bottom and top of a block of length $d$. For the adjoint shift one has
\[
 \langle (J_d^*)^k b,t\rangle=
 \begin{cases}1&k=d-1,\\0&k\ne d-1\end{cases}\qquad(k\ge0).
\]
For a fixed $k$ the test therefore counts only blocks of length $k+1$. What turns this elementary observation into a test for the Kato property in the quotient? We need a way of following preimages that still makes sense after passing to the quotient.

The same calculation suggests a difficulty with a converse. Even if each fixed length occurs only finitely often, the number of steps needed to reach the tops is unbounded. In Sections~\ref{sec:errors} and~\ref{sec:adjoint} we shall see where an estimate for a fixed number of steps loses its force. The right inverse on the hyperrange in Section~\ref{sec:occ} removes this dependence. Its two errors lead to a necessary summability condition for $p\ge2$. The commutator in Section~\ref{sec:rk2-necessity} carries the argument down to $p=1$.

The proof of the Main theorem uses the right inverse of Lemma~\ref{lem:hyperrange} but does not require estimates on individual chains of preimages. The orbit test in Proposition~\ref{prop:orbit} detects an infinitely repeated length. The commutator measures the cost along the blocks, and the rotations in Theorem~\ref{thm:rk2-common} produce the shift pair for which we compute the conorm in the proof of Theorem~\ref{thm:rk1-positive}. We bring these arguments together on page~\pageref{proof:main}, immediately after Theorem~\ref{thm:rk2-common}. The classification and extension arguments in Section~\ref{sec:rk1-positive} give independent proofs of the compact normal form.

\section{The Moore--Penrose orbit of the kernel}\label{sec:orbit}

Suppose that $\pi(T)$ is Kato. Then $\gamma_e(T)>0$. By Mbekhta and Paul \cite[Theorem~2]{MbP} some $T+K_0$ with $K_0$ compact has positive conorm and hence closed range. For compact lifting we may start with this representative, but membership of $K_0$ in a prescribed Schatten class is not guaranteed.

Assume now that $T$ has closed range $R$. Put $N=\Ker T$, and let $P_M$ denote orthogonal projection onto a closed subspace $M$. The inverse of $T:N^\perp\to R$ is bounded. Extending it by zero on $R^\perp$ gives the Moore--Penrose inverse $T^+$ \cite[Theorems~5--6]{HM1}. Thus
\[
 TT^+=P_R,\quad T^+T=P_{N^\perp},\quad
 TT^+T=T,\quad T^+TT^+=T^+ .
\]
For $T\ne0$ we also have $\|T^+\|=1/\gamma(T)$. In inverse-norm radii we use $1/0=+\infty$.

Starting with $x\in N$, we would like to take $T^+x$ as its first preimage, then $(T^+)^2x$ as the next. The equation $TT^+y=y$ holds precisely for $y\in R$. We must therefore test each vector produced before taking the next step. Write $T^{+k}=(T^+)^k$, including $T^{+0}=I$, and form the algebraic sum
\[
{\mathcal W}_0:=\sum_{k\ge0}T^{+k}N\qquad\text{(the Moore--Penrose orbit of the kernel)},
\]
which consists of finite sums. The obstruction at step $k$ is $P_{R^\perp}T^{+k}P_N$. To see all these operators at once, suppose we seek a vector $x(\lambda)=\sum_{k\ge0}\lambda^kx_k$ satisfying $(T-\lambda I)x(\lambda)=0$ with $x_0\in N$. Comparing coefficients gives $Tx_{k+1}=x_k$. Taking $x_{k+1}=T^+x_k$ would solve each of these equations as long as $x_k\in R$. This suggests
\[
 U(\lambda)=(I-\lambda T^+)^{-1}P_N=\sum_{k\ge0}\lambda^kT^{+k}P_N
 \qquad (|\lambda|<\|T^+\|^{-1}).
\]
The series converges in operator norm on this disk. The error in the eigenvector equation records exactly the failed steps.

\begin{lemma}[An identity for $U(\lambda)$]\label{lem:U}
For $|\lambda|<\|T^+\|^{-1}$, one has
\[
(T-\lambda I)U(\lambda)=-\lambda\sum_{k\ge0}\lambda^kP_{R^\perp}T^{+k}P_N.
\]
\end{lemma}
\begin{proof}
Expanding the Neumann series gives
\[
(T-\lambda I)\sum_k\lambda^kT^{+k}P_N=\sum_k\lambda^kTT^{+k}P_N-\sum_k\lambda^{k+1}T^{+k}P_N.
\]
The $k=0$ term of the first sum is $TP_N=0$, and for $k\ge1$, $TT^{+k}=P_RT^{+(k-1)}$. Hence the expression is $\sum_{k\ge0}\lambda^{k+1}(P_R-I)T^{+k}P_N$.
\end{proof}

\begin{proposition}[The Kato property and the Moore--Penrose orbit]\label{prop:orbit}
Let $\Ran T$ be closed.
\begin{enumerate}
\item $T$ is Kato if and only if $P_{R^\perp}T^{+k}P_N=0$ for all $k\ge0$, or equivalently, ${\mathcal W}_0\subseteq R$.
\item $\pi(T)$ is Kato if and only if $P_{R^\perp}T^{+k}P_N$ is compact for all $k\ge0$.
\end{enumerate}
In case (1), $U(\lambda)H\subseteq\Ker(T-\lambda I)$; in case (2), $(T-\lambda I)U(\lambda)$ is compact for all $|\lambda|<\|T^+\|^{-1}$.
\end{proposition}
\begin{proof}
Why does the existence of arbitrary preimages force the particular choices made by $T^+$ to work? It suffices that every preimage of a vector in the hyperrange again belong to the hyperrange. We prove this in a form that can be used in the quotient.

Let $A,B\in B(X)$ on a Banach space $X$ satisfy $ABA=A$. We call $B$ an inner inverse of $A$. Put $P=I-BA$ and $Q=I-AB$. Since $(AB)^2=AB$ and $AB$ fixes $\Ran A$, it is a bounded projection onto that range, so $\Ran A$ is closed. Also $AP=0$ and $P$ fixes $\Ker A$, so $PX=\Ker A$. We claim
\begin{equation}\label{eq:inner-orbit}
A\text{ is Kato}\quad\Longleftrightarrow\quad QB^kP=0\quad(k\ge0).
\end{equation}
If $A$ is Kato and $x=A^{n+1}y\in\Rinf(A)$, then
\[
Bx-A^ny\in\Ker A\subseteq\Ran A^n.
\]
Indeed, $ABx=x$ since $x\in\Ran A$. The calculation holds for each $n\ge1$, with a possibly different $y$. It shows that $B\Rinf(A)\subseteq\Rinf(A)$, and any other preimage differs from $Bx$ by a vector in $\Ker A\subseteq\Rinf(A)$. Thus $B^kPX\subseteq\Rinf(A)\subseteq\Ran A$, which $Q$ annihilates. This is the invariance calculation of \cite[Proposition~2.4(2)]{Mbekhta87}. See also \cite[Lemma~4.4]{Mbekhta89} for the closed invariant-subspace formulation.

Conversely, $QB^kP=0$ gives $AB^{k+1}P=B^kP$ for every $k\ge0$. Consequently
\[
 A^nB^nP=A^{n-1}B^{n-1}P=\cdots=P .
\]
For $x\in\Ker A$, this supplies $B^nx$ as an $n$th preimage, proving \eqref{eq:inner-orbit}.

Apply criterion \eqref{eq:inner-orbit} to $(A,B)=(T,T^+)$ to obtain assertion (1). For assertion (2), put $a=\pi(T)$, $b=\pi(T^+)$, $p=\pi(P_N)$, and $q=\pi(P_{R^\perp})$. Then $aba=a$, $p=1-ba$, and $q=1-ab$. Apply \eqref{eq:inner-orbit} on the Banach space $\Calk$ to $A=L_a$ and $B=L_b$. Its coefficient condition is $L_{qb^kp}=0$, equivalently $qb^kp=0$ by evaluation at the unit. This is precisely compactness of $P_{R^\perp}T^{+k}P_N$. The final assertions follow from Lemma~\ref{lem:U}, since a norm-convergent sum of compact operators is compact.
\end{proof}

\begin{remark}[Iterated kernels and the orbit]\label{rem:orbit}
For Kato $T$ we have $\Ker T^k\subseteq\Rinf(T)$ for every $k\ge1$. Indeed, start with $\Ker T$ and use the preimage property just proved. If $x\in\Ker T^{k+1}$, then $x=P_Nx+T^+Tx$ and $Tx\in\Ker T^k$. Conversely, for $y\in\Ker T^k\subseteq R$ we have $TT^+y=y$. Hence
\[
 \Ker T^{k+1}=N+T^+\Ker T^k,\qquad
 \Ker T^{k+1}=\sum_{i=0}^k T^{+i}N .
\]
Taking the union gives ${\mathcal W}_0=\Ninf(T)$. Without the Kato assumption the equality can fail. On $\C^2$ consider $T(x,y)=(x+y,0)$. Then $T^2=T$ and $\Ninf(T)=\C(1,-1)$, while $T^+(1,-1)=(1,1)/2$. The same example works on adjoining the identity on an infinite-dimensional summand.

In the quotient test the compact operator is the composition $P_{R^\perp}T^{+k}P_N$. The norm on its domain controls the original input. Compactness of the restriction of $P_{R^\perp}$ to $T^{+k}N$ would instead use the norm of the image vector. The distinction matters in Section~\ref{sec:graph}, where we try to retain $T^+$ as a generalized inverse after correction.
\end{remark}

\section{When only finitely many kernel directions fail}

Proposition~\ref{prop:orbit} tests compactness at each step separately. A simpler situation occurs when, modulo the hyperrange, only finitely many independent directions of the kernel remain. This is the meaning of \emph{essentially Kato} below. For the sum $\Jor$ we shall see how this differs from the Kato property of the Calkin image.

Recall that an upper semi-Fredholm operator has closed range and finite-dimensional kernel. A lower semi-Fredholm operator has closed range of finite codimension. Either condition makes the operator semi-Fredholm.

\begin{proposition}[Finite-defect correction]\label{prop:known}
If $T$ is essentially Kato, meaning that $\Ran T$ is closed and
$\dim\bigl(\Ker T/(\Ker T\cap\Rinf(T))\bigr)<\infty$, then for every $\eta>0$ there is a finite-rank $F$ with $\|F\|<\eta$, $FT=TF$, and $T+F$ Kato. In particular this applies when $T$ is semi-Fredholm, equivalently when $\pi(T)$ is left or right invertible.
\end{proposition}
\begin{proof}
By \cite[Theorem 21.3(v)]{Muller}, there is a topological direct sum $H=X_1\dotplus X_2$ into invariant closed subspaces, with $\dim X_1<\infty$, $T|_{X_1}$ nilpotent, and $T|_{X_2}$ Kato. Let $P$ be the bounded projection onto $X_1$ along $X_2$. It has finite rank and commutes with $T$. If $P=0$, take $F=0$. Otherwise choose $0<|\varepsilon|<\eta/\|P\|$. For $D=T|_{X_1}$ and $D^m=0$ we have
\[
 (D+\varepsilon I)^{-1}=\varepsilon^{-1}\sum_{h=0}^{m-1}(-D/\varepsilon)^h .
\]
Thus $T+\varepsilon P$ is invertible on $X_1$ and unchanged on $X_2$. Its range is the topological sum of $X_1$ and the closed range in $X_2$. Its kernel and all the needed preimages lie in $X_2$. This proves the assertion for $F=\varepsilon P$.

For an upper semi-Fredholm operator the kernel is already finite dimensional. In the lower semi-Fredholm case the image of $\Ninf(T)$ in $H/\Ran T$ is finite dimensional. This is the equivalent condition in \cite[Theorem~21.3(iii)]{Muller}. The characterization by one-sided invertibility modulo compact operators follows from \cite[Theorems~16.14 and~16.15]{Muller}, since closed subspaces of a Hilbert space are complemented.
\end{proof}

\begin{remark}[Variation of the kernel and range]\label{rem:nodichotomy}
For the operator $\Jor$ of the next section, both the kernel and the orthogonal complement of the range are infinite dimensional at zero. At every nonzero parameter the translate is injective. Thus even a Kato Calkin image forces none of the following three behaviors on a whole neighborhood of zero. The kernel need not stay finite dimensional, the range need not stay of finite codimension, and the two defects need not both stay infinite. For a fixed parameter of modulus strictly between zero and one, the least singular values of the finite blocks tend to zero, whereas all the other singular values stay above a positive bound (Proposition~\ref{prop:general-conorm}). Zero itself is omitted in the definition of the essential conorm. This explains how positive essential conorm can coexist with these small singular values.
\end{remark}

\section{One block of each length}\label{sec:one}

What happens when the chain from each block bottom stops, but no two stop after the same number of steps?

Let $H=\bigoplus_{j\ge1}H_j$ with $\dim H_j=j$ and orthonormal basis $e_0^{(j)},\dots,e_{j-1}^{(j)}$ of $H_j$, and let
\[
\Jor:=\bigoplus_{j\ge1}J_j,\qquad J_je_i^{(j)}=e_{i-1}^{(j)}\ (1\le i\le j-1),\quad J_je_0^{(j)}=0.
\]

The finite blocks are the truncated shifts of Halmos and Wallen \cite[pp.~657--658]{HalmosWallen70}. A \emph{power partial isometry} is an operator whose positive integer powers are partial isometries. Their theorem decomposes such an operator into unitary, pure isometric, pure coisometric and truncated-shift parts, keeping the multiplicity at each finite order. Here we know the exact reducing decomposition. We want to change it by a compact perturbation.

This direct sum already appears in \cite[first example in \S22, Examples~20, p.~210]{Muller} and is included in the family of \cite[Corollary 5.26, p.~126]{HerreroI}. Taking one copy of each finite block and no unilateral-shift summands in Herrero's corollary gives $\Jor$, after identifying the block bases. The corollary records its pseudonilpotence, in the terminology of that source, and norm and spectral radius one. Its proof uses nilpotent approximation in operator norm and the general pseudonilpotence criterion of Apostol and Salinas \cite[Lemma~4.3, p.~335]{ApostolSalinas75}, reproduced in \cite[Lemma~5.25, p.~126]{HerreroI}. Approximating $\Jor$ in norm by nilpotents leaves open what a compact change can accomplish. In the next theorem write ${\mathcal W}=\overline{{\mathcal W}_0}$, with ${\mathcal W}_0$ from Section~\ref{sec:orbit}, and write $\bigoplus_j H_j^{\rm alg}$ for the finite-support vectors. On this model we call the closed span of the $e_i^{(j)}$ for $j>i$ the \emph{$i$th layer}.

\begin{theorem}[Properties of the Jordan-block sum]\label{thm:N}
\begin{enumerate}
\item $\Ran\Jor$ is closed and $\gamma(\Jor)=1$, while $\Ker\Jor=\overline{\operatorname{span}}\{e_0^{(j)}\}$ and $(\Ran\Jor)^\perp=\overline{\operatorname{span}}\{e_{j-1}^{(j)}\}$ are infinite-dimensional and $\Rinf(\Jor)=0$. In particular, $\Jor$ is not Kato.
\item $\Jor^+e_i^{(j)}=e_{i+1}^{(j)}$ for $i\le j-2$ and $\Jor^+e_{j-1}^{(j)}=0$; the orbit ${\mathcal W}_0$ contains $\bigoplus_j H_j^{\rm alg}$, hence is dense in $H$, and $P_{(\Ran\Jor)^\perp}\Jor^{+k}P_{\Ker\Jor}=e_{k}^{(k+1)}\otimes e_0^{(k+1)}$ has rank one.
\item $\pi(\Jor)$ is a Kato element and $\gamma_e(\Jor)=1$. Hence $\gamma_e(\Jor-\lambda I)\ge1-3|\lambda|$, and $\Jor$ satisfies the hypothesis of Problem 1. Proposition~\ref{prop:general-conorm} gives the exact value $1-|\lambda|$ for $|\lambda|<1$.
\item $\Ker(\Jor-\lambda I)=0$ for every $\lambda\ne0$. For $0<|\lambda|\le1$, $\Ran(\Jor-\lambda I)$ is dense and not closed, and $\Jor-\lambda I+K$ is not upper semi-Fredholm for any compact $K$; for $|\lambda|>1$, $\Jor-\lambda I$ is invertible.
\item The closed orbit is $H$, so ${\mathcal W}\cap(\Ran\Jor)^\perp\ne0$ and the graph condition of Theorem~\ref{thm:graph} below fails; the vectors $x_j:=e_{j-1}^{(j)}\in\Jor^{+(j-1)}\Ker\Jor$ form an orthonormal ``diagonal'' sequence with $P_{(\Ran\Jor)^\perp}x_j=x_j$.
\end{enumerate}
\end{theorem}
\begin{proof}
(1) $J_j$ is an isometry from $\operatorname{span}\{e_1,\dots,e_{j-1}\}$ onto $\operatorname{span}\{e_0,\dots,e_{j-2}\}$, so $\gamma(J_j)=1$ for $j\ge2$, while $J_1=0$ and $\gamma(J_1)=+\infty$. Consequently $\gamma(\Jor)=1$. Each $\Jor^n$ is block-diagonal with $P_{H_j}\Jor^n=J_j^nP_{H_j}$, so $P_{H_j}\Rinf(\Jor)\subseteq\Ran(J_j^n)=0$ for $n\ge j$. Hence $P_{H_j}\Rinf(\Jor)=0$ for every $j$ and $\Rinf(\Jor)=0$.

(2) Each $J_j$ is a partial isometry, so $J_j^+=J_j^*$. Its powers satisfy $(J_j^+)^ie_0^{(j)}=e_i^{(j)}$ for $0\le i<j$, proving that ${\mathcal W}_0$ contains every block basis vector and hence the algebraic direct sum. For fixed $k$, the projection onto the block tops annihilates $(J_j^+)^ke_0^{(j)}$ unless $j=k+1$. The surviving vector is $e_k^{(k+1)}$, which gives the stated rank-one formula.

(3) Put $R=\Ran\Jor$. By (2) all $P_{R^\perp}\Jor^{+k}P_{\Ker\Jor}$ have rank one. Proposition~\ref{prop:orbit}(2) gives the Kato property in the quotient. Since $|\Jor|$ is a projection with infinite-dimensional range and kernel, its image is a projection distinct from both zero and the unit. Thus $\sigma_e(|\Jor|)=\{0,1\}$ and $\gamma_e(\Jor)=1$. Applying \cite[Theorem~12.27]{Muller} to $L_{\pi(\Jor)}$ gives the stated estimate. In particular, for $|\lambda|<1/6$ we obtain the lower bound $1/2$.

(4) For $\lambda\ne0$, every $J_j-\lambda I$ is invertible. Thus $\Jor-\lambda I$ is injective and its range contains every finitely supported vector, so is dense. If $|\lambda|>1$, the Neumann series gives invertibility because $\|\Jor/\lambda\|<1$.

For $0<|\lambda|\le1$ we can cancel all but the last coordinate of the image of $x$. The equations $x_{i+1}=\lambda x_i$ with $x_0=1$ give
\[
 x_\lambda^{(j)}=\sum_{i=0}^{j-1}\lambda^i e_i^{(j)},\qquad
 (J_j-\lambda I)x_\lambda^{(j)}=-\lambda^j e_{j-1}^{(j)} .
\]
At $|\lambda|=1$ the residual has norm one, but the trial vector has norm $\sqrt j$. In fact,
\[
 \|x_\lambda^{(j)}\|^2=\sum_{i=0}^{j-1}|\lambda|^{2i}
 \ge\max\{1,j|\lambda|^{2j}\}.
\]
The unit vectors $\tilde x_j=x_\lambda^{(j)}/\|x_\lambda^{(j)}\|$ therefore have image norms at most $\min\{|\lambda|^j,j^{-1/2}\}\to0$. Injectivity makes them admissible in the conorm test. Hence the range is not closed.

Suppose $A=\Jor-\lambda I+K$ is upper semi-Fredholm for some compact $K$. Then $V=(\Ker A)^\perp$ has finite codimension and $A$ is bounded below on $V$. Distinct blocks are orthogonal, so $\tilde x_j\rightharpoonup0$. Both $K\tilde x_j$ and $(I-P_V)\tilde x_j$ tend to zero in norm. Consequently $\|P_V\tilde x_j\|\to1$, while
\[
 \|AP_V\tilde x_j\|
 \le \|(\Jor-\lambda I)\tilde x_j\|+\|K\tilde x_j\|
       +\|A\|\,\|(I-P_V)\tilde x_j\|\longrightarrow0 .
\]
This contradicts the lower bound on $V$.

(5) The identity $\Jor^{+i}e_0^{(j)}=e_i^{(j)}$ for $i\le j-1$ shows that the orbit contains every block basis vector. Its closure is therefore $H$, and the asserted top vectors form an orthonormal sequence.
\end{proof}

\begin{remark}[The blocks as truncated shifts]\label{rem:truncated}
(i) For $0<|\lambda|<1$, the normalized vectors used in the proof have residual norm at most $|\lambda|^j$. Thus the ordinary conorm vanishes, while the essential conorm has the positive lower bound in item (3) when $|\lambda|<1/3$. Proposition~\ref{prop:general-conorm} below proves the exact value $1-|\lambda|$, for this sequence and for every sequence of block lengths tending to infinity.
(ii) Uniformly bounded block sizes do not give a Calkin--Kato operator: if all sizes are at most $d$, then the Calkin image is nilpotent. A nilpotent multiplication operator on the nonzero algebra $\Calk$ cannot be Kato, since its hyperrange is zero and the Kato condition would force it to be injective.
(iii) Concatenate the block bases, and let $S$ be the unilateral shift in that order. If $Q_0$ is the projection onto the bottoms of the blocks, then $\Jor=S^*(I-Q_0)$. Indeed the factor $I-Q_0$ kills the bottoms, and on each remaining coordinate $S^*$ moves down one level within the same block.
\end{remark}

\section{Preserving a choice of preimages}\label{sec:graph}

The \emph{ascent} of $T$ is the first $k\ge0$ for which $\Ker T^k=\Ker T^{k+1}$, or infinity if there is no such $k$. What does the Kato condition require when the kernel is nonzero?

\begin{proposition}[Infinite ascent]\label{prop:ascent}
A Kato operator with nonzero kernel has infinite ascent. Consequently a Kato operator of the form $\Jor+K$, $K$ compact, has infinite ascent and $\dim\Ker(\Jor+K-\lambda I)=\infty$ for all $\lambda$ near $0$.
\end{proposition}
\begin{proof}
If $T$ is Kato with $M=\Rinf(T)$, then $\Ker T\subseteq M$ by the definition of Kato and $TM=M$ by \cite[Theorem 12.15(iii)]{Muller}. Choose $0\ne x_1\in\Ker T\subseteq M$ and recursively $x_{n+1}\in M$ with $Tx_{n+1}=x_n$. Inductively $T^nx_n=0$ and $T^{n-1}x_n=x_1\ne0$. Thus $x_n\in\Ker T^n\setminus\Ker T^{n-1}$ for every $n\ge1$, and the ascent is infinite.

Now suppose $\widehat T=\Jor+K$ is Kato. The ranges of $\widehat T-\lambda I$ are closed for all sufficiently small $|\lambda|$ \cite[Theorem~12.2]{Muller}. At a nonzero point of this disk with $|\lambda|\le1$, finite nullity would contradict Theorem~\ref{thm:N}(4). At zero, finite nullity would make $\widehat T$ upper semi-Fredholm and hence so would $\Jor$, by stability under compact perturbations \cite[Theorem~16.16]{Muller}. But $\Ker\Jor$ contains every block bottom. Thus the nullity is infinite throughout a neighborhood of zero, and the first assertion applies to $\widehat T$.
\end{proof}

Suppose we wish to keep both the kernel $N$ and the particular preimages selected by $T^+$. By \eqref{eq:inner-orbit}, the corrected range should then contain ${\mathcal W}=\overline{{\mathcal W}_0}$. Can we make it the graph of a compact map $G:R\to R^\perp$ over the old range?

If $w=r+Gr$, the component in $R$ forces $r=P_Rw$. Thus
\[
                  G(P_Rw)=P_{R^\perp}w\qquad(w\in {\mathcal W}).
\]
We need to recover $w$ continuously from $P_Rw$ and to make its other component a compact function of that data. These are precisely the two requirements in the next theorem.

\begin{theorem}[The graph criterion]\label{thm:graph}
Let $\Ran T=R$ be closed, $N=\Ker T$, ${\mathcal W}:=\overline{{\mathcal W}_0}$. Suppose (i) $P_R|_{\mathcal W}$ is bounded below and (ii) $P_{R^\perp}|_{\mathcal W}$ is compact. Define $G(P_Rw)=P_{R^\perp}w$ for $w\in {\mathcal W}$, $G=0$ on $R\ominus P_R{\mathcal W}$ and on $R^\perp$. Then $G$ is compact, $G^2=0$, and $\widehat T:=(I+G)T$ is Kato with $\widehat T-T$ compact, $\Ker\widehat T=N$, $\Ran\widehat T=(I+G)R$, $\widehat TT^+\widehat T=\widehat T$.
\end{theorem}
\begin{proof}
By (i), $P_R|_{\mathcal W}$ has closed range and bounded inverse from $P_R{\mathcal W}$ onto ${\mathcal W}$. Thus
\[
 G=(P_{R^\perp}|_{\mathcal W})(P_R|_{\mathcal W})^{-1}P_{P_R{\mathcal W}}
\]
is defined on all of $H$ and is compact by (ii). It maps into $R^\perp$ and vanishes there, so $G^2=0$ and $(I+G)^{-1}=I-G$. Hence $\Ran\widehat T=(I+G)R$ is closed and $\Ker\widehat T=N$. Since $GP_R=G$ and $T^+G=0$,
\[
 \widehat TT^+=(I+G)P_R=P_R+G,\qquad T^+\widehat T=T^+T .
\]
The first product fixes $(I+G)R$ and the second fixes $\Ran T^+\subseteq N^\perp$. It follows that
\[
\widehat TT^+\widehat T=\widehat T,\qquad
T^+\widehat TT^+=T^+,\qquad I-T^+\widehat T=P_N.
\]
Thus $T^+$ is a reflexive generalized inverse of $\widehat T$, although it need not be its Moore--Penrose inverse. If $n\in N$ and $k\ge0$, then $w=T^{+k}n\in {\mathcal W}$ and
\[
(\widehat TT^+-I)w=G(P_Rw)-P_{R^\perp}w=0.
\]
Consequently $(I-\widehat TT^+)T^{+k}P_N=0$ for every $k\ge0$. Criterion \eqref{eq:inner-orbit}, applied to $(\widehat T,T^+)$, proves that $\widehat T$ is Kato. Finally $\widehat T-T=GT$ is compact.
\end{proof}

\begin{remark}[Why the graph construction cannot stop at a finite stage]\label{cor:fg}
Let $\Ran T=R$ be closed and $N=\Ker T$. If, for some integer $m\ge0$, the sum $Y_m=V_0+\dots+V_m$ of $V_k:=\overline{T^{+k}N}$ is closed, contains $V_{m+1}$, satisfies $Y_m\cap R^\perp=0$, and $P_{R^\perp}|_{V_k}$ is compact for $k\le m$, then $N=\{0\}$.

The inclusions $T^+V_k\subseteq V_{k+1}$ and $V_{m+1}\subseteq Y_m$ make $Y_m$ invariant under $T^+$. It contains $N$, hence contains ${\mathcal W}_0$ and its closure. Conversely each $V_k$ lies in ${\mathcal W}$, so ${\mathcal W}=Y_m$.

The addition map $\bigoplus_{k=0}^m V_k\to Y_m$ is a bounded surjection between Banach spaces. By the open mapping theorem each unit vector of $Y_m$ can be written as $\sum_{k=0}^m w_k$, with $w_k\in V_k$ and $\|w_k\|\le C$ for a common $C$. Its image under $P_{R^\perp}$ therefore belongs to a finite sum of relatively compact sets. This proves compactness on $Y_m$ without needing a unique decomposition.

If $P_R|_{Y_m}$ were not bounded below, we could find unit vectors $w_n\in Y_m$ with $P_Rw_n\to0$. Pass to a subsequence on which $P_{R^\perp}w_n$ converges. Then $w_n=P_Rw_n+P_{R^\perp}w_n$ converges along it to a unit vector in $Y_m\cap R^\perp$, a contradiction. Theorem~\ref{thm:graph} now applies.

Let $\widehat T$ be the corrected operator given by the graph construction, so that $\Ker\widehat T=N$ and $\widehat TT^+w=w$ on ${\mathcal W}$. For $u\in N$, all iterates $T^{+k}u$ belong to ${\mathcal W}$, and successively cancelling one step gives
\[
 \widehat T^k T^{+k}u=u,\qquad \widehat T^{k+1}T^{+k}u=0 .
\]
Consequently $\widehat T^{m+1}$ vanishes on $V_0,\ldots,V_m$ by continuity, and hence on $Y_m$. But $T^{+(m+1)}u\in V_{m+1}\subseteq Y_m$, so
\[
 u=\widehat T^{m+1}T^{+(m+1)}u=0.
\]
Thus in this special case $T$ itself is already Kato. For a nonzero kernel the graph construction must allow the orbit to continue beyond every finite stage.
\end{remark}

For $\Jor$ the tests at every fixed step have rank one, yet ${\mathcal W}=H$. The projection $P_R|_{\mathcal W}$ kills the entire space of tops, and $P_{R^\perp}|_{\mathcal W}$ fixes its orthonormal basis. Both graph hypotheses fail. We therefore let the inverse change and ask what it can do on a long block.

\section{Necessary estimates for compact Kato corrections}\label{sec:errors}

Starting from a block bottom, $j-1$ applications of $\Jor^+$ take us to the top, a unit vector orthogonal to $\Ran\Jor$. For a Kato operator, every Moore--Penrose inverse iterate of a kernel vector stays in the range by Proposition~\ref{prop:orbit}(1). How far must the two sequences of iterates separate if we start them close together?

Throughout this section suppose that $\widehat T=\Jor+K$ is Kato with $K$ compact. Put $s=\gamma(\widehat T)>0$ and $E=\Ran\widehat T$. Since $E$ is closed, $\widehat T^+$ inverts the restriction of $\widehat T$ to $(\Ker\widehat T)^\perp$ on $E$ and vanishes on $E^\perp$. Thus $\|\widehat T^+\|=1/s$. We can compare the two inverse steps modulo compact operators, since
\[
\pi(\widehat T^+)=\pi(\widehat T)^+=\pi(\Jor)^+=\pi(\Jor^+).
\]
Indeed, the quotient map preserves the four Penrose equations, and their solution is unique \cite[Theorem 5]{HM1}. Hence $C=\widehat T^+-\Jor^+$ is compact. Set
\[
\kappa_j:=\|KP_{H_j}\|,\qquad \kappa_j^*:=\|K^*P_{H_j}\|,\qquad c_j:=\|CP_{H_j}\|,\qquad \eta_j:=\|Ke_0^{(j)}\|/s.
\]
All four quantities tend to zero. For every compact $L$, the projections $P_{H_j}$ converge to zero uniformly on the compact closure of the image of the unit ball under $L^*$, by strong convergence and $\|P_{H_j}\|=1$. Thus $\|LP_{H_j}\|=\|P_{H_j}L^*\|\to0$.

\begin{lemma}[Projection of block tops onto the corrected range]\label{lem:top}
One has
\[
\|P_Ee_{j-1}^{(j)}\|^2\le\kappa_j^*/s.
\]
In particular, $\dist(e_{j-1}^{(j)},\Ran\widehat T)\to1$.
\end{lemma}
\begin{proof}
Let $e=e_{j-1}^{(j)}$ and $x=\widehat T^+e$, so $\widehat Tx=P_Ee$ and $\|x\|\le1/s$. Then $\|P_Ee\|^2=\langle\widehat Tx,e\rangle=\langle\Jor x,e\rangle+\langle Kx,e\rangle=\langle x,K^*e\rangle$, because $e\perp\Ran\Jor$. Cauchy--Schwarz and $\|K^*e\|\le\kappa_j^*$ give the stated estimate.
\end{proof}

\begin{lemma}[Approximation of inverse chains]\label{lem:chain}
There are $u_j\in\Ker\widehat T$ with $\|u_j-e_0^{(j)}\|\le\eta_j$, and the vectors $m_j^{(k)}:=\widehat T^{+k}u_j$ lie in $\Rinf(\widehat T)\subseteq E$. Moreover
\[
\big\|m_j^{(j-1)}-e_{j-1}^{(j)}\big\|\ \le\ \eta_j+(c_j+\|C\|\eta_j)\sum_{i=0}^{j-2}\|\widehat T^+\|^{i}.
\]
\end{lemma}
\begin{proof}
Take $u_j=P_{\Ker\widehat T}e_0^{(j)}$. Then
\[
\|e_0^{(j)}-u_j\|=\|\widehat T^+\widehat Te_0^{(j)}\|
=\|\widehat T^+Ke_0^{(j)}\|\le\eta_j .
\]
The proof of Proposition~\ref{prop:orbit}(1) gives $\widehat T^+\Rinf(\widehat T)\subseteq\Rinf(\widehat T)$. Since $u_j$ belongs to the hyperrange, so does every $m_j^{(k)}$.

To separate the initial error from the errors in the inverse steps, start both iterations at $u_j$. Their difference $D_k=m_j^{(k)}-\Jor^{+k}u_j$ satisfies
\[
D_0=0,\qquad D_k=\widehat T^+D_{k-1}+C\Jor^{+(k-1)}u_j .
\]
We can use $c_j$ on the part coming from $e_0^{(j)}$. The difference $u_j-e_0^{(j)}$ may have components outside $H_j$. For $1\le k\le j-1$ we have
\[
\|C\Jor^{+(k-1)}u_j\|
\le\|Ce_{k-1}^{(j)}\|+\|C\|\,\|u_j-e_0^{(j)}\|
\le c_j+\|C\|\eta_j ,
\]
since $\|\Jor^+\|=1$. Iteration gives
$\|D_k\|\le(c_j+\|C\|\eta_j)\sum_{i=0}^{k-1}\|\widehat T^+\|^i$.
At $k=j-1$ we add at most $\eta_j$ to replace $\Jor^{+(j-1)}u_j$ by $e_{j-1}^{(j)}$. The sum is empty for $j=1$.
\end{proof}

\begin{theorem}[A lower bound for the block errors]\label{thm:cost}
If $\widehat T=\Jor+K$ is Kato, then for all large $j$
\[
\eta_j+(c_j+\|C\|\eta_j)\sum_{i=0}^{j-2}\|\widehat T^+\|^{i}\ \ge\ \big(1-\kappa_j^*/s\big)^{1/2}.
\]
Consequently one of the following holds:
\begin{enumerate}
\item[(A)] \emph{amplification:} $\|\widehat T^+\|>1$, i.e.\ $\gamma(\widehat T)<1$;
\item[(R)] \emph{rotation:} $\|\widehat T^+\|\le1$ and $\liminf_j j(c_j+\|C\|\eta_j)\ge1$ (hence $\liminf_j j\max\{c_j,\|C\|\eta_j\}\ge\tfrac12$). This is a lower bound on the combined block errors, not separate lower bounds on both $C$ and $K$.
\end{enumerate}
\end{theorem}
\begin{proof}
For $e=e_{j-1}^{(j)}$, Lemma~\ref{lem:top} and membership of $m_j^{(j-1)}$ in $E$ give, for all sufficiently large $j$,
\[
(1-\kappa_j^*/s)^{1/2}\le(1-\|P_Ee\|^2)^{1/2}
=\dist(e,E)\le\|e-m_j^{(j-1)}\|.
\]
Lemma~\ref{lem:chain} bounds the last term from above. Unless (A) holds, each term of the geometric sum is at most one. Thus
\[
(j-1)(c_j+\|C\|\eta_j)\ge (1-\kappa_j^*/s)^{1/2}-\eta_j\longrightarrow1 .
\]
The larger summand is at least half the sum, which gives (R).
\end{proof}

\begin{remark}[Essential conorm and singular values]\label{rem:essential-conorm}
Closed range excludes the spectrum of $|\widehat T|$ from $(0,s)$. Since $\gamma_e(\widehat T)=\gamma_e(\Jor)=1$, the remaining interval $[s,\theta]$ for fixed $0<\theta<1$ misses the essential spectrum. Its spectral projection has finite rank, since infinitely many isolated eigenvalues there would have an accumulation point in the same interval. This argument allows positive eigenvalues of finite multiplicity to accumulate at $1$ from below.

In alternative (A) of Theorem~\ref{thm:cost} the geometric factor grows exponentially with the number of steps. In (R) even errors of order $1/j$ can add up to order one. Neither estimate contradicts compactness.
\end{remark}

\section{Hyperrange geometry and adjoint estimates}\label{sec:adjoint}

In Section~\ref{sec:errors} the distance of a block top from the corrected range forced an error in the comparison of inverse chains. Can we measure the separation at every level without following an individual chain? The hyperrange contains the whole corrected chain and is invariant under both $\widehat T$ and $\widehat T^+$. This lets us compare successive distances in either direction.

We continue to assume that $\widehat T=\Jor+K$ is Kato with $K$ compact. Write $s=\gamma(\widehat T)$, $\widehat T^+=\Jor^++C$ and
\[
M:=\Rinf(\widehat T),\qquad M_{\rm ker}:=\overline{\Ninf(\widehat T)}.
\]
By the Kato structure results in \cite[Corollary~12.4 and Theorems~12.2, 12.15, 12.17, 12.21]{Muller}, $M$ is closed, $\widehat TM=M$, and $\Ker\widehat T\subseteq M_{\rm ker}\subseteq M$. The adjoint is Kato with $\Rinf(\widehat T^*)=M_{\rm ker}^\perp$ and maps $M_{\rm ker}^\perp$ onto itself. On $M$, the surjection $A=\widehat T|_M$ has $\delta_M=\gamma(A)>0$. Hence $A^*=P_M\widehat T^*|_M$ is bounded below by $\delta_M$. On $M^\perp$ the compression $\widehat T_{M^\perp}=P_{M^\perp}\widehat T|_{M^\perp}$ is bounded below by some $\delta_\perp>0$. Indeed, for $x\in M^\perp$,
\[
\dist(\widehat Tx,M)=\inf_{m\in M}\|\widehat T(x-m)\|
\ge s\inf_{m\in M}\dist(x-m,\Ker\widehat T)\ge s\|x\|,
\]
using $\widehat TM=M$ and $\Ker\widehat T\subseteq M$. For the $j$-th block put
\[
\alpha_k^{(j)}:=\dist(e_k^{(j)},M)=\|P_{M^\perp}e_k^{(j)}\|,\qquad \beta_k^{(j)}:=\|P_{M_{\rm ker}}e_k^{(j)}\|\qquad(0\le k\le j-1).
\]

\begin{proposition}[Endpoint separation in the hyperrange]\label{prop:geom}
\begin{enumerate}
\item For each fixed $k$: $\alpha_k^{(j)}\to0$ as $j\to\infty$ (the $k$-th level from the bottom is asymptotically in $M$), and $\beta_0^{(j)}\to1$.
\item For each fixed $k$: $\|P_Me_{j-1-k}^{(j)}\|\to0$ as $j\to\infty$. Hence $\beta_{j-1-k}^{(j)}\to0$ as well: each fixed level from the top is asymptotically orthogonal to the full hyperrange.
\item There is $c_0>0$ with $\alpha_{j-1}^{(j)}\ge c_0$ for all large $j$ (the tops stay away from $M$).
\end{enumerate}
\end{proposition}
\begin{proof}
(1) Fix $k$. By the proof of Proposition~\ref{prop:orbit}(1),
$P_{M^\perp}\widehat T^{+k}P_{\Ker\widehat T}=0$.
Replacing $\widehat T^+$ by $\Jor^+$ changes its $k$-th power by a compact operator. The kernel projections differ by
\[
P_{\Ker\widehat T}-P_{\Ker\Jor}
=\Jor^+\Jor-\widehat T^+\widehat T=-\Jor^+K-C\Jor-CK,
\]
also compact. Thus $P_{M^\perp}\Jor^{+k}P_{\Ker\Jor}$ is compact. Its values on the orthonormal sequence $e_0^{(j)}$, $j>k$, are $P_{M^\perp}e_k^{(j)}$, so $\alpha_k^{(j)}\to0$. Also $\Ker\widehat T\subseteq M_{\rm ker}$ and Lemma~\ref{lem:chain} give
$1\ge\beta_0^{(j)}\ge\|P_{\Ker\widehat T}e_0^{(j)}\|\ge1-\eta_j$.
(2) Let $Q_{t,k}$ project onto the closed span of $e_{j-1-k}^{(j)}$ for $j>k$. Invariance of $M$ gives $P_M\widehat T^*=P_M\widehat T^*P_M$, and therefore
\[
(A^*)^{k+1}P_MQ_{t,k}
=P_M(\widehat T^*)^{k+1}Q_{t,k}
=P_M\bigl((\widehat T^*)^{k+1}-(\Jor^*)^{k+1}\bigr)Q_{t,k}.
\]
Indeed, $(\Jor^*)^{k+1}Q_{t,k}=0$, and the difference of powers is compact since $\widehat T^*-\Jor^*=K^*$ is compact. For $y\in M$ we have $\|(A^*)^{k+1}y\|\ge \delta_M^{k+1}\|y\|$. Its inverse on its closed range, extended by zero on the orthogonal complement in $M$, gives a bounded left inverse. Thus $P_MQ_{t,k}$ is compact. Evaluating on $e_{j-1-k}^{(j)}$ gives the asserted limit and $M_{\rm ker}\subseteq M$ gives the limit for $\beta$. The bound $\delta_M^{-(k+1)}$ on the left inverse involves the number of levels traversed.

(3) Item (2) with $k=0$ yields $\alpha_{j-1}^{(j)}\to1$. In particular, one may take $c_0=1/2$ for all sufficiently large $j$.
\end{proof}

The endpoint limits force the distances $\alpha_k^{(j)}$ to increase by $1-o(1)$ in total. To bound each increment we first move the nearest point in $M$ up one level with $\widehat T^+$. In the opposite direction we have the lower bound for the compression of $\widehat T$.

\begin{proposition}[One-step estimates along a block]\label{prop:updown}
Let $c_j=\|CP_{H_j}\|$, $\kappa_j=\|KP_{H_j}\|$ and $\nu_j:=\|KP_{M^\perp}P_{H_j}\|$; all tend to $0$. For $0\le k\le j-2$:
\begin{enumerate}
\item[(up)] $\alpha_{k+1}^{(j)}\le s^{-1}\alpha_k^{(j)}+c_j$;
\item[(down)] $\alpha_k^{(j)}\ge \delta_\perp\,\alpha_{k+1}^{(j)}-\kappa_j-2\nu_j$.
\end{enumerate}
Consequently, if $s\ge1$ then $\limsup_j j\,c_j\ge c_0$; and if $\delta_\perp\ge1$ then $\limsup_j j(\kappa_j+2\nu_j)\ge c_0$.
\end{proposition}
\begin{proof}
(up) Since $P_Me_k^{(j)}\in M=\Rinf(\widehat T)$ and $\widehat T^+M\subseteq M$, the vector $m':=\widehat T^+P_Me_k^{(j)}$ lies in $M$, and
\[
m'=(\Jor^++C)\big(e_k^{(j)}-P_{M^\perp}e_k^{(j)}\big)=e_{k+1}^{(j)}-\widehat T^+P_{M^\perp}e_k^{(j)}+Ce_k^{(j)}.
\]
Hence $\alpha_{k+1}^{(j)}\le s^{-1}\alpha_k^{(j)}+c_j$.

(down) Put $e=e_{k+1}^{(j)}$ and $x=P_{M^\perp}e$. Since $\widehat TP_Me\in M$, projecting $\Jor e=\widehat TP_Me-KP_Me+\Jor x$ gives
\[
P_{M^\perp}e_k^{(j)}=P_{M^\perp}\Jor x-P_{M^\perp}KP_Me .
\]
Both terms involve projections that can take us outside $H_j$. This accounts for the two occurrences of $\nu_j$ in
\[
\begin{aligned}
\|P_{M^\perp}\Jor x\|&\ge\|\widehat T_{M^\perp}x\|-\|Kx\|
\ge \delta_\perp\alpha_{k+1}^{(j)}-\nu_j,\\
\|P_{M^\perp}KP_Me\|&\le\|Ke\|+\|Kx\|\le\kappa_j+\nu_j.
\end{aligned}
\]
Subtraction gives (down). Here $\nu_j\to0$ by compactness of $KP_{M^\perp}$.
For the first consequence, suppose $s\ge1$. Since the distances $\alpha_k^{(j)}$ are nonnegative, (up) gives $\alpha_{k+1}^{(j)}-\alpha_k^{(j)}\le c_j$. For $j\ge2$, summing over $k=0,\ldots,j-2$ yields
\[
\alpha_{j-1}^{(j)}\le\alpha_0^{(j)}+(j-1)c_j.
\]
Here $\alpha_0^{(j)}\le\|Ke_0^{(j)}\|/s\to0$, while Proposition~\ref{prop:geom} gives $\alpha_{j-1}^{(j)}\ge c_0$ for all large $j$. Thus $j c_j\ge(j-1)c_j\ge c_0-\alpha_0^{(j)}$ for all such $j$, and $\limsup_j j c_j\ge c_0$.

If $\delta_\perp\ge1$, (down) and nonnegativity give $\alpha_k^{(j)}\ge\alpha_{k+1}^{(j)}-\kappa_j-2\nu_j$. Summing over the same $j-1$ steps gives
\[
\alpha_0^{(j)}\ge\alpha_{j-1}^{(j)}-(j-1)(\kappa_j+2\nu_j).
\]
The same endpoint estimates now give $j(\kappa_j+2\nu_j)\ge(j-1)(\kappa_j+2\nu_j)\ge c_0-\alpha_0^{(j)}$ for all large $j$, and hence $\limsup_j j(\kappa_j+2\nu_j)\ge c_0$.
\end{proof}

When $s<1$, the factor $s^{-1}$ in (up) can amplify earlier errors. Another way to measure the change along the block is to keep just the coefficient of the inverse iterate at the corresponding level. The unperturbed shift passes this coefficient down unchanged.

\begin{proposition}[Coefficient identity]\label{prop:coef}
Let $u_j\in\Ker\widehat T$ with $\|u_j-e_0^{(j)}\|\to0$ and $m^{(k)}:=\widehat T^{+k}u_j$. Write $a_k:=\langle m^{(k)},e_k^{(j)}\rangle$. Then for $1\le k\le j-1$,
\[
a_{k-1}-a_k=\langle m^{(k)},K^*e_{k-1}^{(j)}\rangle,
\]
and hence
\[
\|K^*P_{H_j}\|\sum_{k=1}^{j-1}\|\widehat T^{+k}u_j\|\ \ge\ |a_0-a_{j-1}|\ \ge\ 1-o(1)-\|m^{(j-1)}\|\,\big(\|K^*P_{H_j}\|/s\big)^{1/2}.
\]
In particular, if the chains are bounded, $\sup_{k<j}\|\widehat T^{+k}u_j\|\le B$, then $\|K^*P_{H_j}\|\ge(1-o(1))/(jB)$.
\end{proposition}
\begin{proof}
Each $m^{(k-1)}$ belongs to the hyperrange, so $\widehat Tm^{(k)}=m^{(k-1)}$. Since $\Jor^*e_{k-1}^{(j)}=e_k^{(j)}$,
\[
a_{k-1}=\langle m^{(k)},\widehat T^*e_{k-1}^{(j)}\rangle
=a_k+\langle m^{(k)},K^*e_{k-1}^{(j)}\rangle .
\]
Summation and Cauchy--Schwarz give the first inequality. We have $a_0\to1$ and, since $m^{(j-1)}\in E$, Lemma~\ref{lem:top} gives
\[
|a_{j-1}|=|\langle m^{(j-1)},P_Ee_{j-1}^{(j)}\rangle|
\le\|m^{(j-1)}\|(\kappa_j^*/s)^{1/2}.
\]
This proves the second inequality. For one bound $B$ valid for all $j$ and $0\le k<j$, the last expression is $o(1)$ and the sum of the chain norms is at most $(j-1)B$. Hence $jB\kappa_j^*\ge1-o(1)$.
\end{proof}

\begin{remark}[Block-diagonal perturbations and inverse-chain growth]\label{rem:engine}
(i) In finite dimensions a Kato operator is invertible. Its restriction to the hyperrange is onto and hence injective, and the kernel lies in that hyperrange. If $\bigoplus_j(J_j+K_j)$ were Kato with $\bigoplus_jK_j$ compact, each block would be Kato. Indeed, projecting the preimages of a block kernel vector onto its reducing block puts that vector in every power range there. Thus every block would be invertible, while
\[
\gamma(J_j+K_j)\le\|(J_j+K_j)e_0^{(j)}\|=\|K_je_0^{(j)}\|\longrightarrow0,
\]
contradicting closed range of the injective direct sum. A perturbation supported in finitely many blocks also fails, because it leaves an infinite reducing tail with nonzero kernel and zero hyperrange.

(ii) In Proposition~\ref{prop:coef}, compactness gives $\kappa_j^*\to0$. To make the displayed bound on $|a_{j-1}|$ tend to zero we still need control of the product $\|m^{(j-1)}\|\sqrt{\kappa_j^*}$. A uniform bound on the chains suffices. Without it the error term in the lower bound can even tend to infinity for a Kato correction. We shall verify this after constructing the shifts in Theorem~\ref{thm:rk2-common}.

(iii) How much control comes from closed range and compactness of the perturbation alone? Take $0<\varepsilon_j<1$ with $\varepsilon_j\to0$ and $j\varepsilon_j\to\infty$. Write $\boldsymbol{\varepsilon}=(\varepsilon_j)_{j\ge1}$. Then
\[
T_{\boldsymbol{\varepsilon}}=\bigoplus_j(1-\varepsilon_j)J_j
\]
is a compact perturbation of $\Jor$. Indeed, truncating $T_{\boldsymbol{\varepsilon}}-\Jor$ after block $m$ leaves a tail of norm at most $\sup_{j>m}\varepsilon_j\to0$. Since $1-\varepsilon_j\to1$ and every factor is positive, $a:=\inf_j(1-\varepsilon_j)>0$. Thus $\|T_{\boldsymbol{\varepsilon}} x\|\ge a\|x\|$ on $(\Ker T_{\boldsymbol{\varepsilon}})^\perp$, proving closed range. On block $j$ its Moore--Penrose chain satisfies
\[
(T_{\boldsymbol{\varepsilon}}^+)^{j-1}e_0^{(j)}
=(1-\varepsilon_j)^{-(j-1)}e_{j-1}^{(j)},\qquad
-(j-1)\log(1-\varepsilon_j)\ge(j-1)\varepsilon_j\longrightarrow\infty.
\]
Hence the top norm tends to infinity. Every block bottom lies in the kernel, while the projection of $\Ran T_{\boldsymbol{\varepsilon}}^n$ onto block $j$ is zero for $n\ge j$. The hyperrange is therefore zero, so this operator is not Kato.
\end{remark}

The difficulty in both arguments is the repeated use of $\widehat T^+$. At level $h$, only the component of $e_h^{(j)}$ in $M$ needs a preimage in $M$. What if we choose that preimage afresh at each level and move the remaining component up by the contraction $\Jor^*$? The contribution from that component would be at most the old distance. We must account for the discrepancy between the two steps.

\section{The occupancy inequality and Schatten obstructions}\label{sec:occ}

The distance changes by nearly one across a long block. Its length determines how many steps can share that change. We therefore allow general lengths and ask which sequences are compatible with one Schatten correction. We first compute the essential conorm. This will also isolate the singular direction that can be removed if we fix the spectral parameter in advance.

Through Remark~\ref{rem:threshold} let $\mathbf d=(d_j)_{j\ge1}$ be a sequence of positive integers with $d_j\to\infty$, and write
\[
H=\bigoplus_{j\ge1}H_j,\qquad \dim H_j=d_j,\qquad
\Jor_{\mathbf d}=\bigoplus_{j\ge1}J_{d_j}.
\]
The basis of $H_j$ is $e_0^{(j)},\ldots,e_{d_j-1}^{(j)}$, with the same backward-shift convention as in Section~\ref{sec:one}. The lengths need not be increasing or distinct. Let $Q_0$ and $Q_t$ project onto all block bottoms and all block tops, respectively. The special case $d_j=j$ gives the operator $\Jor$ studied in Section~\ref{sec:one}. All statements about $\Jor$ without a subscript continue to concern that original sequence. From Corollary~\ref{cor:mirror} to the end of the section we take $d_j=j$.

\begin{proposition}[General block sums and their essential conorm]\label{prop:general-conorm}
The operator $\Jor_{\mathbf d}$ has closed range, $\gamma(\Jor_{\mathbf d})=1$, and $\Rinf(\Jor_{\mathbf d})=\{0\}$. Its Calkin image is Kato, and
\begin{equation}\label{eq:exact-general-conorm}
\gamma_e(\Jor_{\mathbf d}-\lambda I)=1-|\lambda|
\qquad (|\lambda|<1),
\end{equation}
including $\lambda=0$.
\end{proposition}
\begin{proof}
The partial-isometry equations are
\[
\Jor_{\mathbf d}^*\Jor_{\mathbf d}=I-Q_0,\qquad
\Jor_{\mathbf d}\Jor_{\mathbf d}^*=I-Q_t,\qquad
\Jor_{\mathbf d}^+=\Jor_{\mathbf d}^*.
\]
They give closed range and conorm one, because there are infinitely many blocks of dimension at least two. For each fixed block, its projection of $\Ran\Jor_{\mathbf d}^n$ is zero once $n\ge d_j$, proving the hyperrange assertion. For fixed $k\ge0$, the operator $Q_t(\Jor_{\mathbf d}^*)^kQ_0$ is supported exactly on blocks of length $k+1$. There are finitely many such blocks, so this operator has finite rank. Proposition~\ref{prop:orbit}(2) gives the Kato property in the Calkin algebra. The hypothesis $d_j\to\infty$ ensures that each fixed length occurs only finitely often. Unbounded lengths alone could still leave infinitely many blocks of length one.

Fix $\lambda=r\zeta$ with $0<r<1$ and $|\zeta|=1$. On a block of dimension $d$ let $U_de_h=\zeta^he_h$. Then $U_d^*J_dU_de_h=\zeta e_{h-1}$ for $h\ge1$ and the bottom maps to zero. Thus
\[
U_d^*(J_d-\lambda I)U_d=\zeta(J_d-rI).
\]
Taking the direct sum of these unitaries preserves the spectrum of the modulus in the quotient as well. For the real parameter, $J_d^*J_d$ differs from the identity only at the bottom. This gives
\[
B_d=(J_d-rI)^*(J_d-rI)=F_d-e_0\otimes e_0,
\qquad F_d=(1+r^2)I-r(J_d+J_d^*).
\]
The entries of $F_d$ are constant along each diagonal. In coordinates the eigenvalue equation is
\[
(1+r^2)x_h-r(x_{h-1}+x_{h+1})=\nu x_h
\quad(0\le h<d),\qquad x_{-1}=x_d=0.
\]
Taking $x_h=\sin((h+1)\theta)$ enforces the first boundary condition and gives $x_{h-1}+x_{h+1}=2\cos\theta\,x_h$. The second condition holds for $\theta=k\pi/(d+1)$, $1\le k\le d$. These $d$ nonzero vectors give distinct increasing eigenvalues
\[
\nu_{d,k}=1+r^2-2r\cos\frac{k\pi}{d+1},\qquad 1\le k\le d,
\]
of $F_d$. Write $0<\mu_{d,1}\le\cdots\le\mu_{d,d}$ for the eigenvalues of $B_d$, positive since $J_d-rI$ is invertible. For $d\ge2$ we claim
\begin{equation}\label{eq:second-singular-edge}
\nu_{d,1}\le\mu_{d,2}\le\nu_{d,2}.
\end{equation}
By the minimum--maximum principle, $\mu_{d,2}$ is the minimum over two-dimensional subspaces of the maximum Rayleigh quotient there. Each such subspace contains a unit vector orthogonal to $e_0$. On that vector the quotient for $B_d$ equals the quotient for $F_d$, at least $\nu_{d,1}$. On the span of the first two sine vectors, $B_d\le F_d$ gives the upper bound $\nu_{d,2}$. Both bounds tend to $\delta_r=(1-r)^2$, and $\nu_{d,1}\ge\delta_r$. Thus $\mu_{d,2}\to\delta_r$ and $\mu_{d,k}\ge\delta_r$ for every $k\ge2$.

Only the first eigenvalue can approach zero. To cancel the first $d-1$ coordinates of $(J_d-rI)v$ we need $v_{h+1}=rv_h$. Taking $v_d=\sum_{h=0}^{d-1}r^he_h$ gives $(J_d-rI)v_d=-r^de_{d-1}$ and $\|v_d\|\ge1$, so
\[
0<\mu_{d,1}\le r^{2d}\longrightarrow0.
\]

Let $B=(\Jor_{\mathbf d}-rI)^*(\Jor_{\mathbf d}-rI)=\bigoplus_jB_{d_j}$. For $t=0$ or $t=\delta_r$, take unit eigenvectors $u_j$ for $\mu_{d_j,1}$ or $\mu_{d_j,2}$, respectively, on the tail with $d_j\ge2$. These are orthonormal and $(B-tI)u_j\to0$. An inverse modulo compact operators would give $L(B-tI)=I+F$ for some bounded $L$ and compact $F$, impossible since $Fu_j\to0$ but $\|u_j\|=1$. Hence $0,\delta_r\in\sigma_e(B)$.

To exclude $0<t<\delta_r$, choose the tail so that $r^{2d_j}<t/2$ throughout. Every other eigenvalue besides $\mu_{d_j,1}$ is at least $\delta_r$, so the distance from $t$ to the block spectrum is at least $\min\{t/2,\delta_r-t\}$. By self-adjointness,
\[
\|(B_{d_j}-tI)^{-1}\|\le\max\{2/t,\,1/(\delta_r-t)\}.
\]
The direct sum of these inverses on the tail, extended by zero on the finitely many initial blocks, is a two-sided inverse for $B-tI$ modulo finite rank. Hence $\sigma_e(B)\cap(0,\delta_r)=\varnothing$. Functional calculus in the Calkin algebra and the conorm formula from Section~\ref{sec:intro} now give $\gamma_e(\Jor_{\mathbf d}-rI)=\sqrt{\delta_r}=1-r$.

At $\lambda=0$, $I-Q_0$ is a projection with infinite rank and infinite corank, so its Calkin spectrum is $\{0,1\}$ and the essential conorm is one. This proves the formula at the center as well.
\end{proof}

For the remainder of the occupancy argument assume, towards a necessary condition, that
\[
\widehat T=\Jor_{\mathbf d}+K\text{ is Kato},\qquad K\text{ compact}.
\]
Put $M=\Rinf(\widehat T)$, $P=P_M$ and $Q=I-P$. To implement the split at the end of Section~\ref{sec:adjoint}, we need a bounded operator ${\LiftInv}$ that solves $\widehat T {\LiftInv}x=Px$ with ${\LiftInv}x\in M$ for every $x\in H$. We recall the Hilbert-space argument. The invariance calculation is the one in \cite[Proposition 2.4(2)]{Mbekhta87}. See also \cite[Theorem 12.15]{Muller}.

\begin{lemma}[A bounded right inverse on the hyperrange]\label{lem:hyperrange}
For every bounded Kato operator $T$, the ranges $\Ran T^n$ and $M_T=\Rinf(T)$ are closed, $T^+M_T\subseteq M_T$, and $TM_T=M_T$. Thus
\[
{\LiftInv}=T^+P_{M_T},\qquad {\LiftInv}(H)\subseteq M_T,\qquad T{\LiftInv}=P_{M_T}.
\]
\end{lemma}
\begin{proof}
Write $E_0=P_{\Ker T}$ and $R_n=\Ran T^n$, starting with $R_0=H$. If $R_n$ is closed and $Tx_m$ converges with $x_m\in R_n$, then $z_m=(I-E_0)x_m$ remains in $R_n$, because $\Ker T\subseteq R_n$. On $(\Ker T)^\perp$, $T$ is bounded below by $\gamma(T)>0$. Hence $z_m$ is Cauchy and converges in $R_n$, proving that $R_{n+1}$ is closed. Induction and intersection give closedness of every $R_n$ and $M_T$.

For $y\in M_T$ and each $n\ge1$, choose $w_n$ with $y=T^{n+1}w_n$. Then
\[
T^+y=T^nw_n-E_0T^nw_n\in R_n.
\]
Therefore $T^+y\in M_T$, and $TT^+y=y$ since $y\in\Ran T$. This proves the remaining assertions, including the case $M_T=\{0\}$.
\end{proof}

In the present setting take ${\LiftInv}=\widehat T^+P$. For each $x\in H$, the preceding lemma and the defining property of the Moore--Penrose inverse show that ${\LiftInv}x$ is the unique preimage of $Px$ in $M\cap(\Ker\widehat T)^\perp$. In particular, $\widehat T{\LiftInv}=P$ and $Q{\LiftInv}=0$.

For a basis vector $e$ below the top, the next vector is $\Jor_{\mathbf d}^*e$. Its part coming from $Qe$ has norm at most $\|Qe\|$. For the remaining part, substitute $P=\Jor_{\mathbf d}{\LiftInv}+K{\LiftInv}$ to obtain
\[
\Jor_{\mathbf d}^*P=(I-Q_0){\LiftInv}+\Jor_{\mathbf d}^*K{\LiftInv} .
\]
After applying $Q$, the term ${\LiftInv}$ disappears. This leaves two errors. One contains $K$ explicitly. For the other we need to see how far the block bottoms lie from $M$.

\begin{lemma}[Ideal membership of the two error operators]\label{lem:Cs}
The operators
\[
C_1=QQ_0{\LiftInv},\qquad C_2=K{\LiftInv}
\]
are compact. If $K\in\mathcal S_p$ for any $0<p<\infty$, then $C_1,C_2\in\mathcal S_p$, with
\[
\|C_1\|_{\mathcal S_p}\le\|\widehat T^+\|\,\|{\LiftInv}\|\,\|K\|_{\mathcal S_p},
\qquad
\|C_2\|_{\mathcal S_p}\le\|{\LiftInv}\|\,\|K\|_{\mathcal S_p}.
\]
\end{lemma}
\begin{proof}
The identity $I-\widehat T^+\widehat T=P_{\Ker\widehat T}$ and $\Ker\widehat T\subseteq M$ give $Q=Q\widehat T^+\widehat T$. Since $\Jor_{\mathbf d}Q_0=0$, we obtain
\begin{equation}\label{eq:ideal}
QQ_0=Q\widehat T^+\widehat TQ_0=Q\widehat T^+KQ_0.
\end{equation}
Thus $C_1=Q\widehat T^+KQ_0{\LiftInv}$ and $C_2=K{\LiftInv}$. These are products of bounded operators with $K$. For compact $K$ and bounded $B,E$, its singular values satisfy
\[
s_n(BKE)\le\|B\|\,\|E\|\,s_n(K).
\]
Indeed, for $\operatorname{rank}F<n$, the rank of $BFE$ is less than $n$ and
$\|BKE-BFE\|\le\|B\|\,\|E\|\,\|K-F\|$. Taking the infimum over $F$ proves the inequality by the approximation characterization of singular values. Taking $p$-th powers and summing gives both assertions, even for $p<1$. The factorization in \eqref{eq:ideal} also preserves any two-sided operator ideal containing $K$, without an adjoint-stability hypothesis.
\end{proof}

\begin{theorem}[Occupancy inequality]\label{thm:occ}
Extending the distance notation of Section~\ref{sec:adjoint} to the lengths $d_j$, put $\alpha_h^{(j)}=\|Qe_h^{(j)}\|$ for $0\le h<d_j$. Then
\[
\alpha_0^{(j)}\longrightarrow0,\qquad
\alpha_{d_j-1}^{(j)}\longrightarrow1,
\]
and, for $0\le h\le d_j-2$,
\[
\alpha_{h+1}^{(j)}\le\alpha_h^{(j)}+
\|C_1e_h^{(j)}\|+\|C_2e_h^{(j)}\|.
\]
Consequently
\begin{equation}\label{eq:l1}
\sum_{h=0}^{d_j-2}\bigl(\|C_1e_h^{(j)}\|+\|C_2e_h^{(j)}\|\bigr)
\ge\alpha_{d_j-1}^{(j)}-\alpha_0^{(j)}=1-o(1).
\end{equation}
\end{theorem}
\begin{proof}
The bottoms $b_j=e_0^{(j)}$ and tops $t_j=e_{d_j-1}^{(j)}$ are orthonormal sequences. Since $\Ker\widehat T\subseteq M$,
\[
\|Qb_j\|\le\dist(b_j,\Ker\widehat T)
=\|\widehat T^+Kb_j\|\longrightarrow0.
\]
Also $\Jor_{\mathbf d}^*t_j=0$ and
\[
P_{\Ran\widehat T}=(\widehat T^+)^*\widehat T^*.
\]
Thus $\|Pt_j\|\le\|P_{\Ran\widehat T}t_j\|
\le\|\widehat T^+\|\,\|K^*t_j\|\to0$, proving $\|Qt_j\|\to1$. Both limits follow from compactness on orthonormal sequences.

For $0\le h\le d_j-2$ write $e=e_h^{(j)}$. The decomposition preceding Lemma~\ref{lem:Cs} gives
\[
Qe_{h+1}^{(j)}
=Q\Jor_{\mathbf d}^*Qe-C_1e+Q\Jor_{\mathbf d}^*C_2e .
\]
The contraction $Q\Jor_{\mathbf d}^*$ carries the old error with coefficient at most one. The triangle inequality gives the asserted bound on $\alpha_{h+1}^{(j)}-\alpha_h^{(j)}$. Summing these increments cancels all intermediate distances, and the endpoint limits give \eqref{eq:l1}. If $d_j=1$ both the sum and the difference vanish. Only finitely many such blocks occur.
\end{proof}

\begin{remark}[An estimate using a fixed right inverse]\label{rem:fixed-inverse}
Every column in \eqref{eq:l1} comes from one of two fixed operators. Neither depends on the level or the block. Compactness makes the individual norms small, but their number grows with $d_j$. We therefore ask how much a sum near one costs in $p$-th powers and whether the Schatten norm controls the total of those powers.
\end{remark}

\begin{lemma}[Schatten summation on an orthonormal family]\label{lem:schatten-diagonal}
If $2\le p<\infty$, $C\in\mathcal S_p$, and $(u_\nu)_\nu$ is an orthonormal family, then
\begin{equation}\label{eq:schatten-diagonal}
\sum_\nu\|Cu_\nu\|^p\le\operatorname{Tr}|C|^p=\|C\|_{\mathcal S_p}^p.
\end{equation}
\end{lemma}
\begin{proof}
Scalar Jensen inequality for the spectral measure of $C^*C$ at a unit vector $u$ gives
\[
\|Cu\|^p=\langle C^*Cu,u\rangle^{p/2}
\le\langle |C|^pu,u\rangle.
\]
Summing over a finite subfamily gives at most $\operatorname{Tr}|C|^p$ by positivity. Taking the supremum over such subfamilies proves \eqref{eq:schatten-diagonal}.
\end{proof}

For $0<p<2$, $t^{p/2}$ is concave and Jensen's inequality reverses. The failure of the desired bound is already visible for a rank-one projection onto $n^{-1/2}\sum_{i=1}^n u_i$. Its only positive singular value is one, whereas the sum of the $p$-th powers of the first $n$ column norms is $n^{1-p/2}$. Thus this argument loses control below $2$. Subsection~\ref{sec:rk2-necessity} keeps individual matrix entries of a commutator instead.

\begin{theorem}[Necessary summability for a Schatten correction]\label{thm:schatten}
Let $d_j\to\infty$ be positive integers and let $2\le p<\infty$. If $K\in\mathcal S_p$ and $\Jor_{\mathbf d}+K$ is Kato, then
\begin{equation}\label{eq:necessary-summability}
\sum_{j\ge1}d_j^{\,1-p}<\infty.
\end{equation}
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:Cs}, $C_1,C_2\in\mathcal S_p$. Choose $j_0$ so that $d_j\ge2$ and the sum in \eqref{eq:l1} is at least $1/2$ for every $j\ge j_0$. Write $a_i$ for the $m=2(d_j-1)$ column norms in this sum. H\"older's inequality gives
$1/2\le\sum_i a_i\le m^{1-1/p}(\sum_i a_i^p)^{1/p}$.
Thus
\[
\sum_{h=0}^{d_j-2}\bigl(\|C_1e_h^{(j)}\|^p+\|C_2e_h^{(j)}\|^p\bigr)
\ge \frac{2^{-p}}{[2(d_j-1)]^{p-1}}
=2^{1-2p}(d_j-1)^{1-p}.
\]
The vectors from distinct blocks are mutually orthogonal. Summing and applying Lemma~\ref{lem:schatten-diagonal} separately to $C_1$ and $C_2$ yields
\[
\sum_{j\ge j_0}(d_j-1)^{1-p}
\le 2^{2p-1}\bigl(\|C_1\|_{\mathcal S_p}^p+\|C_2\|_{\mathcal S_p}^p\bigr)<\infty.
\]
Since $d_j^{1-p}\le(d_j-1)^{1-p}$ on this tail, adding the finitely many initial terms proves \eqref{eq:necessary-summability}.
\end{proof}

\begin{corollary}[The original Hilbert--Schmidt obstruction]\label{thm:HS}
For the original operator $\Jor=\bigoplus_{j\ge1}J_j$, no $K\in\mathcal S_p$ with $0<p\le2$ makes $\Jor+K$ Kato. The hypothesis of Problem 1 holds with $\varepsilon=c=1/2$, but no such correction satisfies its uniform conclusion. For each fixed $|\lambda|<1$, there is nevertheless one $K_\lambda\in\bigcap_{0<p<\infty}\mathcal S_p$ with
\[
\gamma(\Jor+K_\lambda-\lambda I)=1-|\lambda|.
\]
\end{corollary}
\begin{proof}
For $p=2$ and $d_j=j$, the series in \eqref{eq:necessary-summability} is harmonic. For $0<p<2$, the inclusion $\mathcal S_p\subseteq\mathcal S_2$ follows from $s_n(K)^2\le s_n(K)^p$ once $s_n(K)\le1$. Thus even at the level of Hilbert--Schmidt corrections there can be no Kato correction. For $|\lambda|<1/2$, Proposition~\ref{prop:general-conorm} gives $\gamma_e(\Jor-\lambda I)=1-|\lambda|\ge1/2$. A single $K$ giving a uniform positive ordinary-conorm bound on any disk about zero would make $\Jor+K$ Kato by Proposition~\ref{prop:red}. The pointwise assertion follows from Proposition~\ref{prop:pointwise-schatten} below. For this model it strengthens the compact attainment theorem of Mbekhta and Paul \cite[Theorem 2]{MbP}, which prescribes no Schatten ideal.
\end{proof}

\begin{corollary}[Logarithmic block lengths]\label{cor:log}
Let
\[
d_j=\lceil\log(j+1)\rceil\quad(j\ge1),\qquad
\Jor_{\log}=\bigoplus_{j\ge1}J_{d_j},
\]
where $\log$ is the natural logarithm. Then $\pi(\Jor_{\log})$ is Kato,
\[
\gamma_e(\Jor_{\log}-\lambda I)=1-|\lambda|\quad(|\lambda|<1),
\]
and $\Jor_{\log}+K$ is not Kato for any $K\in\mathcal S_p$, for any $0<p<\infty$. In particular, $\Jor_{\log}$ satisfies the hypothesis of Problem 1 with $\varepsilon=c=1/2$, but no correction belonging to any finite Schatten class gives a uniform positive ordinary-conorm bound on any neighborhood of zero.
\end{corollary}
\begin{proof}
The essential conorm is unchanged by slowing the growth of the lengths. The series in \eqref{eq:necessary-summability} counts every block, however. Here $d_j\to\infty$ and the singleton $d_1=1$ lies outside the tail needed in that proof. Fix $p\ge2$. If $2^n\le j<2^{n+1}$, then $\log(j+1)\le(n+1)\log2$ and hence $d_j\le n+2$. Since $1-p<0$,
\[
\sum_{j=2^n}^{2^{n+1}-1}d_j^{1-p}
\ge\frac{2^n}{(n+2)^{p-1}}.
\]
Thus the necessary series diverges for every finite $p\ge2$. Theorem~\ref{thm:schatten} excludes each such correction. For $0<p<2$, use $\mathcal S_p\subseteq\mathcal S_2$. The same fixed sequence works for all these exponents. The Calkin--Kato and essential-conorm assertions follow from Proposition~\ref{prop:general-conorm}, and the uniform-conorm conclusion follows as in Corollary~\ref{thm:HS}.
\end{proof}

\begin{remark}[Limits of the summability obstruction]\label{rem:threshold}
Both exclusions just proved also follow from Theorem~\ref{thm:rk2-criterion}. For the original lengths $d_j=j$, the series $\sum_jj^{1-p}$ converges when $p>2$. The converse to the necessary condition \eqref{eq:necessary-summability} follows from the independent construction in Theorem~\ref{thm:rk2-criterion} for unweighted Jordan sums. Theorem~\ref{thm:rk2-original} gives one correction for all $p>2$. Thus the original model has the exact finite-Schatten threshold $p=2$, with no correction at that endpoint.

For any $d_j\to\infty$, the operator $C=\bigoplus_jd_j^{-1}I_{H_j}$ is compact, while
\[
\sum_{h=0}^{d_j-1}\|Ce_h^{(j)}\|=1,
\qquad
\sum_{h=0}^{d_j-2}\|Ce_h^{(j)}\|=1-d_j^{-1}.
\]
Each $d_j^{-1}$ contributes $d_j$ singular values, so $\operatorname{Tr}|C|^p=\sum_jd_j^{1-p}$. For logarithmic lengths this diverges for $p\ge2$ by the preceding calculation and for $0<p<2$ by comparison with the case $p=2$. This diagonal example illustrates the accumulation of column norms for a compact operator. It gives no candidate for the correction. In particular, compactness of the two error operators alone is compatible with \eqref{eq:l1}.

Qualitative compact corrections for both models follow from Herrero's earlier compact-normal-form result \cite[Corollary~4.10(4)]{Herrero81} and Davidson's later classification \cite[Theorem~2(d)]{Davidson84}; Theorem~\ref{thm:rk1-positive} gives an alternative proof. Theorem~\ref{thm:rk2-criterion} gives a direct ideal-sensitive converse for this block class. Abstract sufficiency follows also from Herrero's exchanges and the norm-ideal absorption theorem \cite[Theorem~2.4]{Voiculescu79}, with its added-representation hypothesis verified in Section~\ref{sec:rk2}. These existence arguments are separate from the occupancy estimate. The shift normal form gives a simultaneous correction; the compact attainment theorem of \cite{MbP} and Proposition~\ref{prop:pointwise-schatten} give corrections chosen separately at each spectral parameter.
\end{remark}

We now return to the original lengths $d_j=j$.

\begin{corollary}[The adjoint version]\label{cor:mirror}
Let $\widehat T=\Jor+K$ be Kato with $K$ compact, $M_{\rm ker}=\overline{\Ninf(\widehat T)}$, and $\beta_h^{(j)}=\|P_{M_{\rm ker}}e_h^{(j)}\|$. There are compact operators $C_1',C_2'$ such that, for $1\le h\le j-1$,
\[
\beta_{h-1}^{(j)}\le\beta_h^{(j)}+\|C_1'e_h^{(j)}\|+\|C_2'e_h^{(j)}\|,
\qquad
\sum_{h=1}^{j-1}\bigl(\|C_1'e_h^{(j)}\|+\|C_2'e_h^{(j)}\|\bigr)\ge1-o(1).
\]
If $K\in\mathcal S_p$ for any $0<p<\infty$, the primed operators also belong to $\mathcal S_p$.
\end{corollary}
\begin{proof}
In block $j$ put $f_k^{(j)}=e_{j-1-k}^{(j)}$. Then $\Jor^* f_k^{(j)}=f_{k-1}^{(j)}$ for $k\ge1$ and $\Jor^*f_0^{(j)}=0$. Thus the bottom projection in this basis is $Q_t$. By Section~\ref{sec:adjoint}, $\widehat T^*=\Jor^*+K^*$ is Kato with hyperrange $M_{\rm ker}^\perp$. The right inverse and error operators for these data are
\[
{\LiftInv}'=(\widehat T^*)^+P_{M_{\rm ker}^\perp},\qquad
C_1'=P_{M_{\rm ker}}Q_t{\LiftInv}',\qquad C_2'=K^*{\LiftInv}'.
\]
Lemma~\ref{lem:Cs} gives compact errors $C_1',C_2'$, in $\mathcal S_p$ whenever $K\in\mathcal S_p$, since $K^*$ has the same singular values as $K$.

For $1\le h\le j-1$, take $k=j-1-h$ in Theorem~\ref{thm:occ}. The step from $f_k^{(j)}$ to $f_{k+1}^{(j)}$ goes from $e_h^{(j)}$ to $e_{h-1}^{(j)}$, and their distances to $M_{\rm ker}^\perp$ are $\beta_h^{(j)}$ and $\beta_{h-1}^{(j)}$. This gives the required inequality. Summing gives the lower bound $\beta_0^{(j)}-\beta_{j-1}^{(j)}=1-o(1)$ by Proposition~\ref{prop:geom}.
\end{proof}

For both $d_j=j$ and $d_j=\lceil\log(j+1)\rceil$ the essential conorm is $1-|\lambda|$ on the open unit disk. The obstructions to one correction on a neighborhood differ. What does it cost to attain this value at a single point for the original lengths? The proof of Proposition~\ref{prop:general-conorm} singled out at most one singular value per block below $1-|\lambda|$. Deleting the least singular value turns its direction into a kernel direction, which the reduced minimum modulus omits.

This is the finite-block version of the spectral removal used by Mbekhta and Paul \cite[proof of Theorem~1, pp.~245--246]{MbP}. We refine their compact attainment theorem \cite[Theorem 2]{MbP} for the original model by estimating the deleted singular values in every finite Schatten class.

\begin{proposition}[Pointwise corrections in every finite Schatten class]\label{prop:pointwise-schatten}
Let $\Jor=\bigoplus_{j\ge1}J_j$. For each fixed $\lambda\in\C$ with $|\lambda|<1$, there is a block-diagonal operator
\[
K_\lambda\in\bigcap_{0<p<\infty}\mathcal S_p
\]
such that
\begin{equation}\label{eq:pointwise-attainment}
\gamma(\Jor-\lambda I+K_\lambda)=1-|\lambda|.
\end{equation}
One may take $K_0=0$. If $r=|\lambda|>0$, each block of $K_\lambda$ has rank one, and
\begin{equation}\label{eq:pointwise-ideal-bound}
\|K_\lambda\|=r,\qquad
\operatorname{Tr}|K_\lambda|^p\le\frac{r^p}{1-r^p}
\quad(0<p<\infty).
\end{equation}
In particular, the range of $\Jor-\lambda I+K_\lambda$ is closed. The same $K_\lambda$ works for all $p$, but it is chosen separately for each $\lambda$.
\end{proposition}
\begin{proof}
At $\lambda=0$, use $K_0=0$ and $\gamma(\Jor)=1$. Now fix $0<r=|\lambda|<1$ and put $A_j=J_j-\lambda I$. These finite matrices are invertible. Let $s_j>0$ be the least singular value of $A_j$, choose a unit vector $v_j$ with $A_j^*A_jv_j=s_j^2v_j$, and let $P_j$ be the orthogonal projection onto $\C v_j$. Define
\[
K_{\lambda,j}=-A_jP_j,\qquad
B_{\lambda,j}=A_j+K_{\lambda,j}=A_j(I-P_j).
\]
The only nonzero singular value of $K_{\lambda,j}$ is $s_j$. The geometric vector $w_j=\sum_{h=0}^{j-1}\lambda^he_h^{(j)}$ gives
\[
A_jw_j=-\lambda^je_{j-1}^{(j)},\qquad
s_j\le\frac{r^j}{(\sum_{h=0}^{j-1}r^{2h})^{1/2}}\le r^j.
\]
Thus $K_\lambda=\bigoplus_{j\ge1}K_{\lambda,j}$ is compact, since its tail after block $m$ has norm at most $r^{m+1}$. The identity $K_{\lambda,j}^*K_{\lambda,j}=P_jA_j^*A_jP_j=s_j^2P_j$ gives
\[
|K_\lambda|=\bigoplus_{j\ge1}s_jP_j,
\qquad
\operatorname{Tr}|K_\lambda|^p=\sum_{j\ge1}s_j^p
\le\sum_{j\ge1}r^{jp}=\frac{r^p}{1-r^p}.
\]
This diagonal formula gives the estimate for every $p>0$, including $p<1$. Since $s_1=r$ and $s_j\le r^j\le r$, it also gives $\|K_\lambda\|=r$.

The projection $P_j$ commutes with $A_j^*A_j$. Consequently
\[
B_{\lambda,j}^*B_{\lambda,j}=(I-P_j)A_j^*A_j(I-P_j)
\]
has one zero eigenvalue and retains all the other squared singular values of $A_j$. For $j\ge2$, denote the second smallest singular value of $A_j$ by $s_{j,2}$. The phase reduction and estimates in the proof of Proposition~\ref{prop:general-conorm}, specifically \eqref{eq:second-singular-edge}, give
\[
s_{j,2}\ge1-r,\qquad s_{j,2}\longrightarrow1-r.
\]
The first block $B_{\lambda,1}$ is zero. For $B_\lambda=\Jor-\lambda I+K_\lambda=\bigoplus_j B_{\lambda,j}$ one has
\[
\Ker B_\lambda=\bigoplus_{j\ge1}\C v_j.
\]
If $x=(x_j)\perp\Ker B_\lambda$, then $x_1=0$, $x_j\perp v_j$, and
\[
\|B_\lambda x\|^2=\sum_{j\ge2}\|A_jx_j\|^2
\ge(1-r)^2\sum_{j\ge2}\|x_j\|^2=(1-r)^2\|x\|^2.
\]
This proves closed range and $\gamma(B_\lambda)\ge1-r$. Unit right singular vectors for $s_{j,2}$, chosen orthogonal to $v_j$ and supported in block $j$, belong to $(\Ker B_\lambda)^\perp$ and have image norms tending to $1-r$. Hence equality holds, proving \eqref{eq:pointwise-attainment}.
\end{proof}

The first block of $B_\lambda$ is zero, even for $\lambda=0$. Thus $e_0^{(1)}$ belongs to its kernel and lies outside its range. Exact attainment at the chosen point therefore leaves $B_\lambda$ non-Kato. For $d_j=j$, fixing $\lambda$ lets the same $K_\lambda$ serve every $p>0$, with no regularity in $\lambda$ required. One Hilbert--Schmidt correction attaining the formula throughout a disk about zero would contradict Corollary~\ref{thm:HS}. The next section constructs a single compact correction that attains the formula throughout the open unit disk. It works for logarithmic lengths as well.

\section{Positive compact lifting for growing Jordan blocks}\label{sec:rk1-positive}

In a block of length $d$ the bottom vector has a preimage under $J_d^{d-1}$ and none under $J_d^d$. The top vector is missing from the range. Can a compact change put the entire kernel of the corrected operator on a summand where every power is onto, and the orthogonal complement of its range on a different summand?

Let $S$ be the unilateral forward shift on $\ell^2(\mathbb N_0)$, given by $Se_i=e_{i+1}$ for $i\ge0$. The pair $S^*\oplus S$ separates the two defects in just this way. The backward shift is onto and kills $e_0$. The forward shift is injective and $(\Ran S)^\perp=\C e_0$.

Except in Corollary~\ref{cor:rk1-length-classification}, we assume in this section that $d_j$ are positive integers tending to infinity. We use $\mathsf N_{\mathbf d}=\bigoplus_{j\ge1}J_{d_j}$ with the convention of Section~\ref{sec:occ}. Grouping blocks of equal length gives finite multiplicities $\mu_k=\#\{j:d_j=k\}$ for each $k$, with infinitely many $\mu_k$ nonzero. These are the hypotheses of Herrero's Corollary~4.10(4) \cite[p.~196, proof on p.~198]{Herrero81}. Up to unitary equivalence and a compact error we obtain countably many copies of $S^*\oplus S$. Davidson's later classification gives the same conclusion \cite[Theorem~2(d)]{Davidson84}. Estimates in Schatten ideals require further work, carried out in Section~\ref{sec:rk2} both by a construction on the blocks and by combining Herrero's exchange with \cite[Theorem~2.4]{Voiculescu79}.

\paragraph{Davidson's classification and fixed-order projections.}
Let $Q_0,Q_t$ project onto the block bottoms and tops, respectively. Each has infinite rank, so for $v=\pi(\mathsf N_{\mathbf d})$ both $1-v^*v=\pi(Q_0)$ and $1-vv^*=\pi(Q_t)$ are nonzero. Moreover, $v$ is a power partial isometry. Indeed, each positive power of a block shifts the surviving basis vectors down by the same number of levels and annihilates the others. The partial-isometry identity passes to the direct sum and then to the quotient.

To detect a particular length $m\ge1$, start at the top, descend $m-1$ levels and project onto the bottom. Put
\[
 A_m=Q_0\mathsf N_{\mathbf d}^{m-1}Q_t,\qquad
 P_m=\sum_{h=0}^{m-1}(\mathsf N_{\mathbf d}^*)^h A_mA_m^*\mathsf N_{\mathbf d}^h.
\]
On a block of length $m$, $A_m$ maps the top to the bottom and kills every other basis vector. On every other block $A_m$ vanishes. Thus $A_mA_m^*$ selects the bottoms of the length-$m$ blocks, and the $h$-th summand of $P_m$ selects their level $h$. This gives exactly Davidson's fixed-order projection after passage to the quotient. Each $P_m$ has finite rank, so in the quotient there is no nilpotent part in the sense of that classification.

The two nonzero defects exclude the isometric and coisometric cases. Davidson's Theorem~2(d) therefore gives \emph{strong compalence} \cite[definition on p.~81]{Davidson84}. This means that the conjugating unitary in the quotient is the image of a Hilbert-space unitary $U$. Hence the equality in the quotient gives a compact difference on $H$. With $(\infty)$ denoting countably many copies and the two summands ordered as above, we have
\[
 \mathsf N_{\mathbf d}+K=UWU^*,\qquad
 W=S^{*(\infty)}\oplus S^{(\infty)},\qquad K\in\K.
\]
This proves the compact normal form. From here one can pass directly to the shift calculation in the proof of Theorem~\ref{thm:rk1-positive} for the Kato property and the conorm on the whole open unit disk.

\paragraph{An alternative proof by unital extensions.}
How much of the normal form can we recover from the algebra generated by the image of the blocks? The two endpoint projections survive, but no fixed power carries a top to a bottom in the quotient. These relations suggest comparing the generator with one backward and one forward shift, whose defects lie in different summands. An isomorphism of the generated algebras still leaves the question of implementing it by a unitary on Hilbert space.

Let $\mathcal T=C^*(S)$ be the Toeplitz algebra and put
\[
 w=(S^*,S),\qquad \mathcal D=C^*(w)\subseteq\mathcal T\oplus\mathcal T.
\]
The calculation below will show that the generated algebra $C^*(w)$ contains the ambient unit. Write $\mathcal K_0=K(\ell^2(\mathbb N_0))$ for the compact operators on the space of one shift. We continue to use $\K$ for those on the original block space.

\begin{proposition}[The generated quotient algebra]\label{prop:rk1-quotient}
There is a unital $*$-isomorphism
\[
 \theta:\mathcal D\longrightarrow C^*(\pi(\mathsf N_{\mathbf d})),
 \qquad \theta(w)=\pi(\mathsf N_{\mathbf d}).
\]
With symbol coordinate chosen so that $\sigma(w)=z$, there is an exact sequence
\[
 0\longrightarrow \mathcal K_0\oplus\mathcal K_0
 \longrightarrow\mathcal D\xrightarrow{\sigma}C(\mathbb T)
 \longrightarrow0.
\]
\end{proposition}
\begin{proof}
Write $v=\pi(\mathsf N_{\mathbf d})$, $p=1-v^*v$ and $q=1-vv^*$. As above, $v$ is a power partial isometry and both defects are nonzero. The operator $Q_0\mathsf N_{\mathbf d}^{\,n}Q_t=A_{n+1}$ has finite rank for every $n\ge0$. In particular the case $n=0$ gives $pq=0$, so
\[
 pv^nq=0\quad(n\ge0),\qquad
 v^*v+vv^*-v^*vvv^*=1-pq=1.
\]
The generated algebra therefore contains the ambient Calkin unit. The
corresponding polynomial in $w,w^*$ is the identity of $\mathcal T\oplus\mathcal T$.

We follow Davidson's argument \cite[Proposition~1(a4), p.~82]{Davidson84}. Represent $C^*(v)$ faithfully and unitally on a Hilbert space. By the Halmos--Wallen decomposition \cite{HalmosWallen70}, $v$ in this representation is an orthogonal sum of a unitary part, copies of $S$ and $S^*$ and truncated shifts. Any of these parts may initially be absent. On a truncated shift of length $m$, choose the backward-shift basis $e_0,\ldots,e_{m-1}$. Then $pv^{m-1}q$ takes $e_{m-1}$ to $e_0$, also when $m=1$. Our relations exclude all such summands. Now $p\ne0$ forces a copy of $S^*$ and $q\ne0$ forces a copy of $S$.

Can the unitary part increase the norm of a polynomial in $v,v^*$? The projection $E_{00}=I-SS^*$ onto $\C e_0$ gives all matrix units $S^iE_{00}(S^*)^j$ in $\mathcal T$. Thus $\mathcal K_0\subset\mathcal T$. Modulo this ideal $S$ is unitary, and its spectrum is the whole circle. Indeed, conjugation by $e_n\mapsto\zeta^ne_n$ rotates $S$ by $\zeta$ for each $\zeta\in\mathbb T$, so the nonempty spectrum in the quotient is rotation invariant. Continuous functional calculus therefore identifies $\mathcal T/\mathcal K_0$ with $C(\mathbb T)$, taking the image of $S$ to $z(\zeta)=\zeta$.

For every $*$-polynomial $P$ the norm on the unitary part is consequently at most
\[
 \max_{\zeta\in\mathbb T}|P(\zeta,\overline\zeta)|\le\|P(S,S^*)\|.
\]
Since both shifts occur, we have
\[
 \|P(v,v^*)\|=\max\{\|P(S^*,S)\|,\|P(S,S^*)\|\}=\|P(w,w^*)\|.
\]
Hence $P(w,w^*)\mapsto P(v,v^*)$ extends by continuity to the asserted unital $*$-isomorphism.

Take $\sigma$ to be the symbol of the second coordinate. Its range contains $z$ and hence is $C(\mathbb T)$. The two symbols of $w$ are $(\overline z,z)$. By passage to $*$-polynomials and then to limits, if the second symbol is $f$, the first is $\zeta\mapsto f(\overline\zeta)$. Thus both coordinates of any element of $\Ker\sigma$ are compact. Conversely, $1-w^*w=(E_{00},0)$ and $1-ww^*=(0,E_{00})$ belong to $\mathcal D$. Writing $E_{ij}=S^iE_{00}(S^*)^j$, we obtain
\[
 (w^*)^i(1-w^*w)w^j=(E_{ij},0),\qquad
 w^i(1-ww^*)(w^*)^j=(0,E_{ij}).
\]
Hence $\mathcal K_0\oplus\mathcal K_0\subseteq\mathcal D$, proving exactness.

For the same identifications in the finite sections approach, see Roch \cite[Propositions~7 and~22, Corollaries~4--5]{Roch16}. Writing $q$ for Roch's $\widetilde p$, we have $N_v=\{n\ge0:pv^nq\ne0\}=\varnothing$. Both defects are nonzero. We have interchanged the two coordinates.
\end{proof}

\paragraph{Comparing the two maps into the Calkin algebra.}
For a separable infinite-dimensional Hilbert space $\mathcal H$ write $\mathcal C(\mathcal H)=B(\mathcal H)/K(\mathcal H)$, with quotient map $\pi_{\mathcal H}$. In particular, $\pi_H=\pi$. An extension of $\mathcal D$ by $K(\mathcal H)$ is described by its \emph{Busby map} $\tau:\mathcal D\to \mathcal C(\mathcal H)$, a $*$-homomorphism giving the image of each element modulo the compacts. In the injective case the extension algebra can be realized as $\pi_{\mathcal H}^{-1}(\tau(\mathcal D))$ with quotient map $\tau^{-1}\pi_{\mathcal H}$. For a split unital extension we have $\tau=\pi_{\mathcal H}\rho$ for a unital representation $\rho$ on $\mathcal H$.

One map is already at hand, namely $\theta$ followed by inclusion in $\Calk$. The shift pair will give us a split map. We want the two maps to be \emph{strongly unitarily equivalent}, that is, conjugate by the image of a Hilbert-space unitary after identifying the spaces. Evaluating that conjugacy at $w$ would give the required compact difference. The group in Lemma~\ref{lem:rk1-ext} compares maps after allowing a split unital summand on each side. Lemma~\ref{lem:rk1-absorb} will remove those summands.

\begin{lemma}[Ordinary and strong-unital obstruction groups]\label{lem:rk1-ext}
The algebra $\mathcal D$ is separable, nuclear, and in the bootstrap class.
Moreover
\[
 K_1(\mathcal D)=0,\qquad K_0(\mathcal D)\cong\mathbb Z^2,
 \qquad \operatorname{Ext}_{us}(\mathcal D,\mathcal K_0)=0.
\]
Here $\operatorname{Ext}_{us}$ uses unital extensions, strong unitary
equivalence, and stabilization by split unital extensions, in the conventions
of \cite[Section~2]{GabeRuiz19}.
\end{lemma}
\begin{proof}
We first compute how the two defects enter the boundary map for the symbol sequence of Proposition~\ref{prop:rk1-quotient}. The class of $z$ generates $K_1(C(\mathbb T))$, and we already have its partial-isometry lift $w$. Its two defects are
\[
 1-w^*w=(E_{00},0),\qquad 1-ww^*=(0,E_{00}).
\]
With the index convention
$\partial[u]=[1-a^*a]-[1-aa^*]$ for a partial-isometry lift $a$, the six-term
exact sequence has boundary map
\[
 \partial:K_1(C(\mathbb T))=\mathbb Z\longrightarrow
 K_0(\mathcal K_0\oplus\mathcal K_0)=\mathbb Z^2,
 \qquad n\longmapsto(n,-n).
\]
Reversing the index convention changes both signs and leaves the kernel and cokernel unchanged. The map is injective. Its image is the kernel of $(a,b)\mapsto a+b$ on $\mathbb Z^2$, so its cokernel is $\mathbb Z$. Since $K_1(\mathcal K_0\oplus\mathcal K_0)=0$, exactness identifies $K_1(\mathcal D)$ with $\Ker\partial=0$. The cokernel of $\partial$ is the kernel of the surjection $\sigma_*$ onto $K_0(C(\mathbb T))$, giving
\[
 0\longrightarrow\mathbb Z\longrightarrow K_0(\mathcal D)
 \xrightarrow{\sigma_*}\mathbb Z\longrightarrow0.
\]
The lift of the unit gives the splitting $n\mapsto n[1_{\mathcal D}]$, since $\sigma_*([1_{\mathcal D}])=1$. Thus $K_0(\mathcal D)\cong\mathbb Z^2$ and the unit class generates a direct summand. We shall need this last fact when we require equivalence of unital extensions.

First consider ordinary extensions. The ideal $\mathcal K_0\oplus\mathcal K_0$ and the quotient $C(\mathbb T)$ are separable nuclear algebras in the bootstrap class. The same holds for $\mathcal D$ by closure under extensions \cite[Section~1.1]{WillettYu24}. We may therefore use the Rosenberg--Schochet universal coefficient theorem \cite{RosenbergSchochet87} in the odd-degree formulation of \cite[equation~(4.1)]{GabeRuiz19}. Its algebraic extension terms vanish because $K_0(\mathcal D)$ is free and $K_1(\mathcal D)=0$. The two odd homomorphism terms have either target $K_1(\mathcal K_0)=0$ or source $K_1(\mathcal D)=0$. Hence
\[
 \operatorname{Ext}^{-1}(\mathcal D,\mathcal K_0)=0.
\]
What extra obstruction can remain when we keep the unit and require a Hilbert-space unitary? In the exact sequence of Gabe and Ruiz the additional term is the quotient of $\mathbb Z$ by the values of integer-valued homomorphisms on the unit class. Put
\[
 \Gamma=\{\psi([1_{\mathcal D}]):
       \psi\in\operatorname{Hom}(K_0(\mathcal D),\mathbb Z)\}.
\]
Every integer $n$ occurs by taking $\psi=n\sigma_*$, so $\Gamma=\mathbb Z$. Lemma~4.13 of \cite{GabeRuiz19} gives the exact sequence
\[
 0\longrightarrow\mathbb Z/\Gamma
 \longrightarrow\operatorname{Ext}_{us}^{-1}(\mathcal D,\mathcal K_0)
 \longrightarrow\operatorname{Ext}^{-1}(\mathcal D,\mathcal K_0).
\]
Both outside terms vanish, so the middle group vanishes as well. Nuclearity makes every unital extension invertible in the strong-unital extension monoid \cite[Remark~2.4]{GabeRuiz19}. This proves the assertion for $\operatorname{Ext}_{us}$ itself.
\end{proof}

\paragraph{Why absorption is needed.}
Let $\tau_1,\tau_2$ be two unital injective Busby maps into $\mathcal C(\mathcal H)$. By Lemma~\ref{lem:rk1-ext} and \cite[Definition~2.2]{GabeRuiz19} there are split unital extensions $\tau_1^{\mathrm{sp}},\tau_2^{\mathrm{sp}}$ such that
\[
 \tau_1\oplus\tau_1^{\mathrm{sp}}\sim_s\tau_2\oplus\tau_2^{\mathrm{sp}},
\]
where $\sim_s$ denotes strong unitary equivalence. The implementing unitary can mix the two summands. Its compression to the original spaces need not be unitary. Can we absorb each added summand into the map beside it? This would give the desired equivalence by composition.

\begin{lemma}[Removing the split summands]\label{lem:rk1-absorb}
Any two unital injective Busby maps of $\mathcal D$ into the Calkin algebra
of a separable infinite-dimensional Hilbert space are strongly unitarily
equivalent. The equivalence is implemented by the image of a
Hilbert-space unitary.
\end{lemma}
\begin{proof}
Consider $\mathcal E=\pi_{\mathcal H}^{-1}(\tau_1(\mathcal D))$. This extension algebra is unital and separable. Indeed, the algebra generated by $K(\mathcal H)$ and lifts of the images of a countable dense set in $\mathcal D$ is separable. Its image under $\pi_{\mathcal H}$ is closed and dense in $\tau_1(\mathcal D)$. Thus each element of $\mathcal E$ differs from one in the generated algebra by a compact operator, already in that algebra. The extension is essential, since any nonzero operator in $\mathcal E$ has a nonzero product with some rank-one operator.

To verify pure largeness for the unital absorption theorem, we look for a stable, full subalgebra of the compact operators in each corner arising from a noncompact element.

For $x\in\mathcal E\setminus K(\mathcal H)$ put
$L=\overline{\Ran x^*}$. Rank-one operators give
\[
 \overline{x^*K(\mathcal H)x}=K(L).
\]
Indeed, $x^*(u\otimes v)x=(x^*u)\otimes(x^*v)$, and their finite linear
combinations are dense in the compact operators supported on $L$.
If $L$ were finite-dimensional, $x^*$ and hence $x$ would have finite rank. Thus $L$ is infinite-dimensional and separable, so $K(L)$ is stable and has a countable approximate identity of finite-rank projections. It is full in $K(\mathcal H)$ because the ideal it generates is nonzero and $K(\mathcal H)$ is simple. The same calculation for $x^*$ gives the corresponding conclusion for $\overline{xK(\mathcal H)x^*}$. This verifies pure largeness.

It remains to check which split maps the theorem allows us to absorb. A unital splitting $\rho$ is weakly nuclear here. For each $k\in K(\mathcal H)$ the map $d\mapsto k^*\rho(d)k$ into $K(\mathcal H)$ is completely positive and is nuclear because $\mathcal D$ is nuclear. Thus all the split unital maps in question qualify.

The extension is separable, unital and purely large, and the ideal is stable. The unital Elliott--Kucerovsky absorption theorem \cite[Theorem~6]{ElliottKucerovsky01} now gives absorption of every split unital extension up to strong unitary equivalence. See also \cite[Remarks~2.8--2.9]{GabeRuiz19}. Gabe \cite[Introduction]{Gabe16} states the unital theorem and explains why the nonunital assertion requires additional hypotheses.

The same argument applies to $\tau_2$. For the two split maps above we obtain
\[
 \tau_1\sim_s\tau_1\oplus\tau_1^{\mathrm{sp}}
 \sim_s\tau_2\oplus\tau_2^{\mathrm{sp}}\sim_s\tau_2.
\]
By definition, each strong equivalence is implemented by the
image of a unitary in $M(K(\mathcal H))=B(\mathcal H)$
\cite[Section~2]{GabeRuiz19}. Composing the implementing unitaries proves the
required equivalence of $\tau_1$ and $\tau_2$.
\end{proof}
In the shift models below, $\otimes$ between spaces denotes the Hilbert space tensor product. We use the same symbol for its elementary tensors and for tensor products of operators.
\par
\begin{theorem}[Positive compact lifting and simultaneous conorm]\label{thm:rk1-positive}
Let $d_j$ be positive integers with $d_j\to\infty$, and put
$\mathsf N_{\mathbf d}=\bigoplus_{j\ge1}J_{d_j}$ on
$H=\bigoplus_{j\ge1}\mathbb C^{d_j}$. Let $E=\ell^2(\mathbb N_0)$ and
\[
 H_0=(\ell^2(\mathbb N_0)\otimes E)\oplus
        (\ell^2(\mathbb N_0)\otimes E),\qquad
 W=(S^*\otimes I_E)\oplus(S\otimes I_E).
\]
There is a unitary $U:H_0\to H$ such that
\[
 K=UWU^*-\mathsf N_{\mathbf d}\in K(H).
\]
The operator $\mathsf N_{\mathbf d}+K$ is Kato, and this same $K$ satisfies
\[
 \gamma(\mathsf N_{\mathbf d}+K-\lambda I)=1-|\lambda|
       \qquad(|\lambda|<1).
\]
\end{theorem}
\begin{proof}
Proposition~\ref{prop:rk1-quotient} gives a unital injective Busby map $\tau:\mathcal D\to\Calk$ taking $w$ to $\pi(\mathsf N_{\mathbf d})$. For the second map, why take infinitely many copies of the shifts? With just one copy, both defects of $w$ have rank one and would disappear on passage to the quotient. We need a representation in which every nonzero element remains noncompact. On $H_0$ put
\[
 \rho_0(a,b)=(a\otimes I_E)\oplus(b\otimes I_E),\qquad (a,b)\in\mathcal D.
\]
This is a unital representation. If $a\ne0$, choose a unit vector $x$ with $ax\ne0$ and an orthonormal sequence $(f_n)$ in $E$. The vectors $(x\otimes f_n)\oplus0$ are weakly null, and their images have constant norm $\|ax\|>0$. For $b\ne0$ the same test in the second summand gives image norm $\|bx\|>0$ with $x$ chosen for $b$. Hence $\rho_0$ is faithful and $\rho_0(\mathcal D)\cap K(H_0)=\{0\}$. It follows that $\tau_0=\pi_{H_0}\rho_0$ is unital, injective and split.

Identify $H_0$ with $H$ by any fixed unitary and apply
Lemma~\ref{lem:rk1-absorb}. Undoing that fixed identification gives a
unitary $U:H_0\to H$ with
\[
 \pi_H(U\rho_0(d)U^*)=\tau(d)\qquad(d\in\mathcal D).
\]
Since $\rho_0(w)=W$, evaluating at $d=w$ gives $\pi_H(UWU^*)=\pi_H(\mathsf N_{\mathbf d})$. Hence $K=UWU^*-\mathsf N_{\mathbf d}$ is compact.

\smallskip
\noindent\emph{The shift calculation.}
The first summand of $W$ is onto and the second is an isometry, so $W$ has closed range. Its kernel lies in the first summand, where $(S^n\otimes I_E)$ is a right inverse for $(S^*\otimes I_E)^n$. With $H_-=\ell^2(\mathbb N_0)\otimes E$ this gives
\[
 \Ker W\subseteq H_-\oplus\{0\}\subseteq\Ran W^n\qquad(n\ge1),
\]
where $H_-\oplus\{0\}$ denotes the first summand in $H_0$. Thus $W$ and its
unitary conjugate are Kato.

Fix $\lambda=re^{i\theta}$ with $0\le r<1$, taking any $\theta$ if $r=0$. Since $S$ is an isometry,
\[
 \|(S-\lambda I)x\|\ge \|Sx\|-r\|x\|=(1-r)\|x\|.
\]
How close can we come to equality? It suffices to have unit vectors for which $Sx$ is close to $e^{i\theta}x$. Matching the coordinates of $x=\sum_{k\ge0}c_ke_k$ at indices $k\ge1$ suggests $c_k=e^{-i\theta}c_{k-1}$. This would keep the modulus constant, so we stop after $m$ terms and normalize. For $m\ge1$ take
\[
 x_m=m^{-1/2}\sum_{k=0}^{m-1}e^{-ik\theta}e_k.
\]
Only the two ends fail to match. In fact
\[
 Sx_m-e^{i\theta}x_m
 =m^{-1/2}\bigl(e^{-i(m-1)\theta}e_m-e^{i\theta}e_0\bigr).
\]
The norm of this difference is $\sqrt{2/m}$. Thus the norm of $(S-\lambda I)x_m$ differs from that of $(1-r)e^{i\theta}x_m$ by at most $\sqrt{2/m}$, proving sharpness.

For $A=S^*-\lambda I$ we have $AS=I-\lambda S$. Since $\|\lambda S\|<1$, the Neumann series gives the inverse of $I-\lambda S$ and $S(I-\lambda S)^{-1}$ is a right inverse of $A$. The restriction of $A$ to $(\Ker A)^\perp$ is therefore a bounded bijection onto $\ell^2(\mathbb N_0)$. Its adjoint is $S-\overline\lambda I$ with target $(\Ker A)^\perp$. The inverse of this adjoint is the adjoint of the inverse, so the two inverse norms agree. Taking reciprocals gives
\[
 \gamma(S^*-\lambda I)=\gamma(S-\overline\lambda I)=1-r.
\]
In an orthonormal basis of $E$ each amplified pencil is an orthogonal sum of copies of the corresponding scalar pencil. A vector perpendicular to the kernel of $W-\lambda I$ is perpendicular to the kernel in each copy. Summing the squared lower bounds gives
\[
 \|(W-\lambda I)y\|^2\ge(1-r)^2\|y\|^2
 \qquad\bigl(y\perp\Ker(W-\lambda I)\bigr).
\]
For sharpness it suffices to use the forward summand alone. For a fixed unit vector $f\in E$, the vectors $0\oplus(x_m\otimes f)$ lie in this kernel complement and their image norms tend to $1-r$. Finally,
\[
 \mathsf N_{\mathbf d}+K-\lambda I=U(W-\lambda I)U^*.
\]
Unitary conjugation preserves both distances to the kernel and image norms. The same $K$ therefore gives the asserted conorm for every $|\lambda|<1$, including zero.
\end{proof}

\begin{corollary}[The projection solving the endpoint problem]\label{cor:rk1-projection}
For the correction in Theorem~\ref{thm:rk1-positive}, put $\widehat T=UWU^*$ and let
$P_-$ be the projection onto the backward-shift summand of $H_0$. Then
$P=UP_-U^*$ is an orthogonal projection with
\[
 [P,\mathsf N_{\mathbf d}]\in\K,\qquad
 (I-P)Q_0\in\K,\qquad PQ_t\in\K,
 \qquad PH=\Rinf(\widehat T).
\]
\end{corollary}
\begin{proof}
The projection $P$ commutes with $\widehat T$ because $P_-$ commutes with $W$. Put $E_0=I-\widehat T^*\widehat T$ and $F_0=I-\widehat T\widehat T^*$. The forward shift is isometric and the backward shift is onto with isometric adjoint. Hence $(I-P)E_0=0$ and $PF_0=0$. We can compare these two defects directly with the original endpoints. Since $\widehat T-\mathsf N_{\mathbf d}=K$ is compact,
\begin{align*}
 E_0-Q_0&=-(\mathsf N_{\mathbf d}^*K+K^*\mathsf N_{\mathbf d}+K^*K),\\
 F_0-Q_t&=-(\mathsf N_{\mathbf d}K^*+K\mathsf N_{\mathbf d}^*+KK^*)
\end{align*}
are compact. Hence $[P,\mathsf N_{\mathbf d}]=-[P,K]$ is compact, as are
$(I-P)Q_0=(I-P)(Q_0-E_0)$ and $PQ_t=P(Q_t-F_0)$. Finally, every power of the backward shift is onto,
whereas $\bigcap_{n\ge1}\Ran(S\otimes I_E)^n=\{0\}$, because membership
forces the first $n$ coordinates to vanish. This proves $PH=\Rinf(\widehat T)$.
\end{proof}

\begin{corollary}[Compact existence versus finite Schatten ideals]\label{cor:rk1-ideals}
The original operator $\Jor=\bigoplus_{j\ge1}J_j$ has a compact Kato
correction, but none in $\mathcal S_p$ for $0<p\le2$. The logarithmic model
$\mathsf N_{\log}=\bigoplus_jJ_{\lceil\log(j+1)\rceil}$ has a compact Kato
correction, and every compact Kato correction of that model lies in
\[
 K(H)\setminus\bigcup_{0<p<\infty}\mathcal S_p.
\]
\end{corollary}
\begin{proof}
Both sequences tend to infinity, so Theorem~\ref{thm:rk1-positive} supplies
existence. The exclusions are respectively Corollaries~\ref{thm:HS}
and~\ref{cor:log}.
\end{proof}

Where did the assumption $d_j\to\infty$ enter? It made every $A_m$ finite rank. If this fails for even one $m$, its adjoint detects a failure of the Kato condition in the quotient. We now allow arbitrary positive finite lengths.

\begin{corollary}[Exact length criterion for unweighted Jordan sums]\label{cor:rk1-length-classification}
For any sequence of positive finite integers $(d_j)_{j\ge1}$, put
$\mathsf N_{\mathbf d}=\bigoplus_jJ_{d_j}$ on $H=\bigoplus_j\mathbb C^{d_j}$.
The following are equivalent:
\[
 d_j\to\infty;\qquad
 \pi(\mathsf N_{\mathbf d})\text{ is Kato};\qquad
 \exists K\in K(H)\text{ such that }\mathsf N_{\mathbf d}+K\text{ is Kato}.
\]
\end{corollary}
\begin{proof}
For every such sequence, $\mathsf N_{\mathbf d}$ is a partial isometry with
closed range and Moore--Penrose inverse $\mathsf N_{\mathbf d}^*$.
By Proposition~\ref{prop:orbit}, its Calkin image is Kato exactly when
$Q_t(\mathsf N_{\mathbf d}^*)^kQ_0$ is compact for every $k\ge0$.
This operator is $A_{k+1}^*$. On each block of length $k+1$ it takes the bottom unit vector to the top unit vector, and it vanishes on every other block.

If $d_j$ fails to tend to infinity, infinitely many $d_j$ lie in some finite set of lengths. One length $m$ therefore occurs infinitely often. Then $A_m^*$ takes an infinite orthonormal family to an orthonormal family, which rules out compactness. For $m=1$ the test at $k=0$ is exactly the infinite-rank projection onto the singleton blocks. Conversely, if $d_j\to\infty$, every $A_m^*$ has finite rank and Theorem~\ref{thm:rk1-positive} supplies a compact Kato correction.

There is also a direct construction for this last implication. Theorem~\ref{thm:rk2-common} constructs $U$ on the blocks so that $UWU^*-\mathsf N_{\mathbf d}$ is compact, even if no finite Schatten exponent is admissible. The shift calculation in the proof of Theorem~\ref{thm:rk1-positive} then gives the Kato property of $UWU^*$ without either classification or extension theory.

Finally, suppose $\mathsf N_{\mathbf d}+K$ is Kato for some compact $K$. Its orbit coefficients in Proposition~\ref{prop:orbit}(1) are zero, hence compact. Part~(2) gives the Kato property of its image $\pi(\mathsf N_{\mathbf d}+K)=\pi(\mathsf N_{\mathbf d})$, completing the equivalence.
\end{proof}

The normal form gives a compact difference $UWU^*-\mathsf N_{\mathbf d}$. For which $p$ can we make its singular values $p$-summable? Section~\ref{sec:rk2} constructs the unitary on the given blocks and matches the Schatten obstruction with an upper bound. For the original lengths it computes the singular-value asymptotic of a specified correction. It also gives a second proof of sufficiency, including one correction common to all admissible exponents, using \cite[Theorem~2.4]{Voiculescu79}. For corrections of arbitrarily small norm, we relax the requirement of unitary equivalence to the shift pair.

\section{Constructive Schatten lifting and quantitative correction}\label{sec:rk2}
\subsection{The Schatten criterion and quantitative results}\label{sec:rk2-outcome}
Let $J_d e_h=e_{h-1}$ for $1\le h<d$, and $J_de_0=0$. Throughout,
\[
 H=\bigoplus_{j\ge1}\mathbb C^{d_j},\qquad \Jor_{\mathbf d}=\bigoplus_{j\ge1}J_{d_j},
\]
where there are countably infinitely many positive finite lengths. Write $S$ for the forward unilateral shift and
\[
 W=S^{*(\infty)}\oplus S^{(\infty)}.
\]
As in Theorem~\ref{thm:rk1-positive}, each shift acts with infinite multiplicity on $\ell^2(\mathbb N_0)\otimes E$, where $E=\ell^2(\mathbb N_0)$. In the basis $e_m\otimes\xi_\nu$, the index $m$ gives the position on a unilateral shift and $\nu$ specifies the copy. We call the sequence of basis vectors of one copy a \emph{ray}. A \emph{ray-basis unitary} sends these bases to the corresponding orthonormal rays constructed in $H$. Formula~\eqref{eq:rk2-27} will specify it. For $d_j=j$ we recover $\Jor$.

\begin{theorem}[Exact finite-Schatten criterion]\label{thm:rk2-criterion}
For every $1<p<\infty$,
\begin{equation}\label{eq:rk2-1}
 \exists K\in\mathcal S_p:\ \Jor_{\mathbf d}+K\text{ is Kato}
 \quad\Longleftrightarrow\quad
 \sum_{j\ge1}d_j^{1-p}<\infty.
\end{equation}
Under the summability condition one can construct a unitary $U$ with
\begin{equation}\label{eq:rk2-2}
 K=UWU^*-\Jor_{\mathbf d}\in\mathcal S_p.
\end{equation}
In particular, this one correction satisfies
\begin{equation}\label{eq:rk2-3}
 \gamma(\Jor_{\mathbf d}+K-\lambda I)=1-|\lambda|\qquad(|\lambda|<1).
\end{equation}
For $0<p\le1$, no such Schatten correction exists for any countably infinite sequence of these finite blocks.
\end{theorem}

For $d_j=j$ the series becomes $\sum_j j^{1-p}$. Why should the same test apply below $p=2$ for faster growing lengths? The estimate by column norms used for the Hilbert--Schmidt obstruction has a limitation there. We shall retain just one scalar entry from each column of a commutator corresponding to a non-bottom vector. These entries measure successive changes of the diagonal of a projection and can be summed even at $p=1$.

Conversely, splitting a right angle into $q$ equal angles gives an error of order $1/q$ on each of $q$ steps. This accounts for the exponent $1-p$ locally. To obtain a single operator on $H$ we have to fit the exchanges together. How many steps can we afford at each exchange? The answer affects even the leading constant in the next example.

\begin{theorem}[One explicit correction for all $p>2$]\label{thm:rk2-original}
For $\Jor=\bigoplus_{j\ge1}J_j$ there is an explicitly specified single $K$ and a ray-basis unitary $U$ such that
\[
 \Jor+K=UWU^*,\qquad
 K\in\bigcap_{p>2}\mathcal S_p,\qquad K\notin\mathcal S_2.
\]
For the particular construction in Subsection~\ref{sec:rk2-dyadic},
\begin{equation}\label{eq:rk2-4}
 \|K\|=1,\qquad
 s_m(K)\sim\frac{\pi\sqrt6}{\sqrt m}\quad(m\to\infty).
\end{equation}
Thus $K$ belongs to the weak Schatten class $\mathcal S_{2,\infty}$, defined by $\sup_m\sqrt m\,s_m(K)<\infty$. Together with Corollary~\ref{thm:HS}, the admissible finite Schatten exponents for the original model are exactly $p>2$.
\end{theorem}

Subsection~\ref{sec:rk2-small} gives Kato corrections of arbitrarily small $\mathcal S_p$ norm whenever \eqref{eq:rk2-1} holds. These small-norm results do not require the exact normal form \eqref{eq:rk2-2} or the full-disk identity \eqref{eq:rk2-3}.

\paragraph{Relation to earlier work.}
When $d_j\to\infty$, Herrero's Corollary~4.10(4) \cite{Herrero81} gives the compact normal form, as does Davidson's Theorem~2(d) \cite{Davidson84}. Berg developed gradual exchange, the separation of successive exchanges and their assembly into a compact perturbation \cite[pp.~379--382]{Berg74}, \cite[pp.~1155--1160]{Berg78}. We use real rotations as in Herrero's Lemma~4.8 and Corollary~4.9. Herrero \cite[p.~192]{Herrero81} credits an unpublished argument of Apostol and Voiculescu and points to a related argument of Berg.

How much of Schatten sufficiency follows from these results? Herrero's finite exchange already has the required order of magnitude. It uses a bilateral shift in addition to each finite block. We first explain how to remove these auxiliary shifts. Later we shall perform the exchanges entirely within the given sum and compute the singular values of the resulting correction.

\paragraph{The Herrero--Voiculescu argument.}
Suppose $d_j\to\infty$, as follows from $\sum_jd_j^{1-p}<\infty$ for a fixed $p>1$. Let $B_0$ be the bilateral shift on $\ell^2(\mathbb Z)$ and let $B=\bigoplus_{j\ge1}B_0$ act on $\mathcal H_B=\bigoplus_{j\ge1}\ell^2(\mathbb Z)$. Herrero's exchange gives a finite-rank operator $X_j$ on $\mathbb C^{d_j}\oplus\ell^2(\mathbb Z)$ for which $J_{d_j}\oplus B_0+X_j$ is unitarily equivalent to $S^*\oplus S$. One can reverse the finite basis to pass between forward and backward conventions. For the finitely many small lengths one can also cut the bilateral edge from $-1$ to $0$ and send the bottom of the finite block to the bilateral vector at $0$. The negative half then ends at $-1$, and the finite string precedes the nonnegative half. This works even for $d_j=1$.

The finite support and rotation increments in \cite[Lemma~4.8 and Corollary~4.9]{Herrero81} give rank of order at most $d_j$ and norm of order at most $1/d_j$. Since $\|X_j\|_p^p\le\operatorname{rank}(X_j)\|X_j\|^p$, we have, with an absolute constant $c_{\mathrm{ex}}$,
\[
\operatorname{rank}X_j\le c_{\mathrm{ex}}d_j,\qquad
\|X_j\|\le\frac{c_{\mathrm{ex}}}{d_j},\qquad
\|X_j\|_p^p\le c_{\mathrm{ex}}^{p+1}d_j^{1-p}\quad(p>1).
\]
Choose these exchanges once for the prescribed lengths. After regrouping the summands, $X_{\mathrm{ex}}=\bigoplus_jX_j$ acts on $H\oplus\mathcal H_B$ and is compact, since its finite-rank block norms tend to zero. It belongs to every $\mathcal S_p$ for which the length series converges, and $\Jor_{\mathbf d}\oplus B+X_{\mathrm{ex}}$ is unitarily equivalent to $W$.

To remove $B$ by Voiculescu's theorem we need a representation of the quotient algebra with generator $B$ and finite-rank approximations to the identity which almost commute with the represented generators in the prescribed ideal. The long blocks give the representation.

Set $\mathcal A=C^*(I,\Jor_{\mathbf d})$ and let $\mathcal A_{\mathrm{alg}}$ be its star-polynomial subalgebra, which has at most countable algebraic dimension. For $|z|=1$, the unit vectors
\[
x_j(z)=d_j^{-1/2}\sum_{h=0}^{d_j-1}z^h e_h^{(j)}
\]
satisfy $\|(\Jor_{\mathbf d}-zI)x_j(z)\|=\|(\Jor_{\mathbf d}^*-\bar zI)x_j(z)\|=d_j^{-1/2}$. Only the top coefficient survives in the first difference, and only the bottom coefficient in the second. In a word of length $m$, replace one letter at a time by its scalar value, starting on the right. Each step costs at most $d_j^{-1/2}$ on $x_j(z)$ since the factors on the left are contractions. The total error is at most $m/\sqrt{d_j}$.

Write $P_{\mathbf d}=P(\Jor_{\mathbf d},\Jor_{\mathbf d}^*)$ for a fixed star polynomial evaluated at this pair. The $x_j(z)$ have orthogonal supports, so they are weakly null. Thus for every compact $D$,
\[
 \|(P_{\mathbf d}+D)x_j(z)-P(z,\bar z)x_j(z)\|\to0,
 \qquad |P(z,\bar z)|\le\|P_{\mathbf d}+D\|.
\]
Take the infimum over $D$ and the supremum over $z$. In its Fourier representation the bilateral shift is multiplication by the coordinate on the unit circle. Hence
\[
\|P(B,B^*)\|=\sup_{|z|=1}|P(z,\bar z)|
\le\|\pi(P(\Jor_{\mathbf d},\Jor_{\mathbf d}^*))\|.
\]
Thus the assignment $\rho(\pi(P(\Jor_{\mathbf d},\Jor_{\mathbf d}^*)))=P(B,B^*)$ is well defined and extends to a unital $*$-homomorphism $\rho:\pi(\mathcal A)\to B(\mathcal H_B)$.

For positive integers $R,M$, define a finite-rank positive contraction $A_{R,M}$ on $\mathcal H_B$ by the diagonal weights $a_M(k)=\max\{1-|k|/M,0\}$, $k\in\mathbb Z$, on the first $R$ bilateral copies and zero on the others. A sharp cutoff would leave jumps of size one. With these weights, on each of the first $R$ copies,
\[
 [A_{R,M},B]e_k=(a_M(k+1)-a_M(k))e_{k+1}.
\]
The difference has modulus $1/M$ for $-M\le k<M$ and vanishes elsewhere. The nonzero images are orthogonal. Thus the $2RM$ nonzero singular values all equal $1/M$, and
\[
\|[A_{R,M},B]\|_p=(2R)^{1/p}M^{1/p-1}.
\]
For fixed $p>1$, take $M_R=\lceil R^{2/(p-1)}\rceil$. The last norm is at most $2^{1/p}R^{-1/p}\to0$. As $R$ increases, each diagonal weight is nondecreasing and tends to one, so $A_{R,M_R}\to I$ strongly by contractivity. The adjoint commutator has the same norm, and $[A,XY]=[A,X]Y+X[A,Y]$ bounds the commutator with $B^k$ by $|k|$ times that norm for every integer $k$. The same sequence therefore works for all Laurent polynomials in $B$. Hence every finite tuple in $\rho(\pi(\mathcal A_{\mathrm{alg}}))$ has such quasicentral finite-rank positive contractions. This is the well-behavedness required in \cite[Proposition~1.1 and Definition~2.1]{Voiculescu79}.

Voiculescu's Theorem~2.4 \cite{Voiculescu79} uses the same Hilbert space for both representations. Identify $\mathcal H_B$ with $H$ by a fixed unitary. Apply the theorem to $\mathcal A$, $\mathcal A_{\mathrm{alg}}$ and $\rho$, and evaluate its conclusion at $\Jor_{\mathbf d}$. Taking the adjoint of a unitary sufficiently far along the resulting sequence and undoing the identification gives, for any prescribed $\eta>0$, a unitary $Z:H\oplus\mathcal H_B\to H$ such that
\[
C=Z(\Jor_{\mathbf d}\oplus B)Z^*-\Jor_{\mathbf d}\in\mathcal S_p,
\qquad \|C\|_p<\eta.
\]
When $\sum_jd_j^{1-p}<\infty$, the correction $K=ZX_{\mathrm{ex}}Z^*+C$ belongs to $\mathcal S_p$ and satisfies
\[
\Jor_{\mathbf d}+K=Z(\Jor_{\mathbf d}\oplus B+X_{\mathrm{ex}})Z^*.
\]
Thus $Z$ transports the shift form back to $H$. We have made $C$ arbitrarily small. The norm of $ZX_{\mathrm{ex}}Z^*$ is still $\|X_{\mathrm{ex}}\|_p$ in $\mathcal S_p$. We return to the choice of one $Z$ for all exponents after Theorem~\ref{thm:rk2-common}.

We now turn to a correction about which we know only its ideal and the Kato property of the sum. In particular, we cannot assume that its corrected operator is a pair of shifts.

\subsection{Necessity of the length condition}\label{sec:rk2-necessity}
Let $Q_0,Q_t$ project onto the bottom and top vectors of all blocks. For every sequence of lengths,
\begin{equation}\label{eq:rk2-5}
 \Jor_{\mathbf d}^*\Jor_{\mathbf d}=I-Q_0,\quad
 \Jor_{\mathbf d}\Jor_{\mathbf d}^*=I-Q_t,\quad
 \Jor_{\mathbf d}Q_0=\Jor_{\mathbf d}^*Q_t=0.
\end{equation}
Suppose $\widehat T=\Jor_{\mathbf d}+K$ is Kato, where $K$ is compact. Put $M=\Rinf(\widehat T)$, $P=P_M$, $Q=I-P$, and $\LiftInv=\widehat T^+P$.
By Lemma~\ref{lem:hyperrange}, $M$ is closed, $\Ker \widehat T\subseteq M$, $\widehat TM=M$ and $\widehat T^+M\subseteq M$. Thus $\widehat T\LiftInv=P$ and $Q\LiftInv=0$.

Invariance gives $Q\widehat TP=0$, so $Q\Jor_{\mathbf d}P=-QKP$. This controls one off-diagonal part of $\Jor_{\mathbf d}$. For the other we need the adjoint, and $M$ need not be invariant under $\widehat T^*$. The right inverse on $M$ lets us use $\Jor_{\mathbf d}^*\Jor_{\mathbf d}=I-Q_0$ instead.

\begin{lemma}[Preservation of the correction ideal]\label{lem:rk2-comm}
If $K\in\mathcal S_p$ for $0<p<\infty$, then
\[
 [P,\Jor_{\mathbf d}],\quad QQ_0,\quad PQ_t\ \in\mathcal S_p.
\]
\end{lemma}
\begin{proof}
Since $Q$ annihilates $\Ker \widehat T$,
\begin{equation}\label{eq:rk2-6}
 QQ_0=Q\widehat T^+\widehat TQ_0=Q\widehat T^+KQ_0.
\end{equation}
Since $M\subseteq\Ran \widehat T$,
\begin{equation}\label{eq:rk2-7}
 PQ_t=P(\widehat T^+)^*\widehat T^*Q_t=P(\widehat T^+)^*K^*Q_t.
\end{equation}
For the other corner write $P=\Jor_{\mathbf d}\LiftInv+K\LiftInv$. The contribution of the first term to $Q\Jor_{\mathbf d}^*P$ is $Q(I-Q_0)\LiftInv=-QQ_0\LiftInv$, since $Q\LiftInv=0$. Hence
\begin{equation}\label{eq:rk2-8}
 Q\Jor_{\mathbf d}^*P=-QQ_0\LiftInv+Q\Jor_{\mathbf d}^*K\LiftInv.
\end{equation}
By \eqref{eq:rk2-6} both terms on the right belong to $\mathcal S_p$. Taking adjoints gives $P\Jor_{\mathbf d}Q\in\mathcal S_p$. Subtracting $Q\Jor_{\mathbf d}P$ gives the commutator.

This argument also works for $0<p<1$. Multiplication on the left and right multiplies the singular-value bounds by at most the product of the two operator norms. For addition, approximate each summand by an operator of rank at most $m-1$. Adding the approximants gives
\[
 s_{2m}(X+Y)\le s_{2m-1}(X+Y)\le s_m(X)+s_m(Y).
\]
Taking $p$-th powers and summing in pairs proves closure under addition, since $(a+b)^p\le a^p+b^p$ for $a,b\ge0$ in this range.
\end{proof}

Write $a_h^{(j)}=\langle Pe_h^{(j)},e_h^{(j)}\rangle$. For compact $K$ the products on the right of \eqref{eq:rk2-6} and \eqref{eq:rk2-7} are compact. Applying them to the orthonormal families of bottoms and tops gives $\|Qe_0^{(j)}\|\to0$ and $\|Pe_{d_j-1}^{(j)}\|\to0$, respectively. Since $1-a_0^{(j)}=\|Qe_0^{(j)}\|^2$ and $a_{d_j-1}^{(j)}=\|Pe_{d_j-1}^{(j)}\|^2$, we obtain
\begin{equation}\label{eq:rk2-9}
 a_0^{(j)}\longrightarrow1,\qquad
 a_{d_j-1}^{(j)}\longrightarrow0.
\end{equation}
A singleton has the same bottom and top, so there are at most finitely many singletons. Put $C=[P,\Jor_{\mathbf d}]$. For $0\le h<d_j-1$, the first product in $C$ sends $e_{h+1}^{(j)}$ to $Pe_h^{(j)}$. In the second product we transfer $\Jor_{\mathbf d}$ to the other side of the inner product and use $\Jor_{\mathbf d}^*e_h^{(j)}=e_{h+1}^{(j)}$. Thus
\begin{equation}\label{eq:rk2-10}
 \langle Ce_{h+1}^{(j)},e_h^{(j)}\rangle
       =a_h^{(j)}-a_{h+1}^{(j)}.
\end{equation}

\begin{lemma}[Diagonal estimate, including $p=1$]\label{lem:rk2-diagonal}
For $1\le p<\infty$, $Y\in\mathcal S_p$, and an orthonormal family $(u_i)$,
\[
 \sum_i|\langle Yu_i,u_i\rangle|^p\le\|Y\|_p^p.
\]
\end{lemma}
\begin{proof}
On any finite subfamily, compress $Y$ to its span. Conjugation by $\operatorname{diag}(\varepsilon_i)$, with each $\varepsilon_i=\pm1$, multiplies entry $(i,k)$ by $\varepsilon_i\varepsilon_k$. Averaging over all signs keeps the diagonal and annihilates every other entry. Unitary invariance and the triangle inequality for the Schatten $p$ norm, valid for $p\ge1$, show that the diagonal norm is at most the compression norm, which is at most $\|Y\|_p$. Passing to increasing finite subfamilies proves the assertion.
\end{proof}

Now suppose $K\in\mathcal S_p$ with $1\le p<\infty$. Then $C\in\mathcal S_p$ by Lemma~\ref{lem:rk2-comm}. To put \eqref{eq:rk2-10} on a diagonal take $Y=\Jor_{\mathbf d}^*C$. For $u=e_{h+1}^{(j)}$ we have $\langle Yu,u\rangle=\langle Cu,e_h^{(j)}\rangle$. These $u$ form an orthonormal family and $\|Y\|_p\le\|C\|_p$. The lemma gives
\begin{equation}\label{eq:rk2-11}
 \sum_j\sum_{h=0}^{d_j-2}|a_h^{(j)}-a_{h+1}^{(j)}|^p
 \le\|C\|_p^p.
\end{equation}
By \eqref{eq:rk2-9}, for all sufficiently large $j$,
\[
 \tfrac12\le |a_0^{(j)}-a_{d_j-1}^{(j)}|
 \le\sum_{h=0}^{d_j-2}|a_h^{(j)}-a_{h+1}^{(j)}|.
\]
No monotonicity is needed. For $p>1$, H\"older's inequality bounds the last sum by $(d_j-1)^{1-1/p}$ times the $\ell^p$ norm of the differences. Raising to the power $p$ gives the following bound, which at $p=1$ is already the preceding inequality.
\begin{equation}\label{eq:rk2-12}
 \sum_{h=0}^{d_j-2}|a_h^{(j)}-a_{h+1}^{(j)}|^p
 \ge 2^{-p}(d_j-1)^{1-p}.
\end{equation}
For $p=1$ the right side is $1/2$ per block, contradicting \eqref{eq:rk2-11}. For $p>1$, $d_j^{1-p}\le(d_j-1)^{1-p}$ on these blocks, so summing \eqref{eq:rk2-12} proves $\sum_jd_j^{1-p}<\infty$. Finally $\mathcal S_p\subseteq\mathcal S_1$ for $0<p<1$, so those exponents are excluded too. This proves all necessity assertions of Theorem~\ref{thm:rk2-criterion}, even when the lengths were not initially assumed to tend to infinity.

\subsection{Gradual rotations on one growing chain}\label{sec:rk2-chain}
Consider the adjoint picture. The original forward shift carries the bottom of each block to its top and stops. To get a copy of $S$ starting at that bottom we shall divert the path into a longer block. Adding an edge of weight one at each top would give an error of norm one on infinitely many orthonormal vectors. We shall exchange the continuations of two paths before either path ends. This also leaves a second path to account for. We want it to reach a top in finitely many forward steps, however far back we trace its predecessors.

A \emph{coordinate interval} consists of consecutive basis vectors in a single original block. Its length counts the vectors, including both endpoints. We pair two intervals of the same length in successive blocks of a chain. For now work on the orthogonal sum of the blocks of one chain, restricting the shifts and endpoint projections to that sum. We use $H$ for this space locally. The superscript on a basis vector here gives the depth $n$ in the chain, starting at zero.

Consider a chain of distinct original blocks indexed by $n=0,1,\ldots$, of lengths $D_n$ satisfying
\[
 D_0\ge16,\qquad D_{n+1}\ge2D_n.
\]
The blocks need not be consecutive in the original sum. At depth $n$ we have $n$ earlier bottoms to serve and one new bottom. Thus we need $n$ incoming intervals and $n+1$ outgoing intervals. Reserve at most a quarter of the present block for the outgoing intervals and divide it as evenly as possible, taking a common integer length $L_n$. Each interval then has $q_n$ internal steps, where
\begin{equation}\label{eq:rk2-13}
 L_n=\left\lfloor\frac{D_n}{4(n+1)}\right\rfloor,
 \qquad q_n=L_n-1,\qquad L_{-1}=0.
\end{equation}
Since $D_n\ge16\cdot2^n$ and $2^n\ge n+1$, we have $L_n\ge4$. An arrival must be followed by a departure. We start with a departure at the new bottom, alternate the two kinds of intervals, and leave all unused coordinates at the top. In order of increasing height this gives
\begin{equation}\label{eq:rk2-14}
 O_{n,0},\ I_{n,0},\ O_{n,1},\ I_{n,1},\ \ldots,
 I_{n,n-1},\ O_{n,n},\ \text{padding}.
\end{equation}
At $n=0$ the list consists just of $O_{0,0}$ and the padding. Each outgoing interval $O_{n,k}$ has length $L_n$. Each incoming interval $I_{n,k}$ has length $L_{n-1}$. There are $n+1$ outgoing and $n$ incoming intervals. Their total used length is
\begin{equation}\label{eq:rk2-15}
 (n+1)L_n+nL_{n-1}\le\tfrac14D_n+\tfrac14D_{n-1}
 \le\tfrac38D_n\quad(n\ge1),
\end{equation}
and for $n=0$ it is at most $D_0/4$. Thus the padding is nonempty and contains the top vector.
Explicitly, counting height from zero, the first heights are
\begin{equation}\label{eq:rk2-16}
 o_{n,k}=k(L_n+L_{n-1}),\qquad
 i_{n,k}=(k+1)L_n+kL_{n-1}.
\end{equation}
The pair indexed by $(n,k)$ consists of $O_{n,k}$ and $I_{n+1,k}$, which have the same length. For this pair write
\[
 x_t=e^{(n)}_{o_{n,k}+t},\qquad
 y_t=e^{(n+1)}_{i_{n+1,k}+t},\qquad 0\le t<L_n.
\]
All these pairs use disjoint coordinates. At the entrance to a pair we keep the basis $(x_0,y_0)$. At the exit we want the path from $x_0$ to continue from $y_{q_n}$. A quarter turn does this and at the same time takes the other path to $-x_{q_n}$. To make the largest angular increment as small as possible along this quarter turn, divide $\pi/2$ equally among the $q_n$ steps. Indeed the largest absolute increment is at least the absolute total angle divided by $q_n$. Thus put
\begin{equation}\label{eq:rk2-17}
 \theta_t=\frac{\pi t}{2q_n},\quad
 f_t=\cos\theta_t\,x_t+\sin\theta_t\,y_t,\quad
 g_t=-\sin\theta_t\,x_t+\cos\theta_t\,y_t.
\end{equation}
They replace the coordinate pairs by an orthonormal basis, with exact endpoints
\begin{equation}\label{eq:rk2-18}
 f_0=x_0,\quad g_0=y_0,\qquad f_{q_n}=y_{q_n},\quad
 g_{q_n}=-x_{q_n}.
\end{equation}
Let $P$ be the orthogonal projection onto the closed span of the $f_t$ over all pairs. It kills every $g_t$ and every padding coordinate. Each bottom is an $f_0$ and each top is in the padding. Thus the two endpoint values that occurred as limits in \eqref{eq:rk2-9} are now exact. We still need a shift respecting this decomposition.

In the coordinates $(x_t,y_t)$ the columns $f_t,g_t$ make up the rotation through $\theta_t$. A map taking these columns to the next two must undo that rotation and apply the rotation through $\theta_{t+1}$. The difference $\theta_{t+1}-\theta_t$ is independent of $t$. We therefore define $F$ for $0\le t<q_n$ by
\begin{equation}\label{eq:rk2-19}
 \begin{aligned}
 Fx_t&=\cos\delta_n\,x_{t+1}+\sin\delta_n\,y_{t+1},\\
 Fy_t&=-\sin\delta_n\,x_{t+1}+\cos\delta_n\,y_{t+1},
 \end{aligned}\qquad
 \delta_n=\frac{\pi}{2q_n}.
\end{equation}
On every other coordinate let $F$ agree with $\Jor_{\mathbf d}^*$. Substitution gives
\[
 Ff_t=\cos(\theta_t+\delta_n)x_{t+1}+\sin(\theta_t+\delta_n)y_{t+1}.
\]
The coefficients of $Fg_t$ are $-\sin(\theta_t+\delta_n)$ and $\cos(\theta_t+\delta_n)$. Hence
\begin{equation}\label{eq:rk2-20}
 Ff_t=f_{t+1},\qquad Fg_t=g_{t+1}.
\end{equation}

\subsubsection*{Boundedness of the constructed operator}
The domain pairs $\operatorname{span}\{x_t,y_t\}$ in \eqref{eq:rk2-19} are mutually orthogonal over all pairs of intervals and all their internal steps. The range pairs $\operatorname{span}\{x_{t+1},y_{t+1}\}$ are also mutually orthogonal. Each map in \eqref{eq:rk2-19} is a two-dimensional orthogonal rotation. Unchanged edges account exactly for the remaining non-top domain coordinates and non-bottom range coordinates. Therefore $F$ extends to a partial isometry of norm one, with
\begin{equation}\label{eq:rk2-21}
 F^*F=I-Q_t,\qquad FF^*=I-Q_0.
\end{equation}

\subsubsection*{Invariance at the junctions}
Within each pair of intervals, \eqref{eq:rk2-20} preserves $PH$ and $(I-P)H$. For $k<n$, the unchanged edge from $O_{n,k}$ to $I_{n,k}$ takes the last coordinate $x_{q_n}=-g_{q_n}$ of the outgoing interval to the first coordinate $y_0=g_0$ of the incoming interval. Both belong to $(I-P)H$. The edge from $I_{n,k}$ to $O_{n,k+1}$ takes $y_{q_{n-1}}=f_{q_{n-1}}$ to the next $x_0=f_0$, both in $PH$. The last outgoing endpoint and the entire padding belong to $(I-P)H$. The bottom lies in $PH$ and $F$ annihilates the top. Thus $FP=PF$.

Put $V=F^*$. On $PH$ we have $VV^*=I$ because $Q_tP=0$. On $(I-P)H$ we have $V^*V=I$ because $Q_0(I-P)=0$. The first restriction is onto and the second is isometric. Thus the range is closed and the kernel lies in the first summand, which is contained in every power range. This proves that $V$ is Kato. As a nonzero partial isometry it has conorm one.

The Kato property alone does not identify the two restrictions. For example, an isometry may have a unitary summand. We must show that every basis vector on the two sides can be traced to an endpoint.

\subsubsection*{Decomposition into unilateral shifts}
The complete adapted basis consists of the $f_t$, the $g_t$, and the padding coordinates. Its $P$ part is a disjoint union of forward $F$ rays starting at the original bottoms. To prove that these rays exhaust $PH$, follow an $f$ vector backward under $F^*$ to $f_0$ in $O_{n,k}$. For $k=0$ this is the block bottom. For $k>0$, its predecessor is the last $f$ vector associated with the incoming interval $I_{n,k-1}$, paired with $O_{n-1,k-1}$. Thus the finite descent changes $(n,k)$ to $(n-1,k-1)$ until it reaches a bottom.

For the complementary part, follow a $g$ vector forward under $F$ to $g_{q_n}=-x_{q_n}$. If $k<n$, the next coordinate is in $I_{n,k}$, whose pair is $O_{n-1,k}$. This reduces $n$ by one while preserving $k$. When $n=k$, the last outgoing interval leads into padding and then the block top. Padding itself reaches the top in finitely many steps. Signs at these junctions can be retained or removed by multiplying consecutive basis vectors by phases. Every complementary basis vector therefore belongs to a backward $F$ ray ending at a top. This proves that $V$ is precisely a direct sum of backward and forward unilateral shifts, with no bilateral, unitary, or residual finite component. More explicitly, the $f$ family associated with the pair indexed by $(n,k)$ lies on the ray starting at the bottom of block $n-k$, while its $g$ family lies on the ray ending at the top of block $k$. These labels also show that distinct rays are disjoint.

For instance, take $D_0=16$ and $D_1=32$. Then $L_0=L_1=4$. The first exchange pairs heights $0$ through $3$ of block $0$ with heights $4$ through $7$ of block $1$. The two paths under $F$ are
\[
 \begin{aligned}
 e_0^{(0)}=f_0&\longmapsto f_1\longmapsto f_2\longmapsto f_3=e_7^{(1)}
                    \longmapsto e_8^{(1)},\\
 e_4^{(1)}=g_0&\longmapsto g_1\longmapsto g_2\longmapsto g_3=-e_3^{(0)}
                    \longmapsto -e_4^{(0)} .
 \end{aligned}
\]
The first path has entered $O_{1,1}$, leaving $O_{1,0}$ for the new bottom. The second has entered the padding of block $0$. Neither junction required a change of the original edge.

\subsubsection*{Exact local singular values}
Let $\Delta=F-\Jor_{\mathbf d}^*$. On each internal edge its matrix between the original coordinate pairs is
\[
 R(\delta_n)-I_2,
 \qquad R(\delta)=
 \begin{pmatrix}\cos\delta&-\sin\delta\\\sin\delta&\cos\delta\end{pmatrix}.
\]
The identity
\[
 (R-I_2)^*(R-I_2)=2I_2-R-R^*=2(1-\cos\delta)I_2
\]
shows that the two singular values at this step are both
\begin{equation}\label{eq:rk2-22}
 \eta_n=2\sin\frac{\delta_n}{2}=2\sin\frac{\pi}{4q_n}.
\end{equation}
Orthogonality of the range pairs makes $\Delta^*\Delta$ block diagonal on the domain pairs. This remains true when the range of one step is the domain of the next. For each $n$ there are $n+1$ exchanges and $q_n$ internal steps in each. Thus $\eta_n$ occurs $2(n+1)q_n$ times at this depth. As $q_n\to\infty$ on the chain, $\eta_n\to0$. The error on one chain is compact, and for any $p>0$,
\begin{equation}\label{eq:rk2-23}
 \|\Delta\|_p^p=\sum_{n\ge0}2(n+1)q_n
       \left(2\sin\frac{\pi}{4q_n}\right)^p,
\end{equation}
whenever the sum is finite.

For $x=D_n/[4(n+1)]\ge4$, we have $q_n=\lfloor x\rfloor-1\ge x-2\ge x/2$. Thus for $p>1$,
\[
 2(n+1)q_n\eta_n^p
 \le 2(\pi/2)^p(n+1)q_n^{1-p}
 \le 2(\pi/2)^p8^{p-1}(n+1)^pD_n^{1-p}.
\]
One factor $n+1$ counts the exchanges. The other $(n+1)^{p-1}$ comes from sharing the available length among them. We obtain
\begin{equation}\label{eq:rk2-24}
 \|\Delta\|_p^p\le C_p\sum_{n\ge0}(n+1)^pD_n^{1-p},\qquad
 C_p=2(\pi/2)^p8^{p-1}.
\end{equation}
Taking adjoints preserves the nonzero singular values. Over disjoint chains the contributions add, since the domain spaces are mutually orthogonal and so are the range spaces. For infinitely many chains we must still check summability or compactness across the chains.

\subsection{Allocation for summable lengths}\label{sec:rk2-allocation}
Fix $p>1$ and assume $\sum_jd_j^{1-p}<\infty$. Then $d_j\to\infty$. Remove the finitely many blocks of length less than 16 and enumerate the remaining original blocks, without identifying repeated lengths, as $D_1,D_2,\ldots$.

A block of length $D_i$ used at depth zero costs at most $C_pD_i^{1-p}$. The hypothesis makes the sum of these bounds finite. A successor at positive depth incurs the extra factor in \eqref{eq:rk2-24}. We can prescribe how small its whole contribution should be because there are arbitrarily long blocks still available at any finite stage.

We construct an injective successor map $\phi:\mathbb N\to\mathbb N$ with $\phi(i)>i$. Process vertices $i=1,2,\ldots$ in order. At that time vertex $i$ either has one previously assigned predecessor, in which case its depth $n_i$ is one more than that predecessor's depth, or it has no predecessor and receives depth zero. No later predecessor can appear, since successors always have larger indices. The successor will have depth $n_i+1$, hence multiplier $(n_i+2)^p$. Choose $\phi(i)>i$, not previously used as a target, so that
\begin{equation}\label{eq:rk2-25}
 D_{\phi(i)}\ge2D_i,\qquad
 (n_i+2)^pD_{\phi(i)}^{1-p}\le 2^{-i}.
\end{equation}
Only finitely many targets have been used at this stage and $D_j^{1-p}\to0$, so we may take the least eligible target. Each vertex has one successor and at most one predecessor. Tracing predecessors strictly decreases positive indices and must terminate. The components are therefore disjoint infinite chains with roots.

The depth penalty is summable. Roots contribute no depth multiplier, while every nonroot is a unique target in \eqref{eq:rk2-25}. Therefore
\begin{equation}\label{eq:rk2-26}
 \sum_i(n_i+1)^pD_i^{1-p}
 \le\sum_{i\text{ root}}D_i^{1-p}+\sum_{i\ge1}2^{-i}<\infty.
\end{equation}
Apply Subsection~\ref{sec:rk2-chain} to every chain. Its initial dimension is at least 16 and its dimensions at least double along each successor. Equations \eqref{eq:rk2-24}--\eqref{eq:rk2-26} show that the combined error belongs to $\mathcal S_p$. In particular, the combined error is compact.

We shall use the freedom to reduce the numbers $2^{-i}$ when a small norm is prescribed. For membership alone the same allocation can be used for all admissible exponents. We prove this in Subsection~\ref{sec:rk2-common} by summing first along each chain.

\paragraph{Attaching the finite head.}
The finite blocks removed at the start have to be accounted for if the normal form is to consist entirely of infinite shifts. For each of them choose a different tail bottom. In the forward picture retain the internal edges of the removed block and send its top to the chosen bottom. This places a finite string at the beginning of a forward ray, even if the string consists of just one vector.

Each new domain vector is a head top, orthogonal to all rotation-error domains. Each new image is a tail bottom, orthogonal to all rotation-error ranges. The new domain vectors are orthonormal, as are the new images. Thus the error gains exactly one singular value equal to one per attached block. Each selected tail bottom is replaced as initial vector by a head bottom. All tail tops remain terminal vectors, and both multiplicities are still countably infinite.

Taking $V=F^*$ gives \eqref{eq:rk2-2}. This establishes the sufficiency in Theorem~\ref{thm:rk2-criterion}. The selection rule \eqref{eq:rk2-25} may depend on the prescribed $p$, but its additional budget is optional. The exponent-independent construction and compactness without any admissible finite exponent are established separately in Theorem~\ref{thm:rk2-common}.

\paragraph{The unitary and conorm.}
Let $(b_\nu)_{\nu\ge0}$ enumerate the surviving bottom endpoints, including the new head bottoms, and $(t_\nu)_{\nu\ge0}$ the surviving tail tops. Taking each family in the order of the original blocks, we define $U:H_0\to H$ for $m,\nu\ge0$ by
\begin{equation}\label{eq:rk2-27}
 U((e_m\otimes\xi_\nu)\oplus0)=F^m b_\nu,\qquad
 U(0\oplus (e_m\otimes\xi_\nu))=V^m t_\nu.
\end{equation}
The ray decomposition shows that these two families form an orthonormal basis. Each vector is, up to phase, an adapted $f$, $g$, or a single original coordinate. In particular each column of $U$ has at most two nonzero original coordinates. Thus \eqref{eq:rk2-27} determines $U$ from the chosen chain data.

We need only the shift calculation from the proof of Theorem~\ref{thm:rk1-positive}. For $|\lambda|<1$, the reverse triangle inequality gives the lower bound $1-|\lambda|$ for $S-\lambda I$. When $\lambda\ne0$, put $\theta=\arg\lambda$. The unit vectors $m^{-1/2}\sum_{k=0}^{m-1}e^{-ik\theta}e_k$ are approximate eigenvectors at $\lambda/|\lambda|$ as $m\to\infty$. Thus the bound is sharp. It is attained on each unit vector for $\lambda=0$. By adjoint duality,
\[
 \gamma(S^*-\lambda I)=\gamma(S-\overline\lambda I)=1-|\lambda|.
\]
The identity $(S^*-\lambda I)S(I-\lambda S)^{-1}=I$ gives surjectivity of the backward pencil. Squaring and adding the bounds on the kernel complements gives the lower bound on the orthogonal sum. Testing in a single forward copy gives equality. This proves \eqref{eq:rk2-3} with the same $K$ throughout the disk.

\subsection{One allocation for all admissible exponents}\label{sec:rk2-common}
\begin{theorem}[An exponent-independent compact correction]\label{thm:rk2-common}
Suppose $d_j\to\infty$. There is one ray-basis unitary $U$ and one compact operator
\[
 K=UWU^*-\Jor_{\mathbf d}
\]
such that, for every $p>1$ satisfying $\sum_jd_j^{1-p}<\infty$, this same $K$ belongs to $\mathcal S_p$. It satisfies the simultaneous conorm formula \eqref{eq:rk2-3}. The allocation depends only on the ordered length data, not on $p$. Compactness holds even if no finite exponent is admissible. Every column of $U$ has at most two nonzero coordinates in the original block basis.
\end{theorem}
\begin{proof}
Remove the finitely many blocks shorter than 16 and enumerate the remaining distinct block occurrences as $D_i$. At step $i$, choose the least previously unused target $\phi(i)>i$ with $D_{\phi(i)}\ge2D_i$. Such a target exists because the lengths tend to infinity and only finitely many targets have been used. Each vertex has one successor and at most one predecessor. A backward path strictly decreases positive indices and is finite. Hence these are disjoint rooted infinite doubling chains, with lengths $D_{r,n}\ge2^nD_{r,0}$, where $r$ indexes the root and $n$ is the depth.

Apply the interval construction, rotations, and finite-head links of Subsections~\ref{sec:rk2-chain}--\ref{sec:rk2-allocation} without any exponent-dependent budget. For every $p>1$ put
\[
 M_p=\sum_{n\ge0}(n+1)^p2^{-n(p-1)}<\infty.
\]
The ratio test gives convergence. Since $1-p<0$ and roots are distinct original block occurrences,
\[
 \sum_{r,n}(n+1)^pD_{r,n}^{1-p}
 \le M_p\sum_r D_{r,0}^{1-p}
 \le M_p\sum_jd_j^{1-p}.
\]
Equation~\eqref{eq:rk2-24} proves membership in every admissible $\mathcal S_p$ for this single allocation. Finite head links preserve each such membership.

For compactness without any summability hypothesis, the local error norms obey
\[
 \eta_{r,n}\le\frac{4\pi(n+1)}{D_{r,0}2^n}.
\]
Fix $t>0$. An error larger than $t$ requires $D_{r,0}<4\pi/t$, since $(n+1)2^{-n}\le1$. Only finitely many block occurrences meet that bound. For each such root, $(n+1)2^{-n}\to0$, so only finitely many levels contribute. Keep the corresponding finitely many finite-dimensional error blocks. The remainder has norm at most $t$ by orthogonality in domain and range. This proves compactness, including when the length series diverges for every finite $p>1$. The head links have finite rank.

The complete ray routing and formula~\eqref{eq:rk2-27} give the unitary and the two-coordinate column property. The shift calculation already gives \eqref{eq:rk2-3} for the same $K$.
\end{proof}

\begin{proof}[Proof of the Main theorem]\phantomsection\label{proof:main}
First suppose that a compact $K$ makes $\Jor_{\mathbf d}+K$ Kato. By Proposition~\ref{prop:orbit}, its Calkin image $\pi(\Jor_{\mathbf d})$ is Kato. The unperturbed sum is a partial isometry, so its range is closed and its Moore--Penrose inverse is its adjoint. Applying the quotient test of the same proposition to this sum shows that
\[
 Q_t(\Jor_{\mathbf d}^*)^{m-1}Q_0
 \quad\text{is compact for each }m\ge1.
\]
On every block of length $m$ this operator takes the bottom to the top. Infinitely many such blocks would give an orthonormal sequence with orthonormal image. Thus each length occurs only finitely often, which for positive integer lengths means $d_j\to\infty$.

If $K\in\mathcal S_p$ for $1\le p<\infty$, Lemma~\ref{lem:hyperrange} supplies the right inverse used in Lemma~\ref{lem:rk2-comm}. The resulting commutator belongs to $\mathcal S_p$. By Lemma~\ref{lem:rk2-diagonal} and \eqref{eq:rk2-9}--\eqref{eq:rk2-12}, for all sufficiently large $j$, block $j$ contributes at least $2^{-p}(d_j-1)^{1-p}$ to the convergent series in \eqref{eq:rk2-11}. This excludes $p=1$ and forces $\sum_jd_j^{1-p}<\infty$ for $p>1$. The inclusion $\mathcal S_p\subseteq\mathcal S_1$ excludes $0<p<1$.

Conversely, suppose $d_j\to\infty$, as must also happen if the length series converges for some $p>1$. Theorem~\ref{thm:rk2-common} gives a single compact $K=UWU^*-\Jor_{\mathbf d}$ in every admissible class. The backward shift summand of $W$ is onto and the forward shift summand is isometric. The range is closed and the kernel is contained in the first summand, hence to the range of every power. Thus $\Jor_{\mathbf d}+K$ is Kato. The shift calculation in the proof of Theorem~\ref{thm:rk1-positive} and Proposition~\ref{prop:general-conorm} give, for this same $K$,
\[
 \gamma(\Jor_{\mathbf d}+K-\lambda I)
 =\gamma(W-\lambda I)=1-|\lambda|
 =\gamma_e(\Jor_{\mathbf d}-\lambda I)
 \qquad (|\lambda|<1).
\]
This proves all three assertions.
\end{proof}

The additional budget in \eqref{eq:rk2-25} gives the explicit estimate \eqref{eq:rk2-26}, which will be useful in the small-norm proof below.

\paragraph{The error in the inverse-chain estimate.}
We can now return to Remark~\ref{rem:engine}(ii). Take $d_j=j$ and the operator $V=F^*$ just constructed, so $V-\Jor$ is compact. For all sufficiently large $j$, the original bottoms $b^{(j)}=e_0^{(j)}$ still start distinct forward rays of $F$. On each of these rays write $v_{j,h}=F^hb^{(j)}$ for $h\ge0$. Then $Vb^{(j)}=0$ and $Vv_{j,h}=v_{j,h-1}$ for $h\ge1$.

The weights of the backward shifts can be close to one and yet have a very small product. For all sufficiently large $j\ge4$, put $w_j=1-j^{-1/2}$ and change just the first $j-1$ weights on the corresponding ray. Thus
\[
 \widehat T v_{j,h}=w_j v_{j,h-1}\quad(1\le h\le j-1)
\]
and $\widehat T$ agrees with $V$ on every other ray basis vector. Truncation to the modified rays with $j\le m$ gives a finite-rank approximation to $\widehat T-V$ with error at most $\sup_{j>m}j^{-1/2}$ by orthogonality. Thus $K=\widehat T-\Jor$ is compact. All backward weights are at least $1/2$, so shifting forward and dividing by the weight gives a bounded right inverse on the backward summand. The other summand remains isometric. Hence $\widehat T$ is Kato and $s=\gamma(\widehat T)>0$.

Use $u_j=b^{(j)}$ on the modified rays in Proposition~\ref{prop:coef} and $u_j=0$ for the finitely many exceptions. The indicated right inverse takes values orthogonal to the kernel and therefore agrees there with the Moore--Penrose inverse. For the modified rays,
\[
 \|m^{(j-1)}\|=w_j^{-(j-1)}\ge\exp((j-1)/\sqrt j),
 \qquad
 \kappa_j^*\ge\|K^*b^{(j)}\|\ge\|\Jor^*b^{(j)}\|-\|\widehat T^*b^{(j)}\|=j^{-1/2}.
\]
Here we used $-\log(1-x)\ge x$ for $0<x<1$. Thus $\|m^{(j-1)}\|(\kappa_j^*/s)^{1/2}\to\infty$. What happens to the coefficient being estimated? The vector $m^{(j-1)}=w_j^{1-j}v_{j,j-1}$ belongs to the backward summand of $V$, whereas the original top $e_{j-1}^{(j)}$ belongs to its orthogonal complement. Thus $a_{j-1}=0$ on these same blocks.

\paragraph{A common absorption error.}
Return to arbitrary lengths $d_j\to\infty$. In Subsection~\ref{sec:rk2-outcome} the exchange $X_{\mathrm{ex}}$ was fixed but the unitary $Z$ could depend on $p$. Applying the absorption theorem separately for each $p$ would leave us with different corrections. To force a single choice, it suffices to control the absorption error in a norm which dominates, up to constants, the norms for a sequence of exponents decreasing to one. For finitely supported sequences define
\[
p_r=1+1/r,\qquad \Psi(\xi)=\sum_{r\ge1}2^{-r}\|\xi\|_{p_r}.
\]
This is a symmetric norm, since each summand is a symmetric norm, the weights sum to one, and the series is bounded by $\|\xi\|_1$. For finite-rank $X$, write $\|X\|_\Psi=\Psi(s(X))$, and let $\mathcal S_\Psi^{(0)}$ be the finite-rank closure in the associated symmetric norm ideal. Its elements are compact because this norm dominates the operator norm. For every $p>1$, choose $r$ with $p_r\le p$. On finite-rank operators,
\[
\|X\|_p\le\|X\|_{p_r}\le2^r\|X\|_\Psi,
\]
so the inclusion into $\mathcal S_p$ extends continuously to $\mathcal S_\Psi^{(0)}$. Indeed a sequence of finite-rank operators which is Cauchy for $\Psi$ has an $\mathcal S_p$ limit, and both limits agree in operator norm.

The same ramps satisfy
\[
\|[A_{R,M},B]\|_\Psi
=\sum_{r\ge1}2^{-r}(2R)^{1/p_r}M^{1/p_r-1}
\longrightarrow0\qquad(M\to\infty,\ R\text{ fixed}).
\]
Since $p_r>1$, each term tends to zero and is at most $2R\,2^{-r}$. Dominated convergence applies for this fixed number of copies. For successive $R$, choose increasing $M_R\ge R$ with this norm less than $2^{-R}$. Such a choice exists by the fixed-$R$ limit. Then $A_{R,M_R}\to I$ strongly, and Laurent-polynomial telescoping gives well-behavedness in the $\Psi$ norm.

With this norm the same application of \cite[Theorem~2.4]{Voiculescu79} gives a single unitary $Z$ whose absorption error $C$ belongs to $\mathcal S_\Psi^{(0)}$. Consequently $K=ZX_{\mathrm{ex}}Z^*+C$ is compact and belongs simultaneously to every $\mathcal S_p$ allowed by $\sum_jd_j^{1-p}<\infty$. The two summands enter for different reasons. We have $C\in\mathcal S_p$ for every $p>1$ by the inclusion just proved. For $ZX_{\mathrm{ex}}Z^*$ we use the length series at the specified exponent. The construction in Theorem~\ref{thm:rk2-common} also specifies the sparse matrix coefficients and the block allocation.

\subsection{A fixed dyadic construction for the original lengths}\label{sec:rk2-dyadic}
For $d_j=j$, leave the blocks $1,\ldots,15$ as a finite head. Partition all $j\ge16$ into chains
\begin{equation}\label{eq:rk2-28}
 D_{r,n}=r2^n,\qquad n\ge0,\qquad
 r\in\mathcal R:=\{16,18,20,\ldots,30\}\cup\{17,19,21,\ldots\}.
\end{equation}
Each $j\ge16$ has a unique such representation. Divide by two as long as the current integer is even and its half is at least 16. The stopping value is odd or is even and less than 32. Conversely, every doubling from a stopping value is undone by this rule. The number of divisions gives $n$. Set
\begin{equation}\label{eq:rk2-29}
 L_{r,n}=\left\lfloor\frac{r2^n}{4(n+1)}\right\rfloor,\qquad
 q_{r,n}=L_{r,n}-1.
\end{equation}
Use the coordinate intervals and rotations above. Attach head block $j$ to tail bottom $j+15$, for $1\le j\le15$. Equivalently, the backward correction contains the finite-rank map
\begin{equation}\label{eq:rk2-30}
 e_0^{(j+15)}\longmapsto e_{j-1}^{(j)},\qquad1\le j\le15.
\end{equation}
No choice in this construction depends on $p$.

The nonzero singular-value multiset of $K$ is exactly
\begin{equation}\label{eq:rk2-31}
 \underbrace{1,\ldots,1}_{15\text{ times}},\qquad
 \eta_{r,n}=2\sin\frac{\pi}{4q_{r,n}}
 \quad\text{with multiplicity }2(n+1)q_{r,n}.
\end{equation}
In particular $q_{r,n}\ge3$, so $\eta_{r,n}\le2\sin(\pi/12)<1$ and $\|K\|=1$. For every $p>2$,
\begin{equation}\label{eq:rk2-32}
 \|K\|_p^p
 \le15+C_p
 \left(\sum_{r\in\mathcal R}r^{1-p}\right)
 \left(\sum_{n\ge0}(n+1)^p2^{-n(p-1)}\right)<\infty.
\end{equation}
This proves membership for all $p>2$ for one fixed $K$. At $n=0$, the inequality $\sin x\ge2x/\pi$ for $0\le x\le\pi/2$ gives
\[
 2q_{r,0}\eta_{r,0}^2\ge\frac{2}{q_{r,0}}\ge\frac8r.
\]
Summing over odd roots shows directly that $K\notin\mathcal S_2$. The impossibility of a different $\mathcal S_2$ correction follows from Corollary~\ref{thm:HS} or from Subsection~\ref{sec:rk2-necessity}.

\subsubsection*{A uniform weak-$\mathcal S_2$ estimate}
For $t>0$ put $\nu_K(t)=\#\{m:s_m(K)>t\}$. Write $\nu_{\mathrm{tail},n}(t)$ for the part of this count arising from rotations at depth $n$, including multiplicities. We first need a bound uniform in $t$ after multiplication by $t^2$, summable in $n$. Since
\begin{equation}\label{eq:rk2-33}
 \eta_{r,n}\le\frac{4\pi(n+1)}{r2^n},\qquad
 2(n+1)q_{r,n}\le r2^{n-1},
\end{equation}
only roots $r<4\pi(n+1)/(t2^n)$ can contribute at level $n$. Bounding the sum of their integer sizes by the square of this upper limit yields
\[
 \nu_{\mathrm{tail},n}(t)
 \le8\pi^2(n+1)^2 2^{-n}t^{-2}.
\]
Applying $x\,d/dx+1$ twice to the geometric series gives
\[
 \sum_{n\ge0}(n+1)^2x^n=\frac{1+x}{(1-x)^3}\quad(0\le x<1).
\]
At $x=1/2$ this is $12$. Adding the finite head gives
\begin{equation}\label{eq:rk2-34}
 \nu_K(t)\le\frac{15+96\pi^2}{t^2}\quad(t>0),\qquad
 s_m(K)\le\min\!\left\{1,\sqrt{\frac{15+96\pi^2}{m}}\right\}.
\end{equation}
For $t\ge1$ the count is zero. For $t<1$ the head contributes $15\le15/t^2$. For $0<t<s_m(K)$ we have $m\le\nu_K(t)$. Letting $t$ increase to $s_m(K)$ proves the singular-value bound even when this value is repeated.

\subsubsection*{Exact asymptotic constant}
Fix $n$. The floor in \eqref{eq:rk2-29} gives $q_{r,n}=r2^n/[4(n+1)]+O(1)$. Using $\sin u/u\to1$ at zero, we obtain, as $r\to\infty$ through the roots,
\[
 r\eta_{r,n}\longrightarrow\frac{2\pi(n+1)}{2^n},\qquad
 \frac{2(n+1)q_{r,n}}r\longrightarrow2^{n-1}.
\]
The first $k$ positive odd integers sum to $k^2$. There are $R/2+O(1)$ such integers up to $R$, and the set of roots differs from the positive odd integers by only finitely many terms. Hence
\[
 \sum_{\substack{r\in\mathcal R\\r\le R}}r=\tfrac14R^2+O(R).
\]
Denote the two limits above by $A_n=2\pi(n+1)/2^n$ and $B_n=2^{n-1}$, respectively. Fix $0<\epsilon<1$. Apart from finitely many roots, every $r<(1-\epsilon)A_n/t$ contributes, and any contributing root satisfies $r<(1+\epsilon)A_n/t$. Its multiplicity lies between $(1-\epsilon)B_nr$ and $(1+\epsilon)B_nr$.

The exceptional roots contribute $o(1)$ to $t^2\nu_{\mathrm{tail},n}(t)$. Using the sum just computed at the two cutoffs bounds the lower and upper limits from below and above, respectively, by
\[
 (1-\epsilon)^3 B_n A_n^2/4
 \quad\text{and}\quad
 (1+\epsilon)^3 B_n A_n^2/4 .
\]
Two factors come from the squared cutoff and one from the multiplicity. Letting $\epsilon\downarrow0$ gives
\begin{equation}\label{eq:rk2-35}
 \lim_{t\downarrow0}t^2\nu_{\mathrm{tail},n}(t)
     =\frac{\pi^2(n+1)^2}{2^{n+1}}.
\end{equation}
The summable bound in \eqref{eq:rk2-33}--\eqref{eq:rk2-34} permits dominated convergence over $n$. For $0<t<1$ the head contributes $15t^2$ to the scaled count, which tends to zero. Hence
\begin{equation}\label{eq:rk2-36}
 \lim_{t\downarrow0}t^2\nu_K(t)=6\pi^2.
\end{equation}
To recover $s_m(K)$ put $c=6\pi^2$ and fix $0<\epsilon<c/2$. For all sufficiently small $t>0$,
\[
 (c-\epsilon)t^{-2}\le\nu_K(t)\le(c+\epsilon)t^{-2}.
\]
Take $t_\pm=\sqrt{(c\pm2\epsilon)/m}$. For all sufficiently large $m$ the lower bound at $t_-$ exceeds $m$, while the upper bound at $t_+$ is less than $m$. Thus $t_-<s_m(K)\le t_+$. Multiply by $\sqrt m$ and let $\epsilon\downarrow0$ after taking limits in $m$. This proves \eqref{eq:rk2-4} and completes the proof of Theorem~\ref{thm:rk2-original}.

\subsection{Arbitrarily small ideal-norm Kato corrections}\label{sec:rk2-small}
\begin{corollary}[Small corrections in a prescribed Schatten norm]\label{cor:rk2-small}
If $p>1$ and $\sum_jd_j^{1-p}<\infty$, then for every $\varepsilon>0$ there is a Kato correction $K_\varepsilon\in\mathcal S_p$ with $\|K_\varepsilon\|_p<\varepsilon$.
For the original lengths and prescribed $p>2$, $K_\varepsilon$ may additionally be chosen in every $\mathcal S_q$ with $q>2$.
\end{corollary}
\begin{proof}
Each link from a head block costs one in norm. If we ask only for the Kato property we can keep the finite head separate and make it invertible. First remove a finite head large enough that every remaining length $D_i$ is at least 16 and $\sum_iD_i^{1-p}<\varepsilon^p/(3C_p)$. In \eqref{eq:rk2-25} replace $2^{-i}$ by $\eta2^{-i}$ with $\eta=\varepsilon^p/(3C_p)$. The choice is still possible at each step. Equations \eqref{eq:rk2-24}--\eqref{eq:rk2-26} give
\[
 \|K_{\mathrm{tail}}\|_p^p\le C_p\left(\sum_iD_i^{1-p}+\eta\right).
\]
Write $a=\dim H_{\mathrm{head}}$ and take $\delta>0$ with $\delta^p=\varepsilon^p/(4\max\{1,a\})$. Add $\delta I$ on the head. Each $J_d+\delta I$ is triangular with nonzero diagonal, hence invertible. The two corrected summands have closed range, and every kernel vector is in the tail and has preimages there of all orders. By orthogonality,
\[
 \|K_\varepsilon\|_p^p=a\delta^p+\|K_{\mathrm{tail}}\|_p^p
 <\bigl(\tfrac14+\tfrac23\bigr)\varepsilon^p<\varepsilon^p.
\]

For $d_j=j$, one can instead use the explicit dyadic construction beginning at any cutoff integer $J\ge16$, with roots $r\ge J$ satisfying $r$ odd or $J\le r<2J$. Omit the head links. The bound in \eqref{eq:rk2-32} for the tail alone has no term $15$, and $\sum_r r^{1-p}\le\sum_{j\ge J}j^{1-p}\to0$. Choose $J$ first and then treat the head as above. This fixed dyadic construction belongs to every $\mathcal S_q$, $q>2$, while the finite head correction belongs to every Schatten ideal.
\end{proof}
The finite head in this corollary is invertible and can have very small conorm. These corrections need not have the exact shift normal form; the construction gives neither a lower conorm bound uniform as $\varepsilon\downarrow0$ nor the full-disk identity \eqref{eq:rk2-3}.

\subsection{Small compact norm without the exact normal form}\label{sec:rk2-small-compact}
Suppose we know only that a compact correction gives the shift model. How can we reduce its norm without knowing any matrix coefficients of the correction? Restrict attention to equally many copies of the two shifts. Their finite defects cancel in the index. On these copies a small finite-rank change will suffice, and compactness will control the cost on the rest of the space.

The qualitative starting model in the following proof is already supplied by Herrero \cite[Corollary~4.10(4)]{Herrero81}, as well as by Davidson's later classification. An initial Schatten-controlled difference is available either from the direct construction or from the Herrero--Voiculescu argument described above.
\begin{proposition}[Small compact corrections from the shift model]\label{prop:rk2-small-compact}
For every $d_j\to\infty$ and every $\varepsilon>0$, there is a compact $K_\varepsilon$ with $\|K_\varepsilon\|<\varepsilon$ such that $\Jor_{\mathbf d}+K_\varepsilon$ is Kato. If $p>1$ and $\sum_jd_j^{1-p}<\infty$, one may instead require $\|K_\varepsilon\|_p<\varepsilon$, while retaining membership in every other admissible finite Schatten class. The corrected operator in this proposition need not have the exact $W$ normal form or the full-disk conorm identity.
\end{proposition}
\begin{proof}
Use a compact exact-model difference, supplied qualitatively by Davidson as in Section~\ref{sec:rk1-positive}, or constructively by Theorem~\ref{thm:rk2-common}. On the model space $H_0$ of $W$ write
\[
 U^*\Jor_{\mathbf d}U=W-C,\qquad C\in K(H_0).
\]
Let $P_r$ select the first $r$ backward-shift copies and the first $r$ forward-shift copies. These infinite-rank projections reduce $W$ and increase strongly to $I$. Put $C_r=P_rCP_r$. For a finite-rank approximant $L$ to $C$,
\[
 \|C-C_r\|\le2\|C-L\|+\|(I-P_r)L\|+\|P_rL(I-P_r)\|.
\]
The last two terms go to zero by uniform convergence on the unit balls of $\Ran L$ and $\Ran L^*$, respectively, taking adjoints for the last term. We can choose the first term arbitrarily small before increasing $r$.

On $P_rH_0$, put $A_r=W|_{P_rH_0}-C_r|_{P_rH_0}$. The finite-multiplicity shift pair is Fredholm of index $r-r=0$, and compact perturbation preserves Fredholmness and index. Consequently
\[
 k_r=\dim\Ker A_r=\dim\Ker A_r^*<\infty.
\]
Choose a unitary $U_r:\Ker A_r\to\Ker A_r^*$ and let $F_r=\delta U_rP_{\Ker A_r}$ on $P_rH_0$, extended by zero on its orthogonal complement. If $k_r=0$, take $F_r=0$. The old range is orthogonal to the cokernel. The restriction of $A_r$ to $(\Ker A_r)^\perp$ maps bijectively with bounded inverse onto its range, and $F_r$ maps the kernel bijectively onto the cokernel for every $\delta>0$. Thus $A_r+F_r$ is invertible.

Set
\[
 K_\varepsilon=U(C-C_r+F_r)U^*.
\]
First choose $r$ so $\|C-C_r\|<\varepsilon/2$, then choose $\delta<\varepsilon/2$. The correction is compact, has norm below $\varepsilon$, and
\[
 \Jor_{\mathbf d}+K_\varepsilon
 =U\bigl[(A_r+F_r)\oplus W|_{(I-P_r)H_0}\bigr]U^*.
\]
This is Kato. The two summands have a positive minimum reduced lower bound for the fixed choices, and the kernel lies in the remaining backward-shift part and hence in every power range.

For the ideal-norm assertion use the single correction from Theorem~\ref{thm:rk2-common}. If $C\in\mathcal S_p$, use the same estimate with $\|\cdot\|_p$ and a finite-rank $L$ approximating $C$ in that norm. Each of the last two terms has rank at most $\operatorname{rank}L$, so its $p$ norm is at most $(\operatorname{rank}L)^{1/p}$ times its operator norm. Thus $\|C-C_r\|_p\to0$. Also $\|F_r\|_p=\delta k_r^{1/p}$ when $k_r>0$. Choose $r$ with $\|C-C_r\|_p<\varepsilon/2$ and then $0<\delta<\varepsilon/(2\max\{1,k_r^{1/p}\})$. The triangle inequality gives $\|K_\varepsilon\|_p<\varepsilon$. Bounded compressions and the finite-rank repair preserve every other Schatten membership of the initial $C$. The qualitative classification alone supplies no initial Schatten membership.
\end{proof}

\begin{remark}[Exact-model differences need not be small]\label{rem:rk2-model-distance}
For the original model, every unitary $U$ from the space of $W$ to $H$ satisfies
\[
 \|UWU^*-\Jor\|\ge 1/\sqrt2.
\]
Indeed, let $e$ be the singleton-block unit vector, so $\Jor e=\Jor^*e=0$. If $V=UWU^*$, then $VV^*=I$ on the backward summand transported by $U$, and $V^*V=I$ on the transported forward summand. Both summands reduce $V$. Hence $V^*V+VV^*\ge I$, so
\[
 1\le\|Ve\|^2+\|V^*e\|^2\le2\|V-\Jor\|^2.
\]
The optimal constant is left open here. Proposition~\ref{prop:rk2-small-compact} allows an invertible summand of very small conorm, and therefore gives arbitrarily small corrections without requiring the exact normal form or the full-disk conorm identity.
\end{remark}

\section{Structural consequences and remaining questions}\label{sec:rk1-consequences}

Return to $\Jor=\bigoplus_jJ_j$. By Theorem~\ref{thm:rk1-positive}, one compact $K$ makes $\Jor+K$ Kato and gives $\gamma(\Jor+K-\lambda I)=1-|\lambda|$ throughout $|\lambda|<1$. What information about a subspace of the \emph{original} Hilbert space would suffice to construct a compact Kato correction without specifying its action along all the rays?

The hyperrange of a Kato operator suggests an answer. On that subspace the operator is onto. On the quotient it is bounded below. Passing back to $\Jor$ need not preserve either conclusion. It does preserve the corresponding semi-Fredholm properties and leaves a compact error in the invariance of the subspace. To reverse this reasoning we need to know which defects the two compressions can accommodate. The original bottoms will provide that information.

\begin{remark}[Occupancy and compact Kato corrections]\label{q:1}
For every compact Kato correction the two occupancy errors satisfy Theorem~\ref{thm:occ}, in particular
\[
 \liminf_{j\to\infty}\sum_{h=0}^{j-2}
 \bigl(\|C_1e_h^{(j)}\|+\|C_2e_h^{(j)}\|\bigr)\ge1.
\]
Therefore an upper bound making these sums tend to zero cannot follow from the compact-Kato hypothesis and those defining identities alone. Theorem~\ref{thm:schatten} supplies an ideal obstruction, and Theorem~\ref{thm:rk2-criterion} separately proves its constructive converse in this block class. Neither conclusion follows merely from compactness of the occupancy errors.
\end{remark}

\begin{proposition}[Necessary properties of the hyperrange]\label{prop:nec}
Let $Q_i$ project orthogonally onto the $i$th layer $\overline{\operatorname{span}}\{e_i^{(j)}:j>i\}$ for $i\ge0$. In particular $Q_0$ projects onto the block bottoms. If $\widehat T=\Jor+K$ is Kato with $K$ compact, then $M=\Rinf(\widehat T)$ has the following properties.
\begin{enumerate}
\item $P_{M^\perp}Q_i$ is compact for every $i\ge0$.
\item $P_{M^\perp}\Jor P_M$ is compact.
\item $P_M\Jor|_M$ is lower semi-Fredholm on $M$.
\item $P_{M^\perp}\Jor|_{M^\perp}$ is upper semi-Fredholm on $M^\perp$.
\end{enumerate}
\end{proposition}

\begin{proof}
Put $V_i=\Jor^{+i}P_{\Ker\Jor}$. It sends $e_0^{(j)}$ to $e_i^{(j)}$ for $j>i$, kills the remaining bottoms and vanishes off the bottom layer. Thus $Q_i=V_iV_i^*$ and
\[
 P_{M^\perp}Q_i=(P_{M^\perp}V_i)V_i^*
\]
is compact by the proof of Proposition~\ref{prop:geom}(1). Invariance gives $P_{M^\perp}\Jor P_M=-P_{M^\perp}KP_M$. For the two compressions we have
\[
 P_M\Jor|_M=\widehat T|_M-P_MK|_M,\qquad
 P_{M^\perp}\Jor|_{M^\perp}=\widehat T_{M^\perp}-P_{M^\perp}K|_{M^\perp}.
\]
The unperturbed terms on the right are onto and bounded below, respectively, by the argument at the start of Section~\ref{sec:adjoint}. Compact perturbation preserves lower and upper semi-Fredholmness, respectively \cite[Theorem~16.16]{Muller}.
\end{proof}

\begin{theorem}[A structural criterion for compact Kato correction]\label{thm:structural}
Let $\Jor=\bigoplus_{j\ge1}J_j$ be the original block sum, and let $Q_0$ project onto its block bottoms. There exists a compact $K$ such that $\Jor+K$ is Kato if and only if there is a closed subspace $M\subseteq H$ with the following properties. Write $P=P_M$, $Q=I-P$, $E=M^\perp$, and
\[
\Jor=\begin{pmatrix}A&B\\ C&D\end{pmatrix}
\quad\text{on }M\oplus E,
\qquad
A=P\Jor|_M,\quad C=Q\Jor|_M,\quad D=Q\Jor|_E.
\]
The required properties are:
\begin{enumerate}
\item $QQ_0$ is compact;
\item $C:M\to E$ is compact;
\item $A$ is lower semi-Fredholm on $M$;
\item $D$ is upper semi-Fredholm on $E$.
\end{enumerate}
For any such $M$, one has $\dim\Ker A=\dim\Ker D^*=\infty$. There are finite-rank operators $F_A$ on $M$ and $F_D$ on $E$ for which
\begin{equation}\label{eq:structural-correction}
K=\begin{pmatrix}F_A&0\\-C&F_D\end{pmatrix},\qquad
\Jor+K=\begin{pmatrix}A+F_A&B\\0&D+F_D\end{pmatrix},
\end{equation}
where $A+F_A$ is onto and $D+F_D$ is bounded below. In particular,
\[
\Ker(\Jor+K)\subseteq M\subseteq\Rinf(\Jor+K).
\]
\end{theorem}
\begin{proof}
Necessity follows from Proposition~\ref{prop:nec}, taking $M=\Rinf(\Jor+K)$. In particular, its condition for the bottom layer suffices for item (1).

For sufficiency let $M$ satisfy the four conditions. Then $A,D$ have closed range, $\dim\Ker A^*<\infty$ and $\dim\Ker D<\infty$ \cite[Definition~16.1, Lemma~16.2 and Theorem~16.4]{Muller}. To make $A$ onto, we would like to send part of its kernel onto the missing range. To make $D$ bounded below, we need room outside its range for the images of its kernel. We shall see that both spaces we need, $\Ker A$ and $\Ker D^*$, are infinite-dimensional.

Put $b_j=e_0^{(j)}$ and $x_j=Pb_j$. Since $\Jor b_j=0$ and $QQ_0$ is compact,
\[
\|Qb_j\|\longrightarrow0,\qquad
x_j\rightharpoonup0,\qquad \|x_j\|\longrightarrow1,
\qquad Ax_j=-P\Jor Qb_j\longrightarrow0.
\]
If $\Ker A$ were finite-dimensional, the identity
\[
x_j=P_{\Ker A}x_j+A^+Ax_j
\]
would imply $x_j\to0$, a contradiction. Thus $\dim\Ker A=\infty$; in particular, $M$ is infinite-dimensional.

We assumed compactness at the bottoms only. To obtain the corresponding fact at the tops, let $Q_t$ project onto them and put $Z=\Ker A^*$. Taking the $M$ component of $\Jor^*Q_t=0$ gives $0=P\Jor^*(P+Q)Q_t=A^*PQ_t+C^*QQ_t$, whence
\[
A^*PQ_t=-C^*QQ_t.
\]
Since $A^*$ has closed range, $L=(A^*)^+$ is bounded and $LA^*=I_M-P_Z$. Hence
\begin{equation}\label{eq:structural-top}
PQ_t=P_ZPQ_t-LC^*QQ_t
\end{equation}
is compact: the first term has finite rank and the second is compact by item (2). For $t_j=e_{j-1}^{(j)}$, put $y_j=Qt_j$. It follows that
\[
y_j\rightharpoonup0,\qquad \|y_j\|\longrightarrow1,
\qquad
D^*y_j=-Q\Jor^*Pt_j\longrightarrow0.
\]
Here $D^*$ has closed range. If $\Ker D^*$ were finite-dimensional, then
$y_j=P_{\Ker D^*}y_j+(D^*)^+D^*y_j\to0$, again a contradiction. Therefore $\dim\Ker D^*=\infty$, and $E$ is infinite-dimensional. The diagonal indices are consequently $\operatorname{ind}A=+\infty$ and $\operatorname{ind}D=-\infty$.

We now give the finite-rank repairs explicitly. These are the standard semi-Fredholm repairs; compare \cite[Lemma 2.1]{OSearcoid} and \cite[Theorem 19.7]{Muller}. Fix $\varepsilon>0$. Let $Z_A=M\ominus\Ran A$, which is finite-dimensional. Choose $E_A\subseteq\Ker A$ with $\dim E_A=\dim Z_A$, and a unitary $U_A:E_A\to Z_A$. Set
\[
F_A=\varepsilon U_AP_{E_A},\qquad A'=A+F_A.
\]
If $Z_A=0$, take $F_A=0$. On $(\Ker A)^\perp$, $A'$ agrees with $A$ and maps onto $\Ran A$; on $E_A$ it maps onto $Z_A$. These two domain subspaces are orthogonal, so $A'$ is onto $M$.

Let $E_D=\Ker D$, which is finite-dimensional. Since $E\ominus\Ran D=\Ker D^*$ is infinite-dimensional, choose $Z_D\subseteq\Ker D^*$ of dimension $\dim E_D$ and a unitary $U_D:E_D\to Z_D$. Put
\[
F_D=\varepsilon U_DP_{E_D},\qquad D'=D+F_D,
\]
with $F_D=0$ if $E_D=0$. For $y=y_0+y_1$, where $y_0\perp\Ker D$ and $y_1\in\Ker D$, the two images $Dy_0$ and $\varepsilon U_Dy_1$ are orthogonal. Since $D$ has closed range and $E$ is infinite-dimensional while $\Ker D$ is finite-dimensional, there is $c_D>0$ with $\|Dy_0\|\ge c_D\|y_0\|$. Consequently
\[
\|D'y\|^2=\|Dy_0\|^2+\varepsilon^2\|y_1\|^2
\ge\min\{c_D^2,\varepsilon^2\}\|y\|^2.
\]
Thus $D'$ is bounded below.

The operator $K$ in \eqref{eq:structural-correction} is compact, because its diagonal blocks have finite rank and $C$ is compact. Put $\widehat T=\Jor+K$. For this triangular operator, the upper block is onto and the lower block is bounded below; see \cite[Lemma 1.4(iii)]{Apostol85} and \cite[Theorem 12.21]{Muller}. Explicitly,
\[
\Ran \widehat T=M\oplus\Ran D',\qquad
\Ker \widehat T=\Ker A'\oplus\{0\}.
\]
Indeed, to reach $(u,v)$ with $v\in\Ran D'$, solve $D'y=v$ first and then $A'x=u-By$. For a kernel vector the second component forces $y=0$, and we are left with $A'x=0$. The range is closed because $D'$ is bounded below. Since $\widehat T(M)=M$, every vector in $M$ has preimages of all orders in $M$. Hence $\Ker \widehat T\subseteq M\subseteq\Ran(\widehat T)^n$ for all $n$, proving that $\widehat T$ is Kato.
\end{proof}

The theorem requires compactness only at the bottom layer. Requiring compactness of $QQ_i$ for every fixed layer gives an equivalent \emph{existence} criterion by Proposition~\ref{prop:nec}. This is a statement about existence. For the particular $M$ used in the repair, the diagonal blocks of $(\widehat T)^n$ are $(A')^n$ and $(D')^n$ by triangular multiplication. The first is still onto, so the same two equations, solved in the same order, give
\[
\Ran(\widehat T)^n=M\oplus\Ran(D')^n,\qquad
\Rinf(\widehat T)=M\oplus\Rinf(D').
\]
Thus equality $M=\Rinf(\widehat T)$ would additionally require $\Rinf(D')=\{0\}$. The diagonal repairs can be arbitrarily small, whereas the off-diagonal term $-C$ is fixed by $M$. Thus this construction gives no arbitrarily small bound for the total correction. Proposition~\ref{prop:rk2-small-compact} gives such corrections by allowing a different subspace and a different normal form.

\begin{corollary}[Existence of a subspace with the four properties]\label{q:2}
There exists a closed subspace $M\subseteq H$ satisfying the four conditions of Theorem~\ref{thm:structural}, and indeed all four properties of Proposition~\ref{prop:nec}. One may take $M=\Rinf(\Jor+K)$ for the compact $K$ supplied by Theorem~\ref{thm:rk1-positive}; Corollary~\ref{cor:rk1-projection} gives its orthogonal projection and the stronger two-sided commutation modulo compacts.
\end{corollary}
\begin{proof}
Take $d_j=j$, let $\widehat T=\Jor+K$ be the Kato operator of Theorem~\ref{thm:rk1-positive}, and apply Proposition~\ref{prop:nec} to $M=\Rinf(\widehat T)$. The identification of its projection is Corollary~\ref{cor:rk1-projection}.
\end{proof}

At the beginning we tried joining each finite string to the next. The failure of compactness left a simpler question. If the added edges are all given the same small positive weight, can one at least obtain surjectivity in the backward direction? In the concatenated basis of Remark~\ref{rem:truncated}(iii), let $S$ be the forward unilateral shift and $Q_0$ the projection onto the original bottoms.

\begin{proposition}[Surjective norm approximation]\label{q:3}
For every $\varepsilon>0$, the operator
\[
T_\varepsilon=S^*\bigl((I-Q_0)+\varepsilon Q_0\bigr)
\]
is surjective and hence Kato, and $\|T_\varepsilon-\Jor\|=\varepsilon$. The perturbation $T_\varepsilon-\Jor$ is not compact.
\end{proposition}
\begin{proof}
The factor $(I-Q_0)+\varepsilon Q_0$ is invertible, with inverse $(I-Q_0)+\varepsilon^{-1}Q_0$, and $S^*$ is onto. Moreover $T_\varepsilon-\Jor=\varepsilon S^*Q_0$. For $j\ge2$, $S^*Q_0e_0^{(j)}$ is the top vector of block $j-1$. These images form an orthonormal sequence, proving both $\|S^*Q_0\|=1$ and noncompactness.
\end{proof}

Taking $\varepsilon\downarrow0$ gives norm approximation. For any one $\varepsilon>0$ the changes at successive boundaries still have norm $\varepsilon$. In the compact construction the turns along the blocks become smaller as the blocks grow.

\begin{remark}[Direct sums and the length criterion]\label{q:4}
Let $E$ be separable and infinite-dimensional. The intermediate operator
\[
 \Jor\oplus(S^*\otimes I_E)
\]
admits a compact Kato correction: if $\Jor+K$ is supplied by Theorem~\ref{thm:rk1-positive}, use $K\oplus0$. The resulting operator is the finite orthogonal sum of a Kato operator and an onto operator, hence has closed range and kernel in every power range. For countably infinite sums $\bigoplus_jJ_{d_j}$ of these unweighted finite backward Jordan blocks, Corollary~\ref{cor:rk1-length-classification} gives the exact criterion: a compact Kato correction exists if and only if $d_j\to\infty$. In particular, merely unbounded sequences that do not tend to infinity have non-Kato Calkin image and admit no compact Kato correction. The boundary-weight operators of Proposition~\ref{q:3} are already surjective and require no correction.
\end{remark}

\begin{remark}[Quantitative consequences]\label{q:rk1-quantitative}
There are two distinct minimization questions even for $d_j=j$. The norm of a compact Kato correction can be made arbitrarily small by Proposition~\ref{prop:rk2-small-compact}. Requiring the exact shift form introduces a positive lower bound by Remark~\ref{rem:rk2-model-distance}. For singular values, Theorem~\ref{thm:rk2-criterion} rules out every $0<p\le2$, while the fixed unitary \eqref{eq:rk2-27} for the dyadic construction gives $\|K\|=1$ and $s_m(K)\sim\pi\sqrt6\,m^{-1/2}$ by \eqref{eq:rk2-31}--\eqref{eq:rk2-36}. The calculation determines the leading constant for that correction. It leaves open how much smaller the singular values of another correction could be.
\end{remark}

\begin{question}[Optimization and extensions beyond the unweighted block class]\label{q:rk2-frontier}
For the original model, what singular-value and weak-$\mathcal S_2$ bounds are optimal among compact Kato corrections, and what is the infimum of $\|UWU^*-\Jor\|$ among compact exact-model differences? The bounds proved here give
\[
 \frac1{\sqrt2}\le
 \inf_{\substack{U\ \mathrm{unitary}\\UWU^*-\Jor\in\K}}
       \|UWU^*-\Jor\|\le1.
\]
Which ideal criteria and constructions extend to weighted finite Jordan blocks or to other finite-dimensional block families?
\end{question}

Apostol's Questions~3 and~4 concern all regular Calkin points (Remark~\ref{rem:Apostol}). On the semi-Fredholm region a single compact perturbation already suffices. For every $T\in\B$ there is one compact $K$ such that $T+K-\lambda I$ is bounded below or surjective whenever $T-\lambda I$ is semi-Fredholm. This Hilbert-space result is due to Apostol. For a direct proof see \'O~Searc\'oid \cite[pp.~220, 222 and Theorem~3.3, pp.~223--224]{OSearcoid}. The semi-Fredholm region is unchanged by compact perturbations \cite[Theorem~16.16]{Muller}. For the connection with the removal of normal eigenvalues see Herrero \cite[p.~291, discussion preceding Theorem~2.2]{Herrero83}. Apostol \cite[Theorem~4.4 and the subsequent remark]{Apostol85} also obtains a compact perturbation for which the regular set is precisely the semi-Fredholm region of $T$.

At zero, $\Jor$ has infinitely many independent bottoms in its kernel and infinitely many independent tops perpendicular to its range. Neither this simultaneous theorem nor Proposition~\ref{prop:known} settles the question there. For the unweighted Jordan sums we have seen exactly when one compact correction works and what the lengths require of its singular values.

The unrestricted problem has a different answer. In \cite[Theorem~1.1]{Index} I construct an operator $T$ for which $\gamma_e(T-\lambda I)\ge1-|\lambda|$ on $|\lambda|<1$, yet for every fixed compact $K$,
\[
 \lim_{\substack{\lambda\to0\\\lambda\ne0}}\gamma(T+K-\lambda I)=0 .
\]
Thus even the essential lower bound that holds in our model cannot by itself account for the lifting. Here the finite strings give us both the two endpoints where the change is forced and the intervening coordinates over which it can be distributed.

\section*{Acknowledgment}
I am grateful to the Harish-Chandra Research Institute in Prayagraj for the use of its library during my five years as a visitor.


\begin{thebibliography}{99}
\bibitem{Apostol85} C.~Apostol, \href{https://doi.org/10.1307/mmj/1029003239}{The reduced minimum modulus}, Michigan Math. J. \textbf{32} (1985), no.~3, 279--294.
\bibitem{ApostolSalinas75} C.~Apostol and N.~Salinas, \href{https://doi.org/10.2140/pjm.1975.61.327}{Nilpotent approximations and quasinilpotent operators}, Pacific J. Math. \textbf{61} (1975), no.~2, 327--337.
\bibitem{Berg74} I.~D.~Berg, \href{https://doi.org/10.1307/mmj/1029001363}{On approximation of normal operators by weighted shifts}, Michigan Math. J. \textbf{21} (1974), no.~4, 377--383.
\bibitem{Berg78} I.~D.~Berg, \href{https://doi.org/10.4153/CJM-1978-096-4}{Index theory for perturbations of direct sums of normal operators and weighted shifts}, Canad. J. Math. \textbf{30} (1978), no.~6, 1152--1165.
\bibitem{Davidson84} K.~R.~Davidson, \href{https://doi.org/10.1090/S0002-9939-1984-0735569-1}{Approximate unitary equivalence of power partial isometries}, Proc. Amer. Math. Soc. \textbf{91} (1984), no.~1, 81--84.
\bibitem{ElliottKucerovsky01} G.~A.~Elliott and D.~Kucerovsky, \href{https://doi.org/10.2140/pjm.2001.198.385}{An abstract Voiculescu--Brown--Douglas--Fillmore absorption theorem}, Pacific J. Math. \textbf{198} (2001), no.~2, 385--409.
\bibitem{Gabe16} J.~Gabe, \href{https://arxiv.org/abs/1408.4033v2}{A note on non-unital absorbing extensions}, arXiv:1408.4033v2 (2015).
\bibitem{GabeRuiz19} J.~Gabe and E.~Ruiz, \href{https://arxiv.org/abs/1810.10947v2}{The unital Ext-groups and classification of $C^*$-algebras}, arXiv:1810.10947v2 (2019).
\bibitem{Index} Y.~Golovanov, \emph{An index obstruction to lifting the Kato property from the Calkin algebra}, preprint, revised 1 January 2027.
\bibitem{HalmosWallen70} P.~R.~Halmos and L.~J.~Wallen, \href{https://doi.org/10.1512/iumj.1970.19.19054}{Powers of partial isometries}, J. Math. Mech. \textbf{19} (1970), no.~8, 657--663.
\bibitem{HM1} R.~Harte and M.~Mbekhta, \href{https://doi.org/10.4064/sm-103-1-71-77}{On generalized inverses in $C^*$-algebras}, Studia Math. \textbf{103} (1992), no.~1, 71--77.
\bibitem{Herrero81} D.~A.~Herrero, \href{https://doi.org/10.1007/978-3-0348-5456-6_11}{Unitary orbits of power partial isometries and approximation by block-diagonal nilpotents}, in \emph{Topics in Modern Operator Theory}, Operator Theory: Advances and Applications 2, Birkh\"auser, Basel, 1981, 171--210.
\bibitem{HerreroI} D.~A.~Herrero, \href{https://plus-legacy.cobiss.net/cobiss/si/sl/bib/3826521}{\emph{Approximation of Hilbert Space Operators}}, Vol.~I, Research Notes in Mathematics 72, Pitman, 1982.
\bibitem{Herrero83} D.~A.~Herrero, \href{https://jot.theta.ro/jot/archive/1983-010-002/1983-010-002-004.pdf}{Economical compact perturbations. I: Erasing normal eigenvalues}, J. Operator Theory \textbf{10} (1983), 289--306.
\bibitem{Mbekhta87} M.~Mbekhta, \href{https://doi.org/10.1017/S0017089500006807}{G\'en\'eralisation de la d\'ecomposition de Kato aux op\'erateurs paranormaux et spectraux}, Glasgow Math. J. \textbf{29} (1987), no.~2, 159--175.
\bibitem{Mbekhta89} M.~Mbekhta, \href{https://jot.theta.ro/jot/archive/1989-021-001/1989-021-001-003.html}{R\'esolvant g\'en\'eralis\'e et th\'eorie spectrale}, J. Operator Theory \textbf{21} (1989), no.~1, 69--105.
\bibitem{Mbekhta92} M.~Mbekhta, \href{https://doi.org/10.4153/CMB-1992-068-8}{Conorme et inverse g\'en\'eralis\'e dans les $C^*$-alg\`ebres}, Canad. Math. Bull. \textbf{35} (1992), no.~4, 515--522.
\bibitem{Mbekhta02} M.~Mbekhta, \href{https://doi.org/10.1006/jfan.2002.3969}{Formules de distance au spectre g\'en\'eralis\'e et au spectre semi-Fredholm}, J. Funct. Anal. \textbf{194} (2002), no.~2, 231--247.
\bibitem{MbP} M.~Mbekhta and R.~Paul, \href{https://doi.org/10.4064/sm-117-3-243-252}{Sur la conorme essentielle}, Studia Math. \textbf{117} (1996), no.~3, 243--252.
\bibitem{Muller} V.~M\"uller, \href{https://doi.org/10.1007/978-3-7643-8265-0}{\emph{Spectral Theory of Linear Operators and Spectral Systems in Banach Algebras}}, second ed., Operator Theory: Advances and Applications 139, Birkh\"auser, Basel, 2007.
\bibitem{OSearcoid} M.~\'O~Searc\'oid, \href{https://doi.org/10.1017/S0017089500007771}{A contribution to the solution of the compact correction problem for operators on a Banach space}, Glasgow Math. J. \textbf{31} (1989), no.~2, 219--229.
\bibitem{Roch16} S.~Roch, \href{https://arxiv.org/abs/1602.00857v1}{The universal algebra generated by a power partial isometry}, arXiv:1602.00857v1 (2016).
\bibitem{RosenbergSchochet87} J.~Rosenberg and C.~Schochet, \href{https://doi.org/10.1215/S0012-7094-87-05524-4}{The K\"unneth theorem and the universal coefficient theorem for Kasparov's generalized $K$-functor}, Duke Math. J. \textbf{55} (1987), no.~2, 431--474.
\bibitem{Voiculescu79} D.~Voiculescu, \href{https://jot.theta.ro/jot/archive/1979-002-001/1979-002-001-001.pdf}{Some results on norm-ideal perturbations of Hilbert space operators}, J. Operator Theory \textbf{2} (1979), no.~1, 3--37.
\bibitem{WillettYu24} R.~Willett and G.~Yu, \href{https://doi.org/10.4171/mems/8}{\emph{The Universal Coefficient Theorem for $C^*$-Algebras with Finite Complexity}}, Memoirs of the European Mathematical Society 8, EMS Press, 2024.
\end{thebibliography}
\end{document}